\documentclass[11pt]{amsart}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{amsthm}
\usepackage{enumerate}
\usepackage[mathscr]{eucal}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage[bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,
  bookmarksdepth=2,colorlinks,linktoc=all,citecolor=paperlink,linkcolor=paperlink]{hyperref}

\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\def\h{h}

\def\intslash{\rlap{\kern  .32em $\mspace {.5mu}\backslash$ }\int}
\def\qsl{{\rlap{\kern  .32em $\mspace {.5mu}\backslash$ }\int_{Q_x}}}

\def\R{{\mathbb R}}
\def\Z{{\mathbb Z}}
\def\C{{\mathbb C}}

\def\Q{{\mathcal Q}}

\def\wh{\widehat}

\def\S{\mathcal S}
\def\Q{\mathcal Q}

\def\supp{{\text{\rm supp}}}

\def\rta{\rightarrow}

\def\lc{\lesssim}
\def\gc{\gtrsim}

\def\eps{\varepsilon}

\def\lam{\lambda}

\def\vphi{\varphi}

\newcommand{\Be}{\begin{equation}}
\newcommand{\Ee}{\end{equation}}
\newcommand{\Bes}{\begin{equation*}}
\newcommand{\Ees}{\end{equation*}}
\newcommand{\Bsp}{\begin{split}}
\newcommand{\Esp}{\end{split}}
\newcommand{\Bm}{\begin{multline}}
\newcommand{\Em}{\end{multline}}
\newcommand{\Bea}{\begin{eqnarray}}
\newcommand{\Eea}{\end{eqnarray}}
\newcommand{\Beas}{\begin{eqnarray*}}
\newcommand{\Eeas}{\end{eqnarray*}}
\newcommand{\Benu}{\begin{enumerate}}
\newcommand{\Eenu}{\end{enumerate}}
\newcommand{\Bi}{\begin{itemize}}
\newcommand{\Ei}{\end{itemize}}

\newcommand{\ind}{\mathbf{1}}
\providecommand{\MR}{}
\renewcommand{\MR}{\mathcal M_R}
\newcommand{\ee}[1]{\mathrm e\big(#1\big)}
\newcommand{\ls}{\lesssim_{\!*}}
\newcommand{\gs}{\gtrsim_{\!*}}

\newcommand{\hl}{\mathcal M_{\rm HL}}
\newcommand{\dd}{\,d}
\newcommand{\av}[2]{\langle #1\rangle_{#2}}

\hypersetup{pdftitle={Sharp bounds for planar maximal Bochner-Riesz means below L2},
  pdfauthor={Xudong Lai and Siyu Liu},
  pdfsubject={Harmonic analysis},urlcolor=paperlink}

\begin{document}

\author{Xudong Lai and Siyu Liu}

\address{Xudong Lai:
Institute for Advanced Study in Mathematics\\
Harbin Institute of Technology\\
Harbin
150001\\
China;
Zhengzhou Advanced Research Institute\\
Harbin Institute of Technology\\
Zhengzhou
450000\\
China}
\email{xudonglai@hit.edu.cn\ xudonglai@mail.bnu.edu.cn}

\address{Siyu Liu:
Institute for Advanced Study in Mathematics\\
Harbin Institute of Technology\\
Harbin
150001\\
China}
\email{syliu@stu.hit.edu.cn\ siyulliu@icloud.com}

\title[Planar maximal Bochner--Riesz means]{Sharp bounds for planar maximal
Bochner--Riesz means below $L_2$}


\begin{abstract}
For $1<p<2$ we prove that the maximal Bochner--Riesz operator of order $\lambda$ is bounded on $L_p(\mathbb{R}^2)$ whenever $\lambda>\max\{0,3/(2p)-1\}$. This range is sharp apart from the positive critical order. In the same range the Bochner--Riesz means of every $L_p$ function converge almost everywhere. 
At $p=3/2$ we also prove the maximal annular multiplier estimate conjectured by Li and Wu. The key step is a restricted weak type estimate at this exponent for a single spatial annulus, with an arbitrarily small power loss. Its proof combines the projection method of Zhao and Zhao with the two-ends theorem of Wang and Wu.
\end{abstract}
\maketitle

\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction and main results}\label{s:intro}

For $s\in\R$ put $\mathrm e(s)=\exp(2\pi i s)$. For $f\in L_1(\R^2)$ we use the normalization
\Bes
 \wh f(\xi)=\int_{\R^2} f(x)\ee{-x\cdot\xi}\dd x,\qquad \xi\in\R^2\,.
\Ees
For $\lambda\ge0$, $t>0$ and a Schwartz function $f:\R^2\to\C$, the Bochner--Riesz mean of order $\lambda$ and radius $t$ is given by
\Be\label{e:br}
 B_t^\lam f(x)=\int_{\R^2}
 \Big(1-\frac{|\xi|^2}{t^2}\Big)_+^\lam\wh f(\xi)
 \ee{x\cdot\xi}\dd\xi,\qquad x\in\R^2\,.
\Ee
Here $\ind_E$ denotes the characteristic function of a set $E$, and $u_+=\max\{u,0\}$ for $u\in\R$, with $u_+^0=\ind_{\{u>0\}}$. Thus at order zero the multiplier is the characteristic function of the open disc. We study the maximal operator
\Bes
 B_*^\lam f(x)=\sup_{t>0}|B_t^\lam f(x)|,\qquad x\in\R^2\,.
\Ees
For $1<p<2$, the freedom to choose $t$ separately at each $x$ affects the necessary order of summability. Tao's example~\cite{T98,T02}, recalled in Section~\ref{s:tests}, gives the necessary condition $\lam\ge3/(2p)-1$ even for weak type $(p,p)$. At $\lambda=0$, Fefferman's ball multiplier theorem~\cite{Fe} rules out a strong estimate already at $t=1$.

Define $\Lambda:[1/2,1]\to[0,1/2]$ by $\Lambda(u)=\max\{0,3u/2-1\}$. The critical order is $\Lambda(1/p)$.

\begin{theorem}\label{t:plane}
Let $1<p<2$ and $\lam>\Lambda(1/p)$. The operator $B_*^\lam$ extends to a bounded sublinear operator on $L_p(\R^2)$. For every $f\in L_p(\R^2)$,
\Be\label{e:main}
 \|B_*^\lam f\|_{L_p(\R^2)}
           \lc_{p,\lam}\|f\|_{L_p(\R^2)} .
\Ee
\end{theorem}
In particular, every positive order suffices for $3/2\le p<2$. When $1<p<3/2$ we leave open the case $\lambda=3/(2p)-1$. For the orders covered by Theorem~\ref{t:plane}, the convolution formula~\eqref{e:besselform} defines $B_t^\lambda f(x)$ for every $f\in L_p(\R^2)$ and every $t>0$, as shown in Section~\ref{s:global}.

\begin{corollary}\label{c:ae}
Under the hypotheses of Theorem~\ref{t:plane}, for every $f\in L_p(\R^2)$ we have
\Bes
 \lim_{t\rta\infty}B_t^\lam f(x)=f(x)
                         \quad\hbox{for almost every }x\in\R^2 .
\Ees
\end{corollary}

Tao~\cite{T02} obtained maximal estimates in the plane for $p<2$. For weighted decoupling estimates and their applications to Bochner--Riesz means, see Gan and Wu~\cite{GW} and Kim~\cite{Ki}. Li and Wu~\cite[Theorem 1.3]{LiWu} proved the maximal bound for $5/3\le p\le2$ and $\lambda>0$. Their approach relates the problem to a maximal multiplier supported on a thin frequency annulus.

For $\beta\in C_c^\infty((-1,1))$, $R\ge2$ and $1\le t\le2$, define $A_{t,R}:\S(\R^2)\to\S(\R^2)$ by
\Bes
 \wh{A_{t,R}f}(\xi)=\beta\big(R(t-|\xi|)\big)\wh f(\xi)\,.
\Ees
For $f\in L_p(\R^2)$ we use convolution with the inverse Fourier transform of $\beta(R(t-|\cdot|))$, which is a Schwartz function. Li and Wu~\cite[Theorem 1.4]{LiWu} obtained the bound $O_\eps(R^\eps)$ for the maximal operator associated with these multipliers when $5/3\le p\le2$. For $p=3/2$ and $R\ge2$ the next corollary gives the estimate in their Conjecture~1.5.

\begin{corollary}\label{c:annulus}
Let $1<p<2$ and $\beta\in C_c^\infty((-1,1))$. For every $\eps>0$, $R\ge2$ and $f\in L_p(\R^2)$, we have
\Be\label{e:annulus}
 \left\|\sup_{1\le t\le2}|A_{t,R}f|\right\|_p
     \lc_{\eps,\beta,p} R^{\Lambda(1/p)+\eps}\|f\|_p .
\Ee
\end{corollary}

\subsection{The estimate at one scale}
We prove Theorem~\ref{t:plane} by decomposing the convolution kernel into spatial annuli. For a dyadic number $R\ge2$ put $r=\sqrt R$ and $V=Rr$. Let $a\in C_c^\infty(\R^2)$ be supported in a fixed annulus $\{v:c_1\le |v|\le c_2\}$ with $0<c_1<c_2<\infty$. For $t>0$, $z\in\R^2$ and $f\in L_p(\R^2)$ define
\Be\label{e:model}
 K_t(z)=V^{-1}\ee{t|z|}a(z/R),\quad S_t f=K_t*f,\quad
 \MR f(x)=\sup_{1\le t\le2}|S_t f(x)|.
\Ee
On the annulus $|z|\sim R$ the leading terms of the Bochner--Riesz kernel have an additional factor $R^{-\lam}$, as seen in~\eqref{e:besselexp}. At $p=1$ the size of $K_t$ gives $\|\MR f\|_1\lc R^{1/2}\|f\|_1$, while Lemma~\ref{l:ball} gives $\|\MR f\|_2\lc\|f\|_2$. To obtain the two line segments of $\Lambda(1/p)$ by interpolation, the remaining estimate is
\Bes
 \|\MR f\|_{3/2}\lc_\eps R^\eps\|f\|_{3/2}\qquad(\eps>0)\,.
\Ees
It suffices to prove the restricted weak type bound of Proposition~\ref{p:vertex}. Section~\ref{s:global} explains the passage to strong type, the supremum over all dilations and the summation over $R$.

The size of the level set is important here. For $f$ supported in a square of side $R$, one might first try to prove
\Be\label{e:local}
             \|\MR f\|_2\lc_\eps R^{-\sigma+\eps}\|f\|_{3/2}\,.
\Ee
The support of $\MR f$ lies in a square of area $O(R^2)$. H\"older's inequality on this whole square gives
\Bes
 \|\MR f\|_{3/2}\lc R^{1/3}\|\MR f\|_2
                 \lc_\eps R^{1/3-\sigma+\eps}\|f\|_{3/2}\,.
\Ees
This would require $\sigma\ge1/3$, whereas the $R$ by $\sqrt R$ rectangle in Section~\ref{s:tests} forces $\sigma\le1/4$.

\subsection{Outline of the proof}

Suppose $|f|\le\ind_E$ with $E$ contained in a square of side $R$. For $h>0$ choose one point $x$ of $\{\MR f>h\}$ in every unit lattice square it meets. Let $\mathcal X$ be the set of these points, $F=\#\mathcal X$ and $N=|E|$. Assuming $F>0$, choose a radius $\rho(x)\in[1,2]$ and a complex phase $g(x)$ so that
\Bes
 \mathcal I=\sum_{x\in\mathcal X} g(x)S_{\rho(x)}f(x)>hF\,.
\Ees
The level set has measure at most $F$. Thus our goal $h^{3/2}F\lc_\eps R^\eps N$ follows from $|\mathcal I|^6\lc_\eps R^\eps N^4F^2$, after adjusting $\eps$.

\medskip\noindent\textit{Why the spacing of the radii changes.}
On a square $P$ of side $sR$ centered at $y_P$, the distance $|x-y|$ differs from $|x-y_P|$ by $O(sR)$. After removing a constant phase we can therefore sample the radius at spacing $1/(sR)$. At a fixed scale $s$ we use the same grid point for $\rho(x)$ on every square $P$. Section~\ref{s:frames} expands the resulting oscillatory integrals into wave packets. To explain how the estimates fit together, consider one subsum $\mathcal I_{\mathcal D'}$ of~\eqref{e:coeff} with total coefficient energy $E_*=e(\mathcal D')$ as in~\eqref{e:eunit}. Up to arbitrarily small powers of $R$, the estimates we seek for this subsum are
\Bes
 |\mathcal I_{\mathcal D'}|^2\lc sNE_*,
 \qquad E_*|\mathcal I_{\mathcal D'}|^4\lc s^{-1}N^3F^2\,.
\Ees
Orthogonality at the sampled radii gives the square bound~\eqref{e:fwd}. The fourth moment estimate~\eqref{e:sub} for packets near the support of $f$ gives the bound for $E_*|\mathcal I_{\mathcal D'}|^4$. Multiplication cancels both $s$ and $E_*$ and gives the desired sixth power.

Some strips may meet too often for the fourth moment argument. We remove parts of these strips by marking rectangles. Lemma~\ref{l:stage} bounds the remaining pairing and the number of marked rectangles. If the original pairing is large, a sum over marked rectangles is still large. We repeat the argument on that sum with a new value of $s$. If $L$ bounds the average number of squares $P$ associated with each $x$, the quantity $sL^2$ decreases by a fixed power of $R$ at each repetition. Section~\ref{s:iteration} shows why only finitely many repetitions are possible.

\medskip\noindent\textit{Counting at the observation points.}
The choice of $\rho(x)$ couples position and frequency. We adapt the method of Zhao and Zhao~\cite{ZZ} to count the lines carrying the wave packets at each radius. Section~\ref{s:delmix} represents the coefficients by paths through a sequence of Fourier expansions. Repeated selections of paths limit the probability at each final index. This lets us compare the distribution of the selected lines with the squared moduli of the original coefficients on a large subset. In Section~\ref{s:delcount} we count short rectangles containing the starting points of the paths, keeping the radius but combining all selections and squares $P$. The change in conditional entropy when these labels are omitted enters the comparison of angular and spatial scales.

\medskip\noindent\textit{Counting near the support of $f$.}
Section~\ref{s:cells} applies the two-ends theorem of Wang and Wu~\cite{WW} to control how many strips pass through each cell after marking. Section~\ref{s:twowidth} uses a finer angular width to count products of packets with a given frequency sum and a coarser width to count intersecting strips. The separation between the observation points and the support of $f$ is essential. A short rectangle at the observation points may contain parts of many lines, but only a restricted range of slopes can also meet a particular small cell near the support of $f$.

If the short rectangle has transverse width below $r$, Section~\ref{s:radon17} instead groups the radii in successively wider strips. The starting squares for disjoint radius intervals are disjoint, so their areas add each time two or more intervals are combined. The resulting density increase controls the number of radius choices in the product estimate.

For the sampling argument we use parabola decoupling~\cite{BD}. Section~\ref{s:proofprojection} proves the projection estimate used in Section~\ref{s:delcount} from the discretized Furstenberg theorem of Ren and Wang~\cite{RW}. We give the sampling and projection arguments of~\cite{ZZ} in our coordinates to make explicit how the varying radius and the additional labels enter.

\subsection*{Notation}
The letter $C$ stands for a finite positive constant which may change from line to line. We write $A\lc B$ if $A\le CB$, and $A\sim B$ if $A\lc B$ and $B\lc A$. Subscripts on comparison signs indicate dependence on parameters. We denote the Schwartz space by $\S(\R^2)$. All estimates for~\eqref{e:model} are uniform for $a$ in a bounded subset of $C_c^\infty$ of a fixed annulus. Only finitely many seminorms are needed for each fixed loss exponent. Indeed a homogeneous bound uniform on each bounded set implies a bound by finitely many seminorms. Otherwise, for each $j$, choose an amplitude with derivatives through order $j$ bounded by one for which the normalized bound exceeds $j$. These amplitudes form a bounded set, a contradiction. We write $\|\cdot\|_p$ for the $L_p$ norm, $|E|$ for Lebesgue measure and $\#\mathcal A$ for cardinality. Cubes in a grid are half open. A dilation of a cube or a tube is about its center. Unless indicated otherwise, tubes are rectangular boxes and their stated dimensions are understood up to fixed factors. All angular decompositions are made within one of a fixed finite collection of small cones.

\section{Angular localization and the maximal \texorpdfstring{$L_2$}{L2} estimate}\label{s:elementary}

We first prove the uniform $L_2$ bound for~$\MR$ in~\eqref{e:model}. For a fixed frequency $\xi\in\R^2$, the multiplier is appreciable only for $t$ in an interval of length $O(R^{-1})$ about $|\xi|$. This compensates for the factor $R$ from differentiating the kernel in $t$.

Put $I=[1,2]$ and $I^+=[1/2,3]$. Divide the unit circle into arcs $\theta$ of length comparable to $1/r$, with centers $e_\theta$ separated at this scale. Choose a smooth partition of unity $(\chi_\theta)_\theta$ subordinate to fixed enlargements of the arcs, with $\|\chi_\theta^{(j)}\|_\infty\lc_j r^j$ for every integer $j\ge0$. For $z\ne0$ set
\Bes
 K_{\theta,t}(z)=\chi_\theta(z/|z|)K_t(z),\qquad
 S_{\theta,t}f=K_{\theta,t}*f\,.
\Ees
Write $\pi_\theta$ for orthogonal projection onto $e_\theta^\perp$. The estimates also apply to a partition in a fixed slope coordinate.

\begin{lemma}\label{l:fourier}
For $\xi\in\R^2$, $t\in I^+$, $j\in\{0,1\}$ and $J>0$,
\Be\label{e:packet}
 |R^{-j}\partial_t^j\wh K_{\theta,t}(\xi)|
     \lc_J(1+R|\xi\cdot e_\theta-t|+r|\pi_\theta\xi|)^{-J}.
\Ee
\end{lemma}
\begin{proof}
Set $z=R v e_\theta+r w$, with $w\in e_\theta^\perp$. On the support $v\sim1$, $|w|\lc1$, and
\Bes
 |z|-z\cdot e_\theta=\frac{|w|^2}{\sqrt{v^2+|w|^2/R}+v}.
\Ees
After removing $\ee{t z\cdot e_\theta}$ the remaining factor in $R^{-j}\partial_t^j K_{\theta,t}$ is $V^{-1}$ times a smooth function of $v,w$ with uniformly bounded derivatives. Indeed the derivative only adds a factor $2\pi i|z|/R$. The Jacobian is $V$. Integration by parts in $v,w$ proves the estimate. The same decay holds for any fixed number of derivatives in the frequency variables scaled by $1/R$ along $e_\theta$ and by $1/r$ across it.
\end{proof}

\begin{lemma}\label{l:ball}
For every $f\in L_2(\R^2)$ we have $\|\MR f\|_2\lc\|f\|_2$ uniformly in $R$.
\end{lemma}
\begin{proof}
For $j\in\{0,1\}$ we show that
\Bes
 \sup_{\xi\in\R^2}\int_{I^+}
       |R^{-j}\partial_t^j\wh K_t(\xi)|^2\dd t\lc R^{-1}\,.
\Ees
Let $D_\theta(\xi,t)$ denote the right-hand weight in~\eqref{e:packet} with $J>8$. If $1/4\le|\xi|\le4$, the sum of $(1+r|\pi_\theta\xi|)^{-J/2}$ over $\theta$ is bounded by angular separation near the two directions $\pm\xi/|\xi|$. The remaining factor $(1+R|\xi\cdot e_\theta-t|)^{-J/2}$ has integral $O(R^{-1})$ in $t$. Outside this range, $|\xi-te_\theta|\gc 1+|\xi|$ and there are $O(r)$ arcs. It follows in both cases that
\Bes
 \sup_{t\in I^+}\sum_\theta D_\theta(\xi,t)\lc1,\qquad
 \int_{I^+}\sum_\theta D_\theta(\xi,t)\dd t\lc R^{-1}\,.
\Ees
Multiplying these bounds proves the claimed square integral. Plancherel's theorem now gives
\Bes
 \int_{I^+} \left(\|S_t f\|_2^2+
          R^{-2}\|\partial_t S_t f\|_2^2\right)\dd t
                       \lc R^{-1}\|f\|_2^2.
\Ees
Choose $\chi\in C_c^\infty((1/2,3))$ equal to one on $I$. Applying the fundamental theorem of calculus to $|\chi(t)S_t f(x)|^2$ and using $2|uv|\le R|u|^2+R^{-1}|v|^2$, we obtain
\Bes
 |\MR f(x)|^2\lc R\int_{I^+}\big(|S_t f(x)|^2+
                      R^{-2}|\partial_t S_t f(x)|^2\big)\dd t\,.
\Ees
Integration in $x$ proves the lemma.
\end{proof}

\section{The restricted weak type estimate at \texorpdfstring{$p=3/2$}{p=3/2}}\label{s:iteration}

We reduce the estimate for the level sets of~$\MR$ to a bound for a single linearized sum. The reduction will allow us to restrict $f$ to smaller rectangles while keeping the chosen radius at each observation point fixed.

\begin{proposition}\label{p:vertex}
Let $R\ge2$ be dyadic and let $E\subset\R^2$ be a measurable set contained in a square of side $R$. For every measurable $f:\R^2\to\C$ with $|f|\le\ind_E$, every $\eps>0$ and every $h>0$, we have
\Be\label{e:vertex}
   h^{3/2}|\{x:\MR f(x)>h\}|\lc_\eps R^\eps |E|.
\Ee
\end{proposition}

For the proof of Proposition~\ref{p:vertex}, through Section~\ref{s:radon17}, we denote the radius by $\rho$ and write the spatial points as $x=(z_x,t_x)$ and $y=(z_y,t_y)$. We call $t_x$ and $t_y$ the time coordinates. Thus $t_x$ is a spatial coordinate even when $\rho$ depends on $x$.

We may take $R$ to be a power of four. Indeed, for the smallest such power $R'\ge R$ we have $R'\le2R$. To leave the kernel unchanged, replace $a(v)$ in~\eqref{e:model} by $(R'/R)^{3/2}a(R'v/R)$. Put $r=\sqrt R$ and $\delta=1/r$. A finite angular partition and a rotation reduce the proof to a kernel supported in a small cone about the positive $t$ axis. Partition the square containing $E$ and the region where $\MR f$ can be nonzero into squares of side $c_0 R$, with $c_0>0$ sufficiently small. There are boundedly many pairs. By subadditivity we may fix one pair $Q_y,Q_x$, replace $f$ by $f\ind_{Q_y}$ and estimate the level set in $Q_x$ at a fixed multiple of $h$. We retain the notation $f,E,h$ for the restricted problem. For every pair on which the kernel can be nonzero, the annular support and the cone condition give
\Be\label{e:away}
             t_x-t_y\sim R
\Ee
for $x,y$ in small fixed enlargements of $Q_x,Q_y$, respectively. Translate the coordinates so that $Q_x$ lies in $0\le t_x<R$ and both squares are in a disc of radius $C R$. The coordinate of a direction will be the slope $\sigma=dz/dt$, in $[-1/2,1/2)$. Divide this interval into $r$ equal intervals $\theta$. Use a smooth partition of unity with terms supported in fixed enlargements of these intervals on the angular support of the kernel. Only a fixed smaller chart is needed for the nonzero terms. Write $S_{\theta,\rho}$ for the pieces as in Lemma~\ref{l:fourier}.

For each unit lattice square meeting $\{x\in Q_x:\MR f(x)>h\}$ choose one point $x$ of that set. Assume that the level set in $Q_x$ is nonempty. Denote the set of chosen points by $\mathcal X$ and put
\Bes
 F=\#\mathcal X,\qquad N=|E|,\qquad \mu=F/R^2\,.
\Ees
Write $X=(z_0,t_0)$ for the lower left vertex of the square containing $x$. The map $x\mapsto X$ is injective. We count the vertices $X$ but evaluate the convolutions at $x$. For each $x\in\mathcal X$ choose $\rho(x)\in[1,2]$ with $|S_{\rho(x)}f(x)|>h$ and choose $g(x)\in\C$ of modulus one to cancel the phase of this value. Then
\Bes
 \left|\sum_{x\in\mathcal X}g(x)\sum_\theta S_{\theta,\rho(x)} f(x)\right|>hF\,.
\Ees
These choices remain fixed. Since the level set has measure at most $F$, it suffices to prove $K\lc_\eps R^\eps$ for every $\eps>0$, where
\Be\label{e:Knew}
               K=\frac{h^6 F^4}{N^4}=
                    \left(\frac{h^{3/2}F}{N}\right)^4 .
\Ee
Since $F\ge1$ and $N>0$, we have $h\lc N/R^{3/2}$ and $F\lc R^2$, hence $K\lc N^2/R$. When $N\ge R^{-20}$ we also have $K\lc h^6R^{88}$. We may therefore assume $N\ge R^{-20}$ and $h\ge R^{-40}$.

\subsection{Conventions on scales and losses}\label{s:conv}
We argue by contradiction along a sequence on which $K\ge R^{100\varepsilon_0}$, $R\to\infty$, for some $0<\varepsilon_0<1/100$. There will be at most $M=\lceil 4/\varepsilon_0\rceil+10$ repetitions. We use the grids
\Be\label{e:mesh}
 \mathcal G_m=\{0,1/m,\ldots,1\},\quad
 L_a=2^{\lfloor a\log_2 R\rfloor},\quad
 \mathcal S_m=\{L_a^{-1}:a\in\mathcal G_m,\ a\le1/2\},
\Ee
where $m\ge2$ is a power of two. Thus $R^a/2<L_a\le R^a$. Subdivide the slope interval into $L_a$ equal intervals at level $a$. These grids are nested.

In Sections~\ref{s:iteration}--\ref{s:radon17} we use the following convention. Take $m$ tending to infinity sufficiently slowly as $R$ tends to infinity along the sequence. We write $A\ls B$ or $B\gs A$ if $A\le R^{o(1)}B$ along this sequence. Thus $R^{O(1/m)}$ and $(\log(2R))^{C(m)}$ are admissible for each fixed choice of the function $C(m)$. An equality with $R^{o(1)}$ allows both inequalities. In particular, if the proof requires estimates with arbitrarily small losses on finite configurations at fixed $m$, we first impose loss at most $R^{1/C(m)}$ in each such estimate. One can take $C(m)$ as large as needed for the finite number of uses on that grid. We then choose $R$ large depending on $m$. Equivalently we take a diagonal sequence of counterexamples. The estimates used to choose the sequence are uniform in $E,f,\mathcal X,\rho,g$ and the rectangle selections below. We track losses that are repeated as $m$ grows.

We suppress additive errors from truncating rapidly decreasing functions. More precisely, before a truncation we fix a power $J>0$ and make the total error $O_J(R^{-J})$ after summing over all indices in the estimate in question. At fixed $m$ the number of terms and the norms of the intervening matrices grow at most polynomially in $R$. Thus we can first increase the decay exponent by the required amount. In the original pairing an error $O(R^{-100})$ is sufficient since $hF\ge R^{-40}$.

\subsection{Rectangular cutoffs}
Spatial dimensions of rectangles and strips will often be given in units of $R$. For $s,w\in\mathcal S_m$ with $sw\ge\delta$ and an angular interval $I$ of length $w$ in the grid, use a smooth partition of unity on the grid of rectangles of length $sR$ and width $swR$ parallel to the direction of $I$. The functions are nonnegative, supported on the doubles, with derivatives of orders $i,j\ge0$ along and across the rectangle bounded by $C_{i,j}(sR)^{-i}(swR)^{-j}$. All rectangles used are in a fixed large disc of radius $O(R)$. A partition with these properties is obtained by scaling, rotating and translating the tensor product of a fixed nonnegative bump whose integer translates sum to one. We always use the same partition for a given grid. For any selection of rectangles write $m_{s,w,I}$ for the sum of their partition functions. We can make this sum one on a union of grid rectangles by also selecting their neighbors within a fixed distance in grid units. Let $I_w(\theta)$ be the ancestor of $\theta$ of length $w$. Form $m_\theta:\R^2\to[0,1]$ using a common list of factors
\Be\label{e:masks}
          m_{s,w,I_w(\theta)}\qquad\hbox{or}\qquad
          1-m_{s,w,I_w(\theta)} .
\Ee
In each factor the scales and the choice in~\eqref{e:masks} are fixed across $\theta$. The selection depends on $\theta$ only through $I_w(\theta)$ and may vary between factors. Allow at most $M+1$ factors per pair $(s,w)$. The empty product is one.

For $\mathbf m=(m_\theta)_\theta$ define the pairing
\Be\label{e:pairbase}
       \mathcal I(\mathbf m)=\sum_{x\in\mathcal X} g(x)
          \sum_\theta S_{\theta,\rho(x)}(m_\theta f)(x).
\Ee
Except at the initial step, choose one factor of the form $m_{s,w,I_w(\theta)}$ in~\eqref{e:masks}. We call it the distinguished factor. Split this factor according to the grid square $P$ of side $sR$ containing the center of each selected rectangle. In this way $m_\theta=\sum_P m_\theta^P$, where $m_\theta^P$ is supported in $C P$. These enlarged squares have bounded overlap. Let $\mathcal R$ denote the family of selected rectangles of this factor, counting the angular interval as part of the label. Put
\Be\label{e:stageL}
                   L=C_0 w\#\mathcal R/\mu .
\Ee
For each $P$ let $\mathcal X_P$ be the subset of $\mathcal X$ in the union of strips of width $C w R$ about the axes of the rectangles assigned to $P$. By the physical support of each kernel the summation in $x$ for this $P$ can be restricted to $\mathcal X_P$, even after inserting arbitrary further factors on $y$. Since $wR\ge r$, counting unit squares gives
\Be\label{e:LF}
                      \sum_P\#\mathcal X_P\le L F
\Ee
with a fixed $C_0$, since each rectangle accounts for at most $C_0wR^2$ vertices and $\mu=F/R^2$. Here a strip is counted only in the bounded observation region. Initially take $m_\theta=1$, a single $P$ of side $R$ containing $E$, $\mathcal X_P=\mathcal X$ and $s=L=1$.

The next lemma separates the part of the pairing that already satisfies the required bound from a sum over selected rectangles. By~\eqref{e:LF}, $L$ bounds the average number of squares $P$ associated with an observation point. The quantity $sL^2$ will decrease at each repetition.

\begin{lemma}\label{l:stage}
Suppose $sL^2\le1$ and that the current product $m_\theta$ has at most $M$ factors for each pair of scales. Put $B=R^{\varepsilon_0}/\sqrt s$. For all sufficiently large $R$ on the sequence of Section~\ref{s:conv}, one can select families $\mathcal R_{s',w'}$ of rectangles, with their direction intervals, for $s',w'\in\mathcal S_m$, $s'w'\ge\delta$, such that
\Be\label{e:markmain}
 w'\#\mathcal R_{s',w'}\le
          R^{\varepsilon_0/3}\frac{\mu L}{B\sqrt{s'}}.
\Ee
We call these rectangles marked. If $m'_{s',w',I}$ is the sum of their partition functions at the indicated scales and direction, set
\Bes
 n_\theta=\prod_{\substack{s',w'\in\mathcal S_m\\s'w'\ge\delta}}
      (1-m'_{s',w',I_{w'}(\theta)})\,.
\Ees
For $\mathbf n=(n_\theta)_\theta$, the sum $\mathcal I(\mathbf m\mathbf n)$, defined by~\eqref{e:pairbase} with $m_\theta$ replaced by $m_\theta n_\theta$, satisfies
\Be\label{e:residual}
             |\mathcal I(\mathbf m\mathbf n)|^6
                    \le R^{4\varepsilon_0} N^4 F^2 .
\Ee
\end{lemma}

We deduce Lemma~\ref{l:stage} from Lemma~\ref{l:subset} in Section~\ref{s:frames}. Sections~\ref{s:delmix}--\ref{s:radon17} prove the latter lemma.

\begin{proof}[Proof of Proposition \ref{p:vertex} given Lemma \ref{l:stage}]
Initially $|\mathcal I(\mathbf m)|>hF$. Suppose $|\mathcal I(\mathbf m)|\gs hF$ at the current step. By~\eqref{e:Knew} and~\eqref{e:residual},
\Bes
 \frac{|\mathcal I(\mathbf m\mathbf n)|^6}{(hF)^6}\le\frac{R^{4\varepsilon_0}}K
                                  \le R^{-96\varepsilon_0}\,.
\Ees
Thus $|\mathcal I(\mathbf m(1-\mathbf n))|\ge|\mathcal I(\mathbf m)|/2$ for large $R$. Enumerate the new factors $m'_{s',w',I_{w'}(\theta)}$ as $q_{1,\theta},\ldots,q_{J,\theta}$ in a fixed order. Since
\Bes
 1-n_\theta=\sum_{j=1}^J q_{j,\theta}\prod_{i<j}(1-q_{i,\theta}),
 \qquad J\le(\#\mathcal S_m)^2,
\Ees
one summand gives a pairing of modulus at least $|\mathcal I(\mathbf m)|/(2J)$. Multiply $m_\theta$ by this summand and distinguish $q_{j,\theta}$ at the next step. The identity holds at the original radii $\rho(x)$, so we can regroup the rectangles by squares of side $s'R$ even if $s'>s$. With the definition~\eqref{e:stageL},~\eqref{e:markmain} gives
\Bes
               s'(L')^2\le C_0^2 R^{2\varepsilon_0/3}L^2/B^2
                              \le R^{-\varepsilon_0}sL^2 .
\Ees
A nonzero pairing needs at least one rectangle, and then $s'(L')^2\gc s'(w')^2\ge\delta^2=R^{-1}$. We thus reach a contradiction in fewer than $M$ steps. The total loss in the pairing over these steps is $R^{o(1)}$. This proves the proposition.
\end{proof}

\section{Sampling the radii and expanding into wave packets}\label{s:frames}

Fix a step of Lemma~\ref{l:stage}. We expand $\mathcal I(\mathbf m\mathbf n)$ while leaving the factors $n_\theta$ unspecified. Each term will be a pairing of two finite sequences. One sequence depends on the chosen radii and the points of $\mathcal X$, the other on the functions $m_\theta^P n_\theta f$. This separation will let us choose the marked rectangles after estimating the first sequence. We use successive Fourier series as in~\cite[Sections 2--4]{ZZ}.

\subsection{Discretizing the radius on a square of side \texorpdfstring{$sR$}{sR}}
For $x\in\mathcal X$ let $c=c(x)$ be an index of the nearest point to $\rho(x)$ on the grid
\Bes
 \rho_c=1+\frac c{sR},\qquad c\in\{0,\ldots,sR\}\,.
\Ees
Resolve ties by taking the smaller index. In particular, the same $c(x)$ is used for every $P$ containing a relevant part of the support of $f$. If $y_P$ is the center of $P$, the factor which multiplies the phase at $\rho_c$ is
\Bes
 \ee{(\rho(x)-\rho_c)|x-y_P|}
 \ee{(\rho(x)-\rho_c)(|x-y|-|x-y_P|)} .
\Ees
To expand the second exponential, put $v=(y-y_P)/(sR)$. Multiply by a smooth compactly supported function of $v$ equal to one on the rescaled $CP$, and by a smooth function of $(x-y)/R$ equal to one on the support of $a$ and supported away from zero. On this support, for every multi-index $\alpha$ with $|\alpha|\ge1$,
\Bes
 \big|\partial_v^\alpha\big[(\rho(x)-\rho_c)|x-y_P-sRv|\big]\big|
 \lc_\alpha |\rho(x)-\rho_c|(sR)^{|\alpha|}R^{1-|\alpha|}\lc_\alpha1\,.
\Ees
Expand the resulting function on a fixed square of side $D$ containing its support in the interior. The coefficient at $q\in\Z^2$ is $O_J((1+|q|)^{-J})$ for each $J>0$, uniformly in $x,P$. At this mode $f(y)$ is multiplied by $\ee{q\cdot y/(DsR)}$. Absorb the scalar $\ee{-q\cdot y_P/(DsR)}$, the first exponential and the Fourier coefficient into $g(x)$. After factoring out a summable majorant we obtain functions $g_{P,c}:\mathcal X\to\C$ with
\Be\label{e:testsnew}
         |g_{P,c}(x)|\le
                 \ind_{\mathcal X_P}(x)\ind_{\{c(x)=c\}} .
\Ee
The functions $g_{P,c}$ are independent of $\theta$ and $n_\theta$.

We next expand in the vertical frequency. In this section $\xi\in\R$ denotes horizontal frequency and $\tau\in\R$ denotes vertical frequency. Write $\phi_c(\xi)=(\rho_c^2-\xi^2)^{1/2}$ for $|\xi|<\rho_c$. Choose $\chi\in C_c^\infty((-1,1))$ equal to one on a neighborhood of all horizontal frequencies of the arcs under consideration. This is possible since $|\rho_c\sigma/\sqrt{1+\sigma^2}|\le2/\sqrt5$ for $|\sigma|\le1/2$. Up to a rapidly decreasing error, $K_{\theta,\rho_c}(z,t)$ is the sum over $j\in\Z$ of
\Be\label{e:poisson}
 \frac1{D_{\rm per} R}\int \ee{z\xi+t(\phi_c(\xi)+j/(D_{\rm per} R))}
           \chi(\xi)\wh K_{\theta,\rho_c}
                (\xi,\phi_c(\xi)+j/(D_{\rm per} R))\dd\xi .
\Ee
Here $(z,t)=x-y$. Indeed at fixed $\xi$ modulate the horizontal Fourier transform of the kernel in $t$ by $\ee{-t\phi_c(\xi)}$ and periodize with period $D_{\rm per} R$. The original support in $t$ and the range used in the pairing are contained in the middle half of this period for a sufficiently large fixed integer $D_{\rm per}$. Fourier series gives~\eqref{e:poisson}. The horizontal cutoff makes a negligible error by~\eqref{e:packet}.

Use $\sigma=\xi/\phi_c(\xi)$ as angular parameter. We may retain $|j|\le R^{o(1)}$ and $|\sigma-\sigma_\theta|\le R^{o(1)}/r$, where $\sigma_\theta$ is the midpoint of $\theta$. To verify this, put $\omega(\sigma)=(\sigma,1)/\sqrt{1+\sigma^2}$ and write
\Bes
 \zeta=\rho_c\omega(\sigma)+(0,j/(D_{\rm per}R)),\quad
 e_\theta=\omega(\sigma_\theta),\quad
 d=R|\zeta\cdot e_\theta-\rho_c|+r|\pi_\theta\zeta|\,.
\Ees
Comparison of the horizontal coordinates in $|\zeta-\rho_c e_\theta|\le 2d/r$ gives $r|\sigma-\sigma_\theta|\lc d$. Projecting onto $e_\theta$ and using $1-\omega(\sigma)\cdot e_\theta\lc|\sigma-\sigma_\theta|^2$, we get
\Bes
 |j|\lc d+R|\sigma-\sigma_\theta|^2\lc d+d^2\,.
\Ees
The tails are summable by increasing the decay exponent in~\eqref{e:packet}. Differentiation in $r(\sigma-\sigma_\theta)$ introduces only polynomial factors in $1+d$, by the scaled integral in the proof of Lemma~\ref{l:fourier}. Thus we can use a smooth partition at angular width $1/r$, centered at $\sigma_\theta+\Delta$, with $\Delta$ an integer multiple of $1/r$ of size at most $R^{o(1)}/r$. Take the partition supported within $3/(4r)$ of each shifted center in the slope parameter. The shifts in a given term are the same for all $\theta,c,P$.

In these truncations and the ones below, to obtain a tail $R^{-J}$ for fixed $J$ one may first use a cutoff $R^\eta$ for any fixed $\eta>0$ and then let $\eta$ decrease sufficiently slowly. This also applies to the first Fourier series. If the amplitude varies, the estimates are uniform for a family with common bounds for each derivative. Only subpower losses and subpower numbers of terms are introduced. Absorb $\ee{jt_x/(D_{\rm per}R)}$ into $g_{P,c}(x)$ and set
\Bes
 f_1(y)=\ee{q\cdot y/(DsR)-jt_y/(D_{\rm per}R)}f(y)\,.
\Ees
With $q,j,\Delta$ fixed, the resulting term is
\Be\label{e:extterm}
 \frac1R\sum_{P,c}\sum_x g_{P,c}(x)
      \sum_\theta\int \ee{z_x\xi+t_x\phi_c(\xi)} b_{\theta,c}(\xi)
            \wh{m_\theta^P n_\theta f_1}(\xi,\phi_c(\xi))\dd\xi .
\Ee
Here $b_{\theta,c}(\xi)$ is the product of $D_{\rm per}^{-1}$, $\chi(\xi)$, the sampled multiplier in~\eqref{e:poisson} and the chosen angular partition function. The functions $b_{\theta,c}$ are supported where $|\xi/\phi_c(\xi)-\sigma_\theta-\Delta|\le3/(4r)$ and have derivatives of order $i$ bounded by $R^{o(1)}r^i$ for each fixed $i$. In~\eqref{e:extterm} and in the packet formulas $n_\theta$ may still be chosen arbitrarily among the new products.

\subsection{Successive Fourier series}\label{s:framechain}
In~\eqref{e:extterm} the integration is over a short arc. To express its contribution at $x$ in terms of packets localized along lines, we pass from one angular scale to the next. Put $l=1/2$, so that $L_l=r$. For each $(P,c)$ construct a graph with levels $a\in\mathcal G_m\cap[0,l]$. For a slope interval $\theta_a$ at level $a\in\mathcal G_m$ let $\sigma_a$ be its midpoint and $\xi_a$ the point with $\xi_a/\phi_c(\xi_a)=\sigma_a+\Delta$. Then $\phi'_c(\xi_a)=-(\sigma_a+\Delta)$. The ancestor intervals are always those of the original $\theta$. At level zero $\theta_0$ is the whole slope interval, and the vertices $\Pi_0=X=(z_0,t_0)$ correspond to $x\in\mathcal X_P$ with $c(x)=c$. At $0<a\le l$ use vertices
\Bes
       \Pi_a=(\theta_a,t_a,z_a),\qquad
       t_a=L_a^2\lfloor t_0/L_a^2\rfloor,\qquad
       z_a\in (L_a/D_0)\Z .
\Ees
Here $D_0$ is a sufficiently large fixed integer. For consecutive levels $b=a+1/m$, compatibility means $\theta_b\subset\theta_a$ and $[t_a,t_a+L_a^2)\subset[t_b,t_b+L_b^2)$. In particular $t_l=0$ since $0\le t_0<R$. The affine function tangent to $\phi_c$ at $\xi_b$ is
\Bes
 P_b^c(\xi)=\phi_c(\xi_b)+\phi'_c(\xi_b)(\xi-\xi_b)\,.
\Ees

Take $\psi\in C_c^\infty((-8,8))$ equal to one on $[-2,2]$ and take $D_0$ greater than four times the diameter of its support. Write
\Bes
 \psi_V(\xi)=L_b^{1/2}\psi(L_b(\xi-\xi_b))
                              \ee{-z_b(\xi-\xi_b)},\quad V=\Pi_b .
\Ees
For $U=\Pi_a,V=\Pi_b$, $a>0$, the matrix from $b$ to $a$ has entries
\Be\label{e:delM}
 M_{ab}(U,V)=\frac{L_a^{1/2}}{D_0}
       \int \ee{z_a(\xi-\xi_a)+(t_a-t_b)P_b^c(\xi)}
                                                     \psi_V(\xi)\dd\xi .
\Ee
For $a=0$ omit the prefactor and replace $z_a(\xi-\xi_a)$ by $z_0\xi$. Set incompatible entries to zero. We also set the entries to zero unless
\Be\label{e:deledge}
   |u_{ab}|\le R^{\eta_R},\qquad
   u_{ab}=\frac{z_a-z_b+(t_a-t_b)\phi_c'(\xi_b)}{L_b},
\Ee
where $\eta_R$ tends to zero sufficiently slowly. These are the edges of the graph. We retain only reachable vertices.

We verify that these matrices give the integral in~\eqref{e:extterm}. The phase splits according to
\Bes
 z_x\xi+t_x\phi_c(\xi)=z_0\xi+(z_x-z_0)\xi+(t_x-t_0)\phi_c(\xi)
            +\sum_{b=a+1/m}(t_a-t_b)\phi_c(\xi)\,,
\Ees
where the sum is over the consecutive levels from $0$ to $l$.  Expand the factors due to $z_x-z_0,t_x-t_0$ in their exponential series, separating the bounded offsets from the frequencies. For each step on the angular chain use the expansion of
\Bes
            \ee{(t_a-t_b)(\phi_c(\xi)-P_b^c(\xi))}.
\Ees
For its term of degree $j\ge0$ the two factors, apart from $(2\pi i)^j/j!$, are
\Bes
 \left(\frac{t_a-t_b}{L_b^2}\right)^j
 \quad\text{and}\quad \big[L_b^2(\phi_c(\xi)-P_b^c(\xi))\big]^j\,.
\Ees
The factor involving $t_a-t_b$ is a diagonal contraction on the rows since $t_a$ determines $t_b$ and $0\le t_a-t_b<L_b^2$. We incorporate the power of $L_b^2(\phi_c-P_b^c)$ into $b_{\theta,c}$ at level $l$. Indeed $L_b^2|\phi_c-P_b^c|\lc1$ throughout the original frequency support at $\theta$. After extracting constants with sum $O(1)^m$, these factors have modulus at most one, and derivatives of any fixed order in $r\xi$ bounded by a power of the series indices, with constants depending on $m$ and the order. Truncation at $\lceil\log R\rceil$ in each series suffices by factorial decay. The terminal amplitude, denoted by $\widetilde b_{\theta,c}$, therefore has the same derivative bounds as $b_{\theta,c}$.

For the last level let
\Bes
 q_{\theta,P}=m_\theta^P n_\theta f_1,\qquad
 F_{\theta,P,c}(\xi)=\widetilde b_{\theta,c}(\xi)
                       \wh q_{\theta,P}(\xi,\phi_c(\xi))\,.
\Ees
Extend $F_{\theta,P,c}$ by zero to the interval of length $D_0/r$ centered at $\xi_l$. Multiply its Fourier series there by $\psi(r(\xi-\xi_l))$. The coefficient of $\psi_{\Pi_l}$ in this expansion is
\Be\label{e:vterminal}
 v_U=\frac{r^{1/2}}{D_0}\int
        \ee{z_l(\xi-\xi_l)}\widetilde b_{\theta,c}(\xi)
            \wh{m_\theta^P n_\theta f_1}(\xi,\phi_c(\xi))\dd\xi ,
 \qquad U=(P,c,\Pi_l).
\Ee
For $a>0$ the support of $\psi_V$ lies where the parent cutoff is one, since $L_a/L_b$ tends to zero and the shifted centers differ by at most $1/L_a$ since $|d\xi/d\sigma|\le2$. At the last level $\psi(r(\xi-\xi_l))=1$ on the support of $F_{\theta,P,c}$, since $2\cdot3/(4r)<2/r$. Fourier expansion on the parent interval after multiplication by $\ee{(t_a-t_b)P_b^c(\xi)}$ gives~\eqref{e:delM}. The last step is evaluation at the lattice point. Before truncation, integration by parts gives
\Be\label{e:delMdec}
       |M_{ab}(U,V)|\lc_J (L_a/L_b)^{1/2}(1+|u_{ab}|)^{-J}.
\Ee
For each row the number of possible directions is $O(L_b/L_a)$ and the displacements at a given direction have spacing $1/D_0$. Thus absolute row sums are $O((L_b/L_a)^{1/2})$ and omission of the other entries in~\eqref{e:deledge} gives a negligible error by the preceding truncation convention. This proves convergence also if one first uses finite terminal series. Along any path,
\Be\label{e:delpath}
                 |z_0-z_a-(t_0-t_a)\sigma_a|\ls L_a .
\Ee
Indeed, when passing from $a$ to $b$, we add
\Bes
 z_a-z_b-(t_a-t_b)(\sigma_b+\Delta)
     +(t_a-t_b)\Delta+(t_0-t_a)(\sigma_a-\sigma_b)
\Ees
to the signed expression in~\eqref{e:delpath}. The three terms have sizes at most $R^{\eta_R}L_b$, $L_b^2|\Delta|$ and $O(L_a)$, respectively. Summing over the levels gives~\eqref{e:delpath} since $L_b|\Delta|\ls1$. In particular there are only polynomially many vertices.

Consequently each term of the pairing, apart from scalar factors of total modulus $\ls1$ and negligible errors, is
\Be\label{e:coeff}
               R^{-1}\sum_U a_U v_U .
\Ee
More explicitly, let $M_{ab}$ act on the disjoint union of the graphs, preserving $P,c$, and let $\mathsf C_a$ be the diagonal matrices of row factors of modulus at most one from the series above. For the vector of values $g_{P,c}(x)$ in~\eqref{e:testsnew}, the coefficient vector is
\Bes
 (a_U)_U=\big(\mathsf C_0M_{0,1/m}\cdots \mathsf C_{l-1/m}M_{l-1/m,l}\big)^{\mathsf T}
                          (g_{P,c}(x))_{P,c,x}\,.
\Ees
The transpose appears because the pairing is bilinear. Only $v_U$ depends on the new choices of $n_\theta$. The whole reduction uses only $R^{o(1)}$ terms.

\subsection{Energy and localization}
Put
\Be\label{e:eunit}
                  e_U=|a_U|^2/R,\qquad e(\mathcal D)=
                                    \sum_{U\in\mathcal D}e_U .
\Ee
For every set $\mathcal D$ of terminal indices,
\Be\label{e:fwd}
       \left|R^{-1}\sum_{U\in\mathcal D} a_U v_U\right|^2
                                  \ls s N e(\mathcal D).
\Ee
Cauchy--Schwarz gives
\Bes
 \left|R^{-1}\sum_{U\in\mathcal D} a_U v_U\right|^2
             \le \frac{e(\mathcal D)}{R}\sum_U |v_U|^2\,.
\Ees
For fixed $P,c,\theta$, summing over all $z_l\in(r/D_0)\Z$ before restricting to reachable vertices, Parseval's identity gives
\Bes
 \sum_{z_l}|v_{(P,c,\Pi_l)}|^2
                  =D_0^{-1}\int|F_{\theta,P,c}(\xi)|^2\dd\xi\,.
\Ees
It thus remains to prove $\sum_U |v_U|^2\ls s R N$. We first show that every $q\in L_2(\R^2)$ supported in $CP$ satisfies
\Be\label{e:sampenergy}
         \sum_c\int |\wh q(\xi,\phi_c(\xi))|^2\dd\xi
                                      \lc sR\|q\|_2^2
\Ee
on the fixed chart. For fixed $\xi$ choose a smooth cutoff equal to one on the vertical support interval of $q$, with support and derivative estimates at scale $sR$. Multiplication by this cutoff reproduces $q$. Take its Fourier transform in the vertical variable and apply Cauchy--Schwarz to obtain
\Bes
 |\wh q(\xi,\phi_c(\xi))|^2\lc
       \int \frac{sR\,|\wh q(\xi,\tau)|^2}
          {(1+sR|\tau-\phi_c(\xi)|)^2}\dd\tau .
\Ees
The heights are separated by at least $1/(sR)$, since $\partial_\rho(\rho^2-\xi^2)^{1/2}\ge1$. Sum in $c$ and use Plancherel.

To sum over $\theta$, group the angles by the finest grid used in any factor of $m_\theta^P n_\theta$, taking the whole chart if there are no such factors. For a grid interval $I$ the product is independent of $\theta\subset I$. Denote it by $p_{P,I}$. At the initial step, with a single $P$, include a fixed smooth function supported in $CP$ and equal to one on $E$.

We can restrict $\wh f_1$ to a fixed annulus and to directions within $R^{o(1)}|I|$ of $I$. Indeed, each rectangle has both side lengths at least $r$. Bounded overlap and the product rule give
\Bes
 |\partial^\alpha p_{P,I}|\lc_{m,\alpha}r^{-|\alpha|},\qquad
 |\wh p_{P,I}(\zeta)|\lc_{m,J}(sR)^2(1+r|\zeta|)^{-J}\,.
\Ees
For fixed $m$ and $\eta>0$, take the annulus to contain the sampled arcs in its interior and the angular enlargement to contain their $R^\eta/r$ neighborhoods, including the shift $\Delta$. In the convolution $\wh p_{P,I}*\wh f_1$ at a sampled frequency, Cauchy--Schwarz bounds the omitted part by
\Bes
 \|\wh p_{P,I}\ind_{\{r|\zeta|>R^\eta\}}\|_2\|f_1\|_2\,.
\Ees
Increasing $J$ makes this smaller than any prescribed power of $R^{-1}$ times $\|f_1\|_2$. We let $\eta$ decrease as in Section~\ref{s:conv}.

Denote the resulting Fourier projection by $\mathcal P_I$. For fixed $c$, the supports of $\widetilde b_{\theta,c}$ have bounded overlap. Thus Parseval's identity above and~\eqref{e:sampenergy} give
\begin{align*}
 \sum_U |v_U|^2
 &\ls \sum_{P,I,c}\int
     |\wh{p_{P,I}\mathcal P_I f_1}(\xi,\phi_c(\xi))|^2\dd\xi\\
 &\ls sR\sum_{P,I}\|p_{P,I}\mathcal P_I f_1\|_2^2
 \ls sR\sum_I\|\mathcal P_I f_1\|_2^2\ls sRN\,.
\end{align*}
Here the sets $CP$ have bounded overlap and the frequency regions for $\mathcal P_I$ overlap at most $R^{o(1)}$ times. This proves~\eqref{e:fwd}.

For the fourth moment estimate we need a spatial representation of the same pairing. Inverting the Fourier transform in~\eqref{e:vterminal} gives, for $y=(z,t)$, the wave packet
\Bes
 H_U(z,t)=\frac{a_U\sqrt r}{RD_0}
 \int\ee{z_l(\xi-\xi_l)-z\xi-t\phi_c(\xi)}
               \widetilde b_{\theta,c}(\xi)\dd\xi\,.
\Ees
Thus the sum on the left of~\eqref{e:fwd}, before taking the squared modulus, is
\Be\label{e:ysum}
          \sum_P\int f_1(y)\mathcal H_P(y)\dd y,\qquad
 \mathcal H_P=\sum_{U\in\mathcal D:\,P(U)=P}m_\theta^P n_\theta H_U .
\Ee
Here $P(U)$ denotes the square in the index $U=(P,c,\Pi_l)$ and $\theta=\theta_l$. We may multiply each $H_U$ by a smooth function equal to one on $Q_y$ and supported in its enlargement from~\eqref{e:away}. In this region put
\Bes
 V_U=\{(z,t): |z-z_l-t\sigma_l|\le R^{o(1)}r,\ |t|\lc R\}.
\Ees
The packets satisfy
\Be\label{e:envelnew}
                 |H_U|\ls (e_U/R^{3/2})^{1/2}\ind_{V_U},
\Ee
\Be\label{e:freqnew}
 \big||\xi'|-\rho_c\big|\le R^{o(1)}/R,\qquad
 \angle(-\xi',\omega(\sigma_l))\le R^{o(1)}/r,
\Ee
where the last line specifies frequency concentration with negligible tails. Indeed, the integration interval has length $O(1/r)$, so the integral formula gives $|H_U|\ls |a_U|/(R\sqrt r)=(e_U/R^{3/2})^{1/2}$. The derivative of the phase is
\Bes
 z_l-z-t\phi'_c(\xi)=z_l-z+t\sigma_l+O(R^{o(1)}r)\,.
\Ees
After rescaling the interval to unit length, repeated integration by parts gives rapid decay outside the stated strip. We multiply by a smooth function supported on a slightly enlarged strip and retain the notation $H_U$. This changes~\eqref{e:ysum} by a negligible additive error. Before the spatial restrictions the Fourier transform was a measure on the negative of the sampled arc. The two spatial factors spread this measure by $\ls 1/R$ along the strip axis and $\ls1/r$ across it, up to rapidly decreasing tails. The radial error from the transverse displacement is $\ls r^{-2}=1/R$, since the arc directions differ from the axis by $\ls1/r$. This proves~\eqref{e:freqnew}. Parallel translates for fixed $\theta,c,P$ have overlap $\ls1$ by the grid of $z_l$. The minus sign in~\eqref{e:freqnew} comes from the Fourier transform of $q_{\theta,P}$ in~\eqref{e:vterminal}.

\subsection{The estimate for a subset of the terminal indices}
The factor $e(\mathcal D)$ in~\eqref{e:fwd} will cancel against the reciprocal energy in the next estimate. We need the estimate on a subset because the locations of the packets may vary considerably even when their coefficients have comparable moduli.
\begin{lemma}\label{l:subset}
Fix $\eta>0$ and one expansion term~\eqref{e:coeff} under the assumptions of Lemma~\ref{l:stage}. Let $\mathcal D$ be a nonempty set of terminal indices with $|a_U|\sim a_*$ for all $U\in\mathcal D$, where $a_*\ge R^{-200}$. For all sufficiently large $R$ there is a subset $\mathcal D'$ with $\#\mathcal D'\ge R^{-\eta}\#\mathcal D$ and a selection of marks with
\Be\label{e:marksub}
                w'\#\mathcal R_{s',w'}\le
                   R^\eta\frac{L\mu}{B\sqrt{s'}}
\Ee
such that, with $\mathcal H_P$ defined by~\eqref{e:ysum} on $\mathcal D'$ and $n_\theta$ formed from the marked rectangles,
\Be\label{e:sub}
         e(\mathcal D')\sum_P\|\mathcal H_P\|_4^4
                               \le R^\eta B^2 F^2 .
\Ee
Estimate~\eqref{e:sub} continues to hold for the same $\mathcal D'$ if any of the families of marked rectangles are enlarged and the factors $n_\theta$ are recomputed.
\end{lemma}

\begin{proof}[Deduction of Lemma \ref{l:stage}]
All amplitudes are polynomially bounded by~\eqref{e:delMdec}. For example, there are $O(s^{-2})$ choices of $P$, $O(sR)$ radii, $r$ terminal angles and $O(r)$ possible $z_l$ per angle by~\eqref{e:delpath}. In particular there are fewer than $R^{20}$ terminal indices for large $R$. Discard $|a_U|<R^{-200}$, with negligible error by~\eqref{e:fwd}, and use dyadic classes for the rest. In each class apply the lemma repeatedly to the unused indices. There are $O(R^\eta\log R)$ applications since each removes a fraction at least $R^{-\eta}$. Take the union of all selections for all terms in the expansions. The number of applications over all dyadic classes and all expansion terms is at most $R^{\eta+o(1)}$. By~\eqref{e:marksub} the union satisfies
\Bes
 w'\#\mathcal R_{s',w'}\le R^{2\eta+o(1)}
                   \frac{L\mu}{B\sqrt{s'}}\,.
\Ees
Choose $0<\eta<\varepsilon_0/100$. This gives~\eqref{e:markmain}, and the last assertion of Lemma~\ref{l:subset} permits us to use the same $n_\theta$ for every subset.

For a selected subset $\mathcal D'$ write $\mathcal I_{\mathcal D'}=R^{-1}\sum_{U\in\mathcal D'}a_Uv_U$. Since $|f_1|\le\ind_E$ and the sets $CP$ have bounded overlap, H\"older's inequality in~\eqref{e:ysum} yields
\Bes
 |\mathcal I_{\mathcal D'}|^4
 \lc N^3\int\Big|\sum_P\mathcal H_P\Big|^4
 \lc N^3\sum_P\|\mathcal H_P\|_4^4\,.
\Ees
Multiplying by~\eqref{e:fwd} and applying~\eqref{e:sub}, we obtain
\Bes
 |\mathcal I_{\mathcal D'}|^6\ls
 sN^4 e(\mathcal D')\sum_P\|\mathcal H_P\|_4^4
 \le sR^\eta B^2N^4 F^2\,.
\Ees
The triangle inequality over at most $R^{\eta+o(1)}$ subsets and $sB^2=R^{2\varepsilon_0}$ give
\Bes
 |\mathcal I(\mathbf m\mathbf n)|^6\le R^{7\eta+2\varepsilon_0+o(1)}N^4F^2\,.
\Ees
The discarded errors are absorbed here since $N\ge R^{-20}$ and $F\ge1$. This proves~\eqref{e:residual}.
\end{proof}

\section{A probability measure on paths}\label{s:delmix}

Suppose that Lemma~\ref{l:subset} fails for some fixed $\eta>0$ along a subsequence. At each $R$ in this subsequence fix an expansion term and a class $\mathcal D$ for which the lemma fails. Our aim is to find a large subset $\mathcal D'\subset\mathcal D$ and to count the lines carrying its packets. All choices in this section precede the choice of marked rectangles.

A path is a sequence of adjacent vertices from $X$ to $\Pi_l$ with fixed $P,c$. The coefficients $a_U$ are sums over paths and may exhibit cancellation. We therefore use paths only to estimate the distribution of the indices. One selection of paths with a large matrix norm might end at very few vertices in $\mathcal D$. We repeat the selection, limiting the probability assigned to each terminal vertex. This will give a probability on paths whose terminal probabilities are comparable, up to $R^{o(1)}$, to $e_U/e(\mathcal D')$ on $\mathcal D'$.

\subsection{Three bounds on a single transition}

Fix consecutive levels $a,b=a+1/m$ in~\eqref{e:delM}. Write $\phi=\phi_c$, $\phi'_a=\phi'_c(\xi_a)$ within a label. Put $K_1=L_b/L_a$. Take arbitrary sets of rows $\mathcal U$ and columns $\mathcal V$ and suppose each row in $\mathcal U$ has at most $B_0$ neighbors in $\mathcal V$, where $B_0\ge1$. For any complex vector $v$ on the columns with $|v|\le\ind_{\mathcal V}$, we have
\begin{align}
 |(M_{ab}v)_U|&\lc B_0 K_1^{-1/2},\quad U\in\mathcal U,\notag\\
 \sum_{U\in\mathcal U}|(M_{ab}v)_U|^6
     &\le R^{o(1)}B_0^2\#\mathcal V,\notag\\
 \sum_{\substack{U\in\mathcal U,\ U\sim V_0\\ t_a=t_*}}
                 |(M_{ab}v)_U|^2
     &\le R^{o(1)}B_0,\qquad V_0\in\mathcal V .\label{e:delstep}
\end{align}
Here $U\sim V_0$ denotes adjacency and $t_*$ is any fixed row time. The pointwise bound follows by summing~\eqref{e:delMdec} over the neighbors of $U$. We prove the sixth moment and the fixed-time square sum following~\cite[Proposition 3.1]{ZZ}. The sixth moment requires decoupling, whereas the square sum follows from Plancherel's theorem on a time slice.

Separate into blocks with given $P,c,t_b$ and $\theta_a$. Both rows and columns partition into these blocks. In a block put
\begin{align*}
 X&=(z_a+(t_a-t_b)\phi'_a)/L_a,\qquad T=(t_a-t_b)/L_a^2,\\
 \Phi(s)&=L_a^2\big(\phi(\xi_a+s/L_a)-\phi(\xi_a)
                                      -s\phi'_a/L_a\big),\\
 s_V&=L_a(\xi_b-\xi_a),\qquad X_V=z_b/L_a .
\end{align*}
At $a=0$ take $\xi_a=0$. The variables $X,T$ in this subsection are rescaled spatial coordinates. Substitution of $\xi=\xi_a+s/L_a$ in~\eqref{e:delM} gives the phase in the following formula. Up to a bounded constant and a row factor of modulus one, the untruncated matrix samples the sum of the packets
\Be\label{e:dellocal}
 K_1^{1/2}\int\ee{Xs+T P_V^\Phi(s)-X_V(s-s_V)}
                       \psi_*(K_1(s-s_V))\dd s
\Ee
at $(X,T)$, with $P_V^\Phi$ the tangent at $s_V$ and $\psi_*$ our fixed cutoff. The centers $s_V$ of distinct directions are separated by $c/K_1$, and at a given direction the $X_V$ are separated by $K_1/D_0$. The samples have integer $T$ and spacing at least $1/D_0$ on each slice. We have $0\le T<K_1^2$. Each packet has on a slice squared norm $O(1)$ and modulus bounded by
\Bes
 C_J K_1^{-1/2}
 \big(1+|X-X_V+T\Phi'(s_V)|/K_1\big)^{-J}.
\Ees
On its frequency support the tangent differs from the curve by $O(K_1^{-2})$. The second derivative of $\Phi$ has upper and lower bounds in absolute value and a uniform Lipschitz bound on a neighborhood of the centers, by the formula for the circle. If an extension to a larger interval is needed, extend the second derivative by constants at the ends.

\medskip\noindent\textit{A weighted integral.}
We prove a version of~\cite[Lemma 3.3]{ZZ}. In one block put $H=K_1$, denote the functions in~\eqref{e:dellocal} by $G_V$ and let $G=\sum_{V\in\mathcal V} v_V G_V$, $|v_V|\le1$. For a fixed large number $D$ set
\begin{align*}
 u_V(X,T)&=(X-X_V+T\Phi'(s_V))/H,\\
 m(X,T)&=\sum_{V\in\mathcal V}(1+|u_V(X,T)|)^{-D},
                \qquad W(T)=(1+|T|/H^2)^{-2}.
\end{align*}
For any $\epsilon'>0$ we claim
\Be\label{e:weightedpacket}
 \mathcal I(G):=\iint |G(X,T)|^6\frac{W(T)}{m(X,T)^2}\dd X\dd T
               \lc_{D,\epsilon'} H^{\epsilon'}\#\mathcal V .
\Ee
An empty family contributes zero. The constants may depend on the separation and curvature bounds. Write $z_B=(X_B,T_B)$ for the center of a square below. There are $O(H)$ directions. In each direction the translates are separated by $H/D_0$, so $\|m\|_\infty\lc_D H$. Integration first in $X$ gives $\iint mW\lc_D H^3\#\mathcal V$. Since $|G|\lc_D H^{-1/2}m$, we have
\Bes
 \mathcal I(G)\lc_D H^{-3}\|m\|_\infty^3\iint mW
                      \lc_D H^3\#\mathcal V\,.
\Ees
This suffices for bounded $H$. We give the iteration for large $H$.

Take a small fixed dyadic $\rho$ and suppose first that the centers lie in an interval of length one, centered at zero. Partition it into intervals $\alpha$ of length $\rho$. Denote the subsums over $s_V\in\alpha$ by $G_\alpha,m_\alpha$. With $s_\alpha$ the midpoint use
\begin{align*}
 X'&=\rho(X+T\Phi'(s_\alpha)),\qquad T'=\rho^2 T,\\
 \Phi_\alpha(v)&=\rho^{-2}
  \big(\Phi(s_\alpha+\rho v)-\Phi(s_\alpha)-\rho v\Phi'(s_\alpha)\big).
\end{align*}
The new centers are $(s_V-s_\alpha)/\rho$, the positions are $\rho X_V$ and the new width is $\rho H$. Substitution in~\eqref{e:dellocal} gives $|G_\alpha|=\rho^{1/2}|G'_\alpha|$ with unchanged cutoff and the same separation bounds in the new units. Both $u_V$ and $T/H^2$ are unchanged in these units. The Jacobian is $\rho^3$, so the integral of $|G_\alpha|^6 W/m_\alpha^2$ is exactly $\mathcal I(G'_\alpha)$.

We may suppose the oscillation of $\Phi''$ to be at most $\rho^2$. First split the original bounded interval into sufficiently short intervals of equal length, depending only on $\rho$ and the uniform Lipschitz bound for $\Phi''$. Rescale each by the formula just given with its length in place of $\rho$. This costs a fixed constant once, by the triangle inequality and the bound $m\ge m_\alpha$ for any subfamily. The oscillation bound persists under every further rescaling.

Let $H\ge C\rho^{-2}$, with $C$ sufficiently large. Let $B$ be a square of side $\rho^{-2}$ centered at $z_B$ in the $(X,T)$ plane. The parabola decoupling theorem~\cite[Theorem 1.1]{BD} gives, for any $\tau>0$ and fixed $J$,
\Be\label{e:localBD}
 \int_B |G|^6\lc_{\tau,J}\rho^{-\tau}
   \left(\sum_\alpha
    \left(\int |G_\alpha(z)|^6(1+\rho^2|z-z_B|)^{-J}
                      \dd z\right)^{1/3}\right)^3 .
\Ee
Indeed multiply the functions by a common Schwartz function of $\rho^2(z-z_B)$ with compact Fourier support and modulus at least one on $B$. Each term before multiplication has frequency support on its tangent over $|s-s_V|\lc H^{-1}$. The graph differs by $O(\rho^2)$ from the quadratic with the same derivatives through order two at zero. The same bound holds for the tangent pieces, including their ends. After multiplication the frequency boxes have dimensions $O(\rho)\times O(\rho^2)$ along this parabola. An affine normalization and the theorem with a smaller loss exponent give~\eqref{e:localBD}. For fixed enlargements of the boxes one may separate the intervals into boundedly many classes, so each cap in the theorem meets only one piece in a class. The cuts in the horizontal frequency are bounded on $L_6$ by the one dimensional interval multiplier theorem.

Write $I_\alpha$ for the integral inside the sum in~\eqref{e:localBD}. Since $m=\sum_\alpha m_\alpha$, H\"older's inequality gives, omitting empty groups,
\Bes
 \left(\sum_\alpha I_\alpha^{1/3}\right)^3
 =\left(\sum_\alpha m_\alpha(z_B)^{2/3}
        \left(\frac{I_\alpha}{m_\alpha(z_B)^2}\right)^{1/3}\right)^3
 \le m(z_B)^2\sum_\alpha\frac{I_\alpha}{m_\alpha(z_B)^2}\,.
\Ees
On $B$ the weights $m,W$ are comparable to their central values. More generally the ratios in either direction between values at $z,z_B$ of $m_\alpha$ and of $W$ are bounded by a constant times $(1+\rho^2|z-z_B|)^{D+2}$, by $H\ge C\rho^{-2}$ and bounded slope. Multiply~\eqref{e:localBD} by $W(T_B)/m(z_B)^2$, take $J>3D+12$, and sum over a tiling by $B$. The remaining weights have bounded sum. We get
\Bes
       \mathcal I(G)\le C_{\tau,D}\rho^{-\tau}
                              \sum_\alpha \mathcal I(G'_\alpha).
\Ees
The constant is independent of $\rho,H$ under the stated bounds. Choose $\tau=\epsilon'/2$ and then $\rho$ small enough that $C_{\tau,D}\le\rho^{-\tau}$. Iterate until the width is below $C\rho^{-2}$. The final width is at least one, and the families at each depth partition the original family. This proves~\eqref{e:weightedpacket}.

\medskip\noindent\textit{Sampling at the rows.}
Fix $\eta_R=\gamma>0$. At each sample at most $B_0$ terms satisfy $|u_V|\le R^\gamma$. By separation the others contribute $O_D(HR^{-(D-1)\gamma})$ to $m$, bounded for $D$ large in terms of $\gamma$. Thus $m\lc B_0$ and $W\gc1$ there. Since $G$ has Fourier support in a fixed compact set, a Schwartz convolution reproduces $G$. H\"older's inequality gives $|G|^6\lc |G|^6*\Psi$ for a rapidly decreasing $\Psi\ge0$. The ratio of the weights $W/m^2$ at two points grows at most polynomially in their distance.

Summing the convolution bound over the separated samples in a block gives
\Bes
        \sum_{\mathcal U}|G(X,T)|^6\lc_D B_0^2\mathcal I(G)\,.
\Ees
Indeed, for $z=(X,T)$ the sum of $\Psi(z-z_*)W(T_*)/m(z_*)^2$ over the samples $z_*=(X_*,T_*)$ is bounded by a constant times $W(T)/m(z)^2$. Sum over the blocks and take $\epsilon'$ small.

To prove the square sum in~\eqref{e:delstep}, fix $V_0$ and a nonempty slice $t_a=t_*$ of its neighboring rows. All these samples belong to one block. At time $T$ the adjacency condition is
\Bes
 |X-(X_V-T\Phi'(s_V))|\le R^\gamma H\,.
\Ees
The smallest and largest sample coordinates differ by at most $2R^\gamma H$, since both are adjacent to $V_0$. The intervals of radius $R^\gamma H$ about these two extreme samples therefore cover the intervals about all samples in the slice. Hence at most $2B_0$ columns of $\mathcal V$ are adjacent to any of the samples.

Let $\mathcal V_*$ be the union of these adjacent columns. Replacing the truncated sum at each sample by $G_*=\sum_{V\in\mathcal V_*}v_VG_V$ incurs a negligible error by~\eqref{e:delMdec}. At time $T$ the axes of these packets lie in an interval of length at most $4R^\gamma H$. At each direction there are $O(R^\gamma)$ translates, and the frequency intervals of length $O(1/H)$ from distinct directions have bounded overlap. One-dimensional sampling and Plancherel's theorem give
\Bes
 \sum_{\text{samples on the slice}} |G_*(X,T)|^2
 \lc \|G_*(\cdot,T)\|_2^2
 \lc R^\gamma\sum_{V\in\mathcal V_*}\|G_V(\cdot,T)\|_2^2
 \lc R^\gamma B_0\,.
\Ees
The same row sum bound justifies replacing $G$ by the truncated sums in the sixth moment. Choosing $\gamma$ and $\epsilon'$ tending to zero sufficiently slowly, with the constants fixed before choosing $R$ as in Section~\ref{s:conv}, proves~\eqref{e:delstep}.

\subsection{Selecting paths}
We use~\eqref{e:delstep} to select paths on which the number of successors and the size of the matrix sums vary little at each level. For any $\mathcal D_0\subset\mathcal D$ with $\#\mathcal D_0\ge\#\mathcal D/2$, consider complex vectors $\mathsf f_a$ on level $a$ related by
\Be\label{e:delrec}
                \mathsf f_a=\mathsf C_a M_{ab} \mathsf f_b,\qquad b=a+1/m,
\Ee
We can choose diagonal matrices $\mathsf C_a$ with entries of modulus at most one and a vector $|\mathsf f_l|\le\ind_{\mathcal D_0}$ so that
\Be\label{e:massstart}
                      \|\mathsf f_0\|_1\gc a_*\#\mathcal D .
\Ee
Indeed, use the product defining $a_U$ and take $\mathsf f_l(U)=\overline{a_U}/|a_U|$ on $\mathcal D_0$, zero elsewhere. By~\eqref{e:testsnew},
\Bes
 \|\mathsf f_0\|_1\ge\Big|\sum_{P,c,x}g_{P,c}(x)\mathsf f_0(P,c,X)\Big|
          =\sum_{U\in\mathcal D_0}|a_U|\gc a_*\#\mathcal D\,.
\Ees
The initial $\ell^1$ norm sums over $(X,P)$, since the point $x$ associated with $X$ determines $c(x)$. In the selection below we are free to change the diagonals in this majorization. We give the adaptation of~\cite[Lemma 4.2]{ZZ} to this norm.

For a family of vertex sets $V=(V_a)$ with $V_l\subset\mathcal D_0$ and its induced edges write $N_a=\#V_a$, $E_{ab}$ for the number of edges between consecutive sets and $\mathcal A(V)$ for the maximum initial $\ell^1$ norm using the bound $\mathfrak h_l=1$ on the terminal amplitudes and all the diagonal contractions. Choose $V$ maximizing
\Bes
             \mathcal A(V)
       \left(\prod_a N_a\prod_{a<b} E_{ab}\right)^{-\lambda_0},
       \qquad \lambda_0=(\log R)^{-1/3},
\Ees
where the second product is over consecutive levels and only families with positive norm enter the maximum. The loss in norm is $R^{o(1)}$ since all the counts are polynomial at fixed $m$. A further restriction decreasing one count by a factor at least $H_0=R^{\lambda_0}$ has norm at most $H_0^{-\lambda_0}\mathcal A(V)$. There are no isolated vertices at any transition. Set $B^+_{ab}=E_{ab}/N_a$, $B^-_{ab}=E_{ab}/N_b$.

Delete the vertices having a degree greater than $H_0$ times the corresponding mean. They number at most $N_a/H_0$ at the level concerned for each condition. By splitting the diagonal at that level the loss is at most $2m H_0^{-\lambda_0}\mathcal A(V)$. Choose maximizing diagonals on the remaining sets, taking modulus $\mathfrak h_l$ on the terminal set by convexity. Proceed downwards. When the set $G_b$ is chosen, discard the rows with fewer than $B^+_{ab}/H_0$ neighbors in it. Their total number of edges into $G_b$ is less than $E_{ab}/H_0$, so the operator restricted to these rows at $a$ and to $G_b$ at $b$ has initial norm at most $H_0^{-\lambda_0}\mathcal A(V)$. Splitting at the row projection and applying the triangle inequality bounds the loss from this deletion. Sort the remaining nonzero amplitudes $|\mathsf f_a|$ into dyadic classes and keep one of largest contribution to the initial norm. All amplitudes are polynomially bounded. By~\eqref{e:delMdec} the product of the absolute row sum bounds from level $a$ to $0$ is at most $C^m\sqrt r$. Thus rows with $|\mathsf f_a|<R^{-300}$ contribute at most $C^m N_0\sqrt r\,R^{-300}$ to the initial norm. This is negligible since $N_0\le LF\lc R^{9/4}$ by~\eqref{e:LF} and $sL^2\le1$, whereas $a_*\ge R^{-200}$. Hence $O_m(\log R)$ classes suffice at each step. Since $H_0^{-\lambda_0}(\log R)^{m+1}=o(1)$, these choices retain the norm up to $R^{o(1)}$.

Write $G_a$ for the resulting sets and $\mathfrak h_a$ for the upper amplitudes. The sets have size between $N_a/H_0$ and $N_a$ by maximality. Their forward degrees lie between $B^+_{ab}/H_0$ and $H_0 B^+_{ab}$, and their backward degrees are at most $H_0 B^-_{ab}$. More precisely, $\mathfrak h_a/2\le|\mathsf f_a(U)|\le \mathfrak h_a$ on $G_a$. For each transition put
\Bes
 B^t_{ab}=\max_{V\in G_b,\,t_*}
               \#\{U\in G_a: U\sim V,\ t_a(U)=t_*\}\,.
\Ees
The estimates in~\eqref{e:delstep} applied to $v=\mathsf f_b/\mathfrak h_b$ give
\Be\label{e:delamp}
 \frac{\mathfrak h_a^2}{\mathfrak h_b^2}\le R^{o(1)} B^+_{ab}
       \min\left\{\frac{B^+_{ab}}{K_1},\
                     (B^-_{ab})^{-1/3},\
                     (B^t_{ab})^{-1}\right\}.
\Ee
Indeed the pointwise estimate gives $\mathfrak h_a/\mathfrak h_b\ls B^+_{ab}K_1^{-1/2}$. Summing over $G_a$ and then, separately, over a slice attaining the maximum in $B^t_{ab}$ gives
\Bes
 N_a(\mathfrak h_a/\mathfrak h_b)^6\ls (B^+_{ab})^2 N_b,\qquad
 B^t_{ab}(\mathfrak h_a/\mathfrak h_b)^2\ls B^+_{ab}\,.
\Ees
Use $N_b/N_a=B^+_{ab}/B^-_{ab}$ in the first inequality. The previous choices at the higher levels are unchanged when lower levels are restricted.  In particular
\Be\label{e:delampends}
               N_0 \mathfrak h_0\gs a_*\#\mathcal D,\qquad
                       \mathfrak h_l=1,\quad N_l\le\#\mathcal D .
\Ee
Use the uniform probability on all paths in the resulting graph. Their number is
\Be\label{e:delpaths}
                R^{o(1)} N_0\prod_{a<b}B^+_{ab}
\Ee
by the forward degrees, with consecutive levels in the product.

\subsection{The terminal marginal}\label{s:terminalprob}
Let $M_1=\lceil R^{40}\rceil$. We construct $M_1$ probability measures on paths. If $p_j(U)$ denotes the probability of ending at $U\in\mathcal D$ under the uniform measure on the paths of the $j$th selection, put
\Bes
 p^{(j)}(U)=M_1^{-1}\sum_{i=1}^j p_i(U),\qquad p^{(0)}(U)=0\,.
\Ees
For selection $j$ use $\mathcal D_0=\{U\in\mathcal D:p^{(j-1)}(U)<2/\#\mathcal D\}$. Since $\sum_U p^{(j-1)}(U)=(j-1)/M_1$, at least half of $\mathcal D$ is available, as required in~\eqref{e:massstart}. Once the threshold is reached, subsequent selections assign zero probability to $U$. Choosing the selection uniformly and then a path uniformly within it therefore gives
\Bes
 p^{(M_1)}(U)\le 2/\#\mathcal D+1/M_1\le3/\#\mathcal D\,,
\Ees
where we used $\#\mathcal D<R^{20}$.

Sort the selections by the dyadic ranges of $N_a,E_{ab},B^t_{ab}$ at every level and step of the matrices. Retain a class of probability $R^{-o(1)}$. There are polynomial bounds for all the counts at fixed $m$. By~\eqref{e:delpaths} we can now take uniform probability on the disjoint union of the path spaces in this class, changing probabilities by factors $R^{o(1)}$. Let $Z_1\in\{1,\ldots,M_1\}$ be the index of the selection and put $Z_0=(Z_1,P,c)$.

\medskip\noindent\textit{Rectangles and lines.}
We now associate geometric objects with a random path. For $y\in\mathcal G_m$ let $\mathsf S_y$ be the dyadic time interval of length $L_y$ containing $t_0$, and let $t_S$ be its midpoint when the interval is understood. For $h_0,k\in\mathcal G_m$ with $0\le h_0\le k$, $h_0+k\le1$, put
\Be\label{e:delW}
 W_{h_0}^{h_0+k}=(\theta_{h_0},\mathsf S_{h_0+k},I),\qquad
 z_0-(t_0-t_S)\sigma_{h_0}\in I,\quad |I|=L_k ,
\Ee
where $I$ is dyadic and $t_S$ is the midpoint of the indicated time interval. These are rectangles of length $L_{h_0+k}$ and width comparable to $L_k$, with direction included in the label. At first all exponents are on the grid. The line of a terminal index is $z=z_l+t\sigma_l$. For $a\in\mathcal G_m$ with $a\le l$ we record its direction and position at time $R/2$ by
\Bes
 T_a=\left(\theta_a,\left\lfloor
                 \frac{z_l+(R/2)\sigma_l}{L_{1-a}}\right\rfloor\right)\,.
\Ees
Each $T_a$ is determined by the terminal vertex, even if several paths end there. We have
\Be\label{e:slotequiv}
  T_a\ \text{and}\ W_a^1\ \text{specify one another up to }
                         R^{o(1)}\ \text{choices}.
\Ee
Indeed, by~\eqref{e:delpath},
\Bes
 |z_0+(R/2-t_0)\sigma_a-z_l-(R/2)\sigma_l|
        \ls r+R|\sigma_l-\sigma_a|\ls L_{1-a}\,.
\Ees
The dyadic grids for $T_a$ are nested. At $a=l$, $T_l$ and $\Pi_l$ specify one another up to $O(1)$ choices, since $z_l$ has spacing $r/D_0$. In the counting argument below we include $Z_1,P,c,X$, all the vertices, directions, time intervals, rectangles and line indices just defined, and all dyadic intervals of length $1/(L_a L_b)$ containing $\rho_c$ for $0\le a,b\le l$ on the grid.

\medskip\noindent\textit{Entropy and counting.}
For finite random variables $U,V,W$ we use Shannon entropy with logarithms to base $R$,
\begin{align*}
 H_R(V)&=-\sum_{v\in\supp V}{\mathbb P}(V=v)\log_R{\mathbb P}(V=v),\\
 H_R(V\mid W)&=H_R(V,W)-H_R(W),\\
 I_R(V;W\mid U)&=H_R(V\mid U)-H_R(V\mid W,U).
\end{align*}
Here $\supp V$ is the set of values of positive probability, and $I_R(V;W)=H_R(V)-H_R(V\mid W)$. In particular $I_R$ measures the change in entropy when the value of $W$ is also specified. We will use the chain rule and the fact that conditioning can only decrease entropy. A variable with at most $K$ possible values has entropy at most $\log_R K$, by Jensen's inequality. Thus specification up to $R^{o(1)}$ choices costs zero in the limit. We will use a regularization argument, meaning a restriction to paths for which all nonempty fibers of a given tuple have comparable sizes on the logarithmic scale. The following version is from~\cite[Lemma 4.4]{ZZ}. On a uniform finite space $\Omega$ of polynomial cardinality with a fixed finite list of variables, there is a subset of probability $R^{-o(1)}$ on which
\Be\label{e:delregular}
 \log_R\#\supp(Y\mid V=v_0)=H_R(Y\mid V)+o(1)
\Ee
uniformly over subtuples $Y,V$ and $v_0\in\supp V$. Both the support and the entropy in this formula refer to the uniform probability on the retained subset. Indeed sort the points successively for each subtuple $Y$ by the dyadic sizes $d_Y$ of the original fibers containing them. There is a common class $E_0$ of size at least $(\log R)^{-O_m(1)}\#\Omega$. If there are $D$ subtuples, remove a remaining fiber of $Y$ whenever its size is positive and smaller than $d_Y\#E_0/(4D\#\Omega)$. Since at most $2\#\Omega/d_Y$ such fibers of a given $Y$ occurred, the total removed is at most half the class. Now all nonempty fibers of each subtuple have comparable size up to $R^{o(1)}$. For each fixed $v_0$, divide the sizes of the fibers of $(Y,V)$ by the size of the fiber of $V$. All nonzero conditional probabilities, even for different $v_0$, agree up to factors $R^{o(1)}$. Their negative base-$R$ logarithms differ from their average $H_R(Y\mid V)$ by $o(1)$. This proves~\eqref{e:delregular} and also gives
\Bes
 \mathbb P(Y=y\mid V=v_0)=R^{-H_R(Y\mid V)+o(1)}
       \quad\text{whenever }\mathbb P(Y=y,V=v_0)>0\,.
\Ees

Apply this construction to the path space and let $\mathcal D'$ be the projection of the retained paths onto $(P,c,\Pi_l)$. The restriction to a dyadic class, the change to the uniform probability on its disjoint union and the last restriction together increase the mass at a terminal index by at most $R^{o(1)}$. Since $p^{(M_1)}(U)\le3/\#\mathcal D$, we obtain
\Be\label{e:realterm}
                 \#\mathcal D'\ge R^{-o(1)}\#\mathcal D .
\Ee
From now on the energies are those of the \emph{original} coefficients on $\mathcal D'$. Their normalized weights and the terminal marginal just constructed are comparable on every set up to $R^{o(1)}$, by regularity and $|a_U|\sim a_*$. In particular all later estimates apply to these coefficients with their original phases.

\subsection{Rates and limiting entropies}\label{s:rates}
We translate path counts into exponents. The functions $A$ and $D$ record the growth in the number of forward and backward extensions of a path. The function $\widetilde A$ incorporates the restrictions on the amplitudes in~\eqref{e:delamp}. Put $A(0)=D(0)=\widetilde A(0)=0$ at the initial level, and at each step define the increments by
\begin{align}
 \Delta A&=\log_R B^+_{ab},\qquad
 \Delta D=\log_R B^-_{ab},\qquad
 \tau_{ab}=\log_R B^t_{ab},\notag\\
 \Delta\widetilde A&=
 \min\{\Delta A,\ b-a-\Delta D/3,\ b-a-\tau_{ab}\}.
                                                  \label{e:delrates}
\end{align}
Here $\Delta A=A(b)-A(a)$, and likewise for $D,\widetilde A$. We may use any one of the retained selections. The dyadic sorting changes accumulated rates by $o(1)$. Up to errors summing to $o(1)$ the first three increments lie in $[0,b-a]$, $[0,3(b-a)]$ and $[0,b-a]$, respectively. In fact for a fixed row and direction the number of neighbors is at most $O(R^{\eta_R})$. A column has at most $(L_b/L_a)^2$ predecessor times and $O(R^{\eta_R}L_b/L_a)$ positions at each time. In the diagonal convention of Section~\ref{s:conv} we take $m\eta_R=o(1)$. The same convention ensures that the sum of the logarithmic errors in~\eqref{e:delamp} is $o(1)$.

Use linear interpolation and pass to a subsequence on which the functions converge uniformly to Lipschitz functions denoted by the same letters. Use logarithms to base $R$ and pass also to limits of the numerical exponents. Put
\Be\label{e:ratesdef}
 Q(2a)=D(a)+\widetilde A(a)-a,\qquad
        \nu=1-Q(1),\qquad n_0=\lim\log_R N_0.
\Ee
From~\eqref{e:delamp}, $\log_R(\mathfrak h_a^2/\mathfrak h_b^2)\le\Delta A+\Delta\widetilde A-(b-a)$ up to the summable errors. Since $\log_R(N_b/N_a)=\Delta A-\Delta D$, summing over the transitions gives
\Bes
 \log_R\frac{N_0 \mathfrak h_0^2}{N_l\mathfrak h_l^2}
 \le D(l)+\widetilde A(l)-l+o(1)=Q(1)+o(1)\,.
\Ees
Consequently~\eqref{e:delampends} implies
\Bes
 a_*^2(\#\mathcal D)^2\ls N_0^2\mathfrak h_0^2
       \ls R^{Q(1)}N_0N_l\le R^{Q(1)}N_0\#\mathcal D\,.
\Ees
Since $e_U=|a_U|^2/R$, it follows that
\Be\label{e:delrateend}
          e(\mathcal D')\lc a_*^2\#\mathcal D/R
                  \ls R^{n_0-\nu}.
\Ee
The exponent $\nu$ thus measures the decrease in the bound for the terminal energy relative to the initial count $N_0$.

There are countably many fixed tuples at dyadic parameters. By a diagonal subsequence we may suppose that all their joint entropies converge. Write $H$ and $I$ for the limits of the entropies and mutual informations. Recall that $Z_1$ records the selection and $Z_0=(Z_1,P,c)$. The path counts give, for $a\le b\le l$,
\begin{align}
 H(\Pi_a,\Pi_b,P,c\mid Z_1)&= n_0+A(b)-D(a),            \label{e:deljoint}\\
 H(\Pi_b\mid\Pi_a,Z_0)&=A(b)-A(a),\qquad
 H(\Pi_a\mid\Pi_b,Z_0)=D(b)-D(a).                       \label{e:delent}
\end{align}
To see why the restriction of the path space preserves these identities, let $\Omega_j$ be the original set of paths in selection $j$ for $j$ in the retained class $\mathcal J$. Let $\Omega'$ be the final subset of the disjoint union, and let $\mathsf p$ denote a uniform path in $\Omega'$, including its labels. Then
\Bes
 \log_R\#\Omega'-\log_R\#\mathcal J
 \le H_R(\mathsf p\mid Z_1)\le\max_{j\in\mathcal J}\log_R\#\Omega_j\,.
\Ees
By~\eqref{e:delpaths}, the sizes $\#\Omega_j$ are uniformly $R^{n_0+A(l)+o(1)}$. Since the final subset has relative size $R^{-o(1)}$, both bounds tend to $n_0+A(l)$.

Given the label, the two vertices specify the intervening path with entropy zero. Prescribe all intermediate directions from $\theta_b$. With the row and the next direction fixed,~\eqref{e:deledge} allows at most $O(R^{\eta_R})$ choices of the next position. The total number of possibilities is $R^{o(1)}$ since $m\eta_R=o(1)$. The extensions backwards and forwards have entropies at most $D(a)$ and $A(l)-A(b)$ by the degree bounds. Thus
\Bes
 H(\Pi_a,\Pi_b,P,c\mid Z_1)
 \ge n_0+A(l)-D(a)-(A(l)-A(b))\,.
\Ees
Conversely, at level $a$ there are at most $N_a=R^{n_0+A(a)-D(a)+o(1)}$ choices including $P,c$. From there at most $R^{A(b)-A(a)+o(1)}$ extensions reach $b$. This proves~\eqref{e:deljoint}. Subtract the marginal identities to get~\eqref{e:delent}. In particular
\begin{align}
 H(\theta_a\mid X,Z_0)&=A(a),&
 I(X;\Pi_b\mid\Pi_a,Z_0)&=0,\qquad a\le b.           \label{e:delmarkov}
\end{align}
Here and below, saying that one variable determines another means that the conditional entropy of the latter given the former is zero in the limit. Given $X,Z_0$, the direction $\theta_a$ determines $\Pi_a$ by the same count of intermediate positions. For the mutual information identity, $\Pi_b,X,Z_0$ determine $\Pi_a$, so
\Bes
 H(\Pi_b\mid\Pi_a,X,Z_0)
  =H(\Pi_b\mid X,Z_0)-H(\Pi_a\mid X,Z_0)
  =A(b)-A(a)=H(\Pi_b\mid\Pi_a,Z_0)\,.
\Ees
The other two increments in~\eqref{e:delrates} give
\Be\label{e:delslices}
 \max\left\{ H(\Pi_a\mid\Pi_b,\mathsf S_{2a},Z_0),
             \frac{D(b)-D(a)}3\right\}
            \le b-a-\widetilde A(b)+\widetilde A(a).
\Ee
In fact $\mathsf S_{2a}$ specifies all the intermediate times up to bounded ambiguity per step because $L_{2a}/L_a^2\in\{1,2\}$. The number of backward choices at each prescribed time is bounded by the appropriate $B^t_{ab}$. Summing the logarithms yields the entropy bound in~\eqref{e:delslices}. The other term follows by summing the inequalities involving $\Delta D/3$ in~\eqref{e:delrates}. By the chain rule,
\Bes
 D(b)-D(a)=H(\Pi_a\mid\Pi_b,Z_0)
 \le H(\mathsf S_{2a}\mid\Pi_b,Z_0)+H(\Pi_a\mid\Pi_b,\mathsf S_{2a},Z_0)\,.
\Ees
Substitution of~\eqref{e:delslices} and~\eqref{e:ratesdef} gives
\Be\label{e:delQ}
 Q(2b)-Q(2a)\le H(\mathsf S_{2a}\mid\Pi_b,Z_0)
             \le 2(b-a).
\Ee
The upper bound follows since $\Pi_b$ specifies $\mathsf S_{2b}$ up to bounded choices. Using instead $D(b)-D(a)\le3(b-a-\widetilde A(b)+\widetilde A(a))$ gives
\Be\label{e:delAineq}
 Q(2b)-Q(2a)\le 2(b-a-\widetilde A(b)+\widetilde A(a)).
\Ee

All the inequalities extend to real parameters by continuity. For the vertices conditioned on the label use~\eqref{e:delent}. For the other vertices the same conditional support bounds for a transition hold with $P,c$ omitted, by the geometry in~\eqref{e:deledge} and the common slopes. For directions, radial intervals and times use nesting. For the rectangles one has
\Be\label{e:delWlip}
 H(W_i^y\mid W_{i'}^{y'})\le
             2(i-i')_+ +2(y'-y)_+ .
\Ee
At fixed $y$ a finer direction costs one increment for the direction and one for the intercept. At fixed $i$ a shorter interval costs one increment each for time and position. Coarsening either specification in its respective order has entropy zero. These statements follow by comparing the lines at the midpoint of the shorter interval in~\eqref{e:delW}. They give~\eqref{e:delWlip} by first passing to the common coarser direction and longer time. The same upper bound holds under any further conditioning. In using continuity of a joint entropy one bounds its change by the two conditional entropies in opposite orders. This proves the asserted passage to real parameters, using grid points from within the domain at a boundary. The uniformity on finite dyadic nets and the same bounds with an $o(1)$ term before passage to the limit allow us to use sequences of grid points converging to any specified real parameters. Estimate~\eqref{e:delregular} holds with error $o(1)$ on these grids, also conditional on $c$.

\medskip\noindent\textit{Counting lines at a given radius.}
We derived~\eqref{e:delent} with $Z_0=(Z_1,P,c)$ fixed. To count the lines meeting the support of $f$ we now combine all selections and squares, counting each line index only once for a given radius. Set
\begin{align}
 f_0&=H(X),\quad f_1^*=\lim\log_R F,\quad
 \ell_P=H(P\mid X),\quad A_X(a)=H(\theta_a\mid X),\notag\\
 g_0&=\tfrac32-H(X\mid T_l,c),\qquad
                       J_a=H(P\mid T_a).              \label{e:params17}
\end{align}
Here $f_0$ measures the number of distinct starting points after selection, whereas $f_1^*$ measures the original count $F$. The quantity $\ell_P$ measures the number of squares $P$ per starting point. More precisely,
\Bes
 n_0=H(X,P,c\mid Z_1)\le H(X,P)=f_0+\ell_P
           \le\lim\log_R(LF)
\Ees
by~\eqref{e:deljoint} at zero, the dependence of $c$ on $X$, and~\eqref{e:LF}. Thus $f_0\le f_1^*$ and~\eqref{e:delrateend} gives
\Be\label{e:active}
        n_0\le f_0+\ell_P,\qquad R^{f_0+\ell_P}\ls LF,\qquad
        E_*:=e(\mathcal D')\ls R^{f_0+\ell_P-\nu}.
\Ee
For $0\le a\le l$ one has $A_X(a)\ge A(a)$. By~\eqref{e:delent} at $0,l$,~\eqref{e:delslices} and~\eqref{e:ratesdef},
\Be\label{e:gamma17}
  0\le g_0\le\tfrac32-D(l)=\nu+\widetilde A(l)
                    \le \tfrac32\nu .
\Ee
A terminal strip contains at most $R^{3/2+o(1)}$ unit squares, giving $g_0\ge0$. In the other direction, $H(X\mid T_l,c)\ge H(X\mid\Pi_l,Z_0)=D(l)$ because $\Pi_l$ specifies $T_l$. The last upper bound is equivalent to $D(l)\le3(l-\widetilde A(l))$. Further, since $X,\theta_a$ determine $T_a$,
\Be\label{e:aux17}
     J_a\ge H(P\mid X,\theta_a)\ge \ell_P + A(a)-A_X(a).
\Ee
Indeed the chain rule gives
\Bes
 H(P\mid X,\theta_a)=\ell_P+H(\theta_a\mid X,P)-A_X(a),
 \qquad H(\theta_a\mid X,P)\ge H(\theta_a\mid X,Z_0)=A(a)\,.
\Ees
Since $c=c(X)$,~\eqref{e:aux17} holds also with $H(P\mid T_a,c)$ in place of $J_a$.

We need a local version of~\eqref{e:active}. Fix $P$ and a strip $T$ of width $vR$ and length $O(R)$, $\delta\le v\le1$. Let $\mathcal D'(P,T)$ consist of the $U\in\mathcal D'$ with $P(U)=P$ whose axes in the bounded region lie in $T$, allowing an enlargement by $R^{o(1)}$. Then
\Be\label{e:strip17}
 e(\mathcal D'(P,T))\ls R^{-\nu}vR^2\,.
\Ee
By~\eqref{e:delpath}, paths ending in $\mathcal D'(P,T)$ start in the enlarged strip. This leaves at most $R^{o(1)}vR^2$ choices of $X$, each pair $(X,P)$ having probability at most $R^{-f_0-\ell_P+o(1)}$. By~\eqref{e:realterm} and~\eqref{e:active} their total energy is bounded by
\Bes
 E_*R^{-f_0-\ell_P+o(1)}vR^2\ls R^{-\nu}vR^2\,.
\Ees

\subsection{Continuation past the terminal level}
In the comparison of Section~\ref{s:delcount} a transverse length $R^b$ may exceed $r=R^l$. We need vertices at $b>l$ only for that comparison. Set $\mathsf S_y=\mathsf S_1$ when $y>1$. Keep the terminal line $z=z_l+t\sigma_l$ on $[0,R)$ and give its angular interval independent uniform dyadic descendants. For $l<b\le1$ take as $\Pi_b$ this descendant, $\mathsf S_1$ and the intercept at the midpoint of $\mathsf S_1$ of the terminal line, rounded at width $L_b$. Do this before passage to the limit and pass to further subsequences if needed. All the original rectangle marginals and their regularity are unchanged. The angular entropy increment of the continued vertices from $a$ to $b$, $l\le a\le b$, is $b-a$ by independence, while the backward entropy increment is between zero and $b-a$, from refinement of the intercept. The process has the conditional independence in~\eqref{e:delmarkov}, including across $l$, since each step after $l$ coarsens an intercept and appends independent angular digits. For $a\le l\le b$ we also have
\Bes
 H(\Pi_l\mid\Pi_a,\Pi_b,Z_0)=0\,.
\Ees
Indeed, $\theta_b$ prescribes all directions up to level $l$, and the bound on the number of intermediate positions following~\eqref{e:deljoint} still applies. Thus
\begin{align*}
 H(\Pi_b\mid\Pi_a,Z_0)
 &=H(\Pi_l\mid\Pi_a,Z_0)+H(\Pi_b\mid\Pi_l,Z_0)\\
 &=A(l)-A(a)+b-l\,.
\end{align*}
For the reverse conditional entropy, the same chain rule applies with $\Pi_a$ and $\Pi_b$ interchanged, since the new angular digits are independent of the earlier path given $\Pi_l,Z_0$. The identities~\eqref{e:deljoint}--\eqref{e:delent} therefore continue to hold with $A(b)=A(l)+b-l$ and $D(b)=D(l)+H(\Pi_l\mid\Pi_b,Z_0)$ for $l<b\le1$. Continue $\widetilde A$ by
\Bes
       \widetilde A(b)-\widetilde A(l)=b-l-D(b)+D(l) .
\Ees
Thus $\widetilde A$ and $A-\widetilde A$ are nondecreasing,~\eqref{e:delslices} holds, and $Q$ is constant above $1$. For a pair of levels straddling $l$ one adds the bounds on the two subintervals, using that $\mathsf S_{2a}$ specifies $\mathsf S_1$ for $a\le l$.

\subsection{An increasing time function}

The function $Q$ need not be increasing. We will need its positive variation
\Be\label{e:delU}
          U(y)=\int_0^y \max(0,Q'(t))\dd t,\qquad 0\le y\le 1 .
\Ee
Then $U$ and $U-Q$ are nondecreasing and $0\le U'\le1$ almost everywhere. We claim
\Be\label{e:delUineq}
 \begin{split}
 U(2b)-U(2a)&\le H(\mathsf S_{2a}\mid\Pi_b,Z_0),\\
 U(2b)-U(2a)&\le 2(b-a-\widetilde A(b)+\widetilde A(a)),
                       \qquad 0\le a\le b\le l .
 \end{split}
\Ee
For a partition $a=a_0<\cdots<a_j=b$ the entropy on the right of the first line is
\Bes
 \sum_{i<j} H(\mathsf S_{2a_i}\mid \mathsf S_{2a_{i+1}},\Pi_b,Z_0)
 \ge\sum_{i<j} H(\mathsf S_{2a_i}\mid\Pi_{a_{i+1}},Z_0) .
\Ees
Indeed condition also on $\Pi_{a_{i+1}}$ and use~\eqref{e:delmarkov}. Each summand dominates the positive part of the corresponding increment of $Q$ by~\eqref{e:delQ}. For the second line use~\eqref{e:delAineq} and the nonnegativity of the right side on each subinterval. Taking the supremum over partitions gives~\eqref{e:delUineq}, since $Q$ is Lipschitz. Thus we may use the increasing function $U$ in the time comparison even though the conditional entropy in~\eqref{e:delUineq} need not be additive across scales.

\section{An estimate for the number of short rectangles}\label{s:delcount}

For a short rectangle $W_{h_0}^{h_0+k}$ the exponent $h_0$ specifies an angular width $R^{-h_0}$, while $k$ specifies a transverse width $R^k$. By~\eqref{e:delregular}, the number of occupied pairs $(W_{h_0}^{h_0+k},c)$ is $R^{H(W_{h_0}^{h_0+k},c)+o(1)}$ at the corresponding grid scales. We need a choice of $h_0,k$ for which this count is small relative to the number $R^{f_0+o(1)}$ of starting points. The count includes all selections and all squares $P$ at a given radius. We adapt the projection argument of Zhao and Zhao~\cite{ZZ} to account for this change of conditioning.

\begin{proposition}\label{p:compress}
There are $0\le h_0\le k$, $h_0+k\le1$, for which, writing $t_*=1-h_0-k$ and $W=W_{h_0}^{h_0+k}$, we have
\Be\label{e:compress}
             H(W,c)+2-h_0-f_0\le \tfrac32\nu+\tfrac12 t_* .
\Ee
\end{proposition}

From here to the end of the proof of Proposition~\ref{p:compress}, every entropy and mutual information is conditional on $c$, which we omit from the notation. For example $H(W)$ in the proof means $H(W\mid c)$ and $H(\Pi_0)$ means $H(X\mid c)$. The formulas conditional on $Z_0$ are unchanged. To use geometric estimates with this convention, on each finite grid one may take a fiber of $c$ and the uniform distribution on the retained paths of that fiber. The conditional counts for every subtuple, and their probabilities up to factors $R^{o(1)}$, are uniform in the fiber by~\eqref{e:delregular}. They thus give precisely the conditional entropies used here in the limit.

\subsection{A projection estimate for lines}

We state the result on planar projections from~\cite[Lemmas 6.1 and 7.2]{ZZ} in the notation just introduced. Take $0\le 2h_0<y\le 1$ and $0<w\le(y-2h_0)/2$. Write
\begin{align*}
 V_*&=I(W_{h_0+w}^y;W_{h_0}^{y-w}\mid W_{h_0}^y),\\
 L(d)&=H(\mathsf S_{y-d}\mid W_{h_0+w}^y),\qquad 0\le d\le w,\\
 \eta(i)&=\liminf_{e\downarrow0}
       e^{-1}H(\theta_{h_0+i+e}\mid W_{h_0+i}^{y-w+i}),
                                           \qquad 0<i<w .
\end{align*}
If $0<\lambda<1/2$ and
\Be\label{e:delzzhyp}
       L(d)\ge(1-2\lambda)d,\qquad
              \int_0^d\eta(i)\dd i\ge\lambda d,\quad 0<d\le w ,
\Ee
then
\Be\label{e:delzz}
      w-V_*\le \max_{0\le d\le w}
                \left\{2\lambda d-\int_0^d\eta(i)\dd i\right\}.
\Ee
In particular $w-V_*\le\lambda w$. For completeness, we give a proof in Section~\ref{s:proofprojection}. With the present conditioning the slopes of the lines in~\eqref{e:delW} lie on an equally spaced grid. We apply the discretized Furstenberg theorem of Ren and Wang~\cite{RW} separately at a fixed value of $c$.

\subsection{Information carried by a rectangle}

Let $0\le h_0\le k$, $h_0+k\le 1$, and write $W=W_{h_0}^{h_0+k}$. The key geometric observation is that given $Z_0$ the pairs $(\Pi_k,\mathsf S_{h_0+k})$ and $(W,\theta_k)$ determine one another, in the sense that
\Bes
 H(\Pi_k,\mathsf S_{h_0+k}\mid W,\theta_k,Z_0)
 =H(W,\theta_k\mid\Pi_k,\mathsf S_{h_0+k},Z_0)=0\,.
\Ees
Indeed $\mathsf S_{h_0+k}$ specifies $\mathsf S_{\min(1,2k)}$. Propagating the position at $k$ to the midpoint of $\mathsf S_{h_0+k}$ costs $R^{o(1)}L_k$ in transverse uncertainty by~\eqref{e:delpath}, and replacing the slope by $\sigma_{h_0}$ for the last interval costs $O(L_{h_0+k}/L_{h_0})$. The reverse comparison is the same, now using the prescribed slope at level $k$ for the longer propagation. For $k>l$, the intercept at the midpoint of $\mathsf S_1$ has rounding error $O(L_k)$. Replacing the terminal slope by a descendant slope changes the position over $[0,R)$ by at most $R|\sigma_k-\sigma_l|\lc L_l\le L_k$. This gives the claimed comparison also for the continued vertices.

We need to distinguish the information that $\Pi_k$ gives about $X$ when the labels are fixed from the information that the rectangle itself gives about the labels. Put
\begin{align}
 J(h_0,k)&=I(\Pi_k;\Pi_0\mid W,Z_0),\notag\\
 J_*(h_0,k)&=J(h_0,k)-I(Z_0;W).                         \label{e:delJ}
\end{align}
The comparison of the pairs and~\eqref{e:delmarkov} imply
\Be\label{e:delangle}
 H(\theta_k\mid W,Z_0)=A(k)-A(h_0)+J(h_0,k).
\Ee
Indeed, given $W,Z_0$, the preceding comparison allows us to replace $\Pi_k$ by $\theta_k$ in $J(h_0,k)$. Given $X$, $W$ and $\theta_{h_0}$ determine one another. Since $\theta_k$ specifies $\theta_{h_0}$,
\Bes
 H(\theta_k\mid X,W,Z_0)
 =H(\theta_k\mid X,Z_0)-H(\theta_{h_0}\mid X,Z_0)
 =A(k)-A(h_0)\,.
\Ees
For fixed $h_0$ the function $J(h_0,k)$ is nondecreasing in $k$. To see this use its representation by $\theta_k$ in place of $\Pi_k$. For $k'>k$ the finer spatial specification $W_{h_0}^{h_0+k}$ determines $W_{h_0}^{h_0+k'}$, and $\Pi_0$ with the latter determines the former. Thus the chain rule and nesting of the angles give
\Bes
 J(h_0,k')\ge J(h_0,k)+
        I(\theta_k;W_{h_0}^{h_0+k}\mid W_{h_0}^{h_0+k'},Z_0).
\Ees
The subtracted term in~\eqref{e:delJ} is nonincreasing, so $J_*$ has the same monotonicity as $J$. All these functions are Lipschitz by the bounds in Section~\ref{s:delmix}.

We compare two maxima,
\begin{align}
 \mathfrak D(\lambda)
     &=\max_{\substack{0\le h_0\le k\\h_0+k\le 1}}
      \{\lambda(h_0+k)-A(h_0)-\widetilde A(k)+J_*(h_0,k)\},
                                                    \notag\\
 \mathfrak R(\lambda)
     &=\max_{0\le y\le 1}\{U(y)-(1-2\lambda)y\}.
                                                    \label{e:delmax}
\end{align}
We compare these maxima following~\cite[Section 8]{ZZ}. In our setting the term $-I(Z_0;W)$ accounts for the selection and square labels. We also need a bound on the uncertainty in $\mathsf S_{h_0+k}$ given the vertex $\Pi_k$ at the maximizing scale $k$ and its labels.

\begin{lemma}\label{l:delcomp}
Let $0<\lambda<1/2$ and let $(h_0,k)$ maximize $\mathfrak D(\lambda)$ with $k$ as large as possible. Every maximizer of $\mathfrak R(\lambda)$ satisfies $y\le h_0+k$. Also
\Be\label{e:deltimeextra}
 H(\mathsf S_{h_0+k}\mid\Pi_k,Z_0)
              \le (1-2\lambda)\big(\min(1,2k)-h_0-k\big).
\Ee
\end{lemma}

\begin{proof}
We show that failure of either assertion gives a longer time interval for which the projection estimate~\eqref{e:delzz} contradicts maximality of $(h_0,k)$. If the first assertion fails, take a maximizing $y>h_0+k$. Then
\Be\label{e:delUmax}
   U(y)-U(z)\ge(1-2\lambda)(y-z),\qquad 0\le z\le y.
\Ee
If the second fails, choose $y$ maximizing
\Bes
 H(\mathsf S_{h_0+k}\mid\Pi_k,Z_0)-H(\mathsf S_y\mid\Pi_k,Z_0)
                 -(1-2\lambda)(y-h_0-k)
\Ees
for $h_0+k\le y\le\min(1,2k)$. Since $\Pi_k$ and $Z_0$ specify $\mathsf S_{\min(1,2k)}$, the maximum is positive, so $y>h_0+k$. In this second case $y\le2k$, and
\Be\label{e:delSmax}
 H(\mathsf S_z\mid \mathsf S_y,\Pi_k,Z_0)\ge(1-2\lambda)(y-z),
                                  \qquad h_0+k\le z\le y .
\Ee
In both cases put
\Bes
               u=\max(k,y/2),\qquad w=y-h_0-u .
\Ees
Then $0<w\le(y-2h_0)/2$ and $h_0+w\le u$. Since $y-h_0>k$, the admissible pair $(h_0,y-h_0)$ cannot attain $\mathfrak D(\lambda)$. Comparing its value with that at $(h_0,k)$ gives
\Be\label{e:delstrict}
 \widetilde A(y-h_0)-\widetilde A(k)
      -J_*(h_0,y-h_0)+J_*(h_0,k)>\lambda(y-h_0-k).
\Ee

We first verify the time bound in~\eqref{e:delzzhyp}. The pair $(\Pi_u,\mathsf S_y)$ with $Z_0$ specifies $W_{h_0+w}^y$. Thus
\Bes
           L(d)\ge H(\mathsf S_{y-d}\mid \mathsf S_y,\Pi_u,Z_0).
\Ees
In the first case, $\Pi_{y/2}$ specifies $\mathsf S_y$ and $X$ specifies $\mathsf S_{y-d}$. Since $u\ge y/2$,~\eqref{e:delmarkov},~\eqref{e:delUineq} and~\eqref{e:delUmax} give
\begin{align*}
 L(d)&\ge H(\mathsf S_{y-d}\mid\Pi_{y/2},\Pi_u,Z_0)
       =H(\mathsf S_{y-d}\mid\Pi_{y/2},Z_0)\\
 &\ge U(y)-U(y-d)\ge(1-2\lambda)d\,.
\end{align*}
In the second case $u=k$ and $y-d\ge y-w=h_0+k$, so~\eqref{e:delSmax} gives the same conclusion.

We next bound the change in $J_*$ using $V_*$. Temporarily write
\Bes
 W_1=W_{h_0+w}^{y},\qquad W_2=W_{h_0}^{h_0+u},\qquad W_3=W_{h_0}^y\,.
\Ees
Thus $V_*=I(W_1;W_2\mid W_3)$. Let $V_{Z_0}=I(W_1;W_2\mid W_3,Z_0)$. Given $W_3,Z_0$, the vertex $\Pi_u$ determines $W_1$ and $X$ determines $W_2$. Moreover $W_2$ determines $W_3$. By the chain rule,
\Bes
 I(\Pi_u;X\mid W_3,Z_0)
   =I(\Pi_u;W_2\mid W_3,Z_0)+J(h_0,u)
   \ge V_{Z_0}+J(h_0,u)\,.
\Ees
Introducing the later vertex $\Pi_{y-h_0}$ gives
\begin{align*}
 V_{Z_0}+J(h_0,u)
   &\le I(\Pi_u;\Pi_0\mid W_{h_0}^y,Z_0)\\
   &\le J(h_0,y-h_0)+H(\Pi_u\mid \Pi_{y-h_0},\mathsf S_y,Z_0)\\
   &\le J(h_0,y-h_0)+w-\widetilde A(y-h_0)+\widetilde A(u).
\end{align*}
The last inequality uses~\eqref{e:delslices}, since $\mathsf S_y$ determines $\mathsf S_{2u}$ for $y\le2u$. To remove $Z_0$ from the conditioning, use
\begin{align*}
 V_*-V_{Z_0}&=I(Z_0;W_2\mid W_3)-I(Z_0;W_2\mid W_1,W_3)\\
 &\le I(Z_0;W_2)-I(Z_0;W_3)\,.
\end{align*}
Substituting $J_*=J-I(Z_0;W)$ from~\eqref{e:delJ} now gives
\Be\label{e:delinc}
 \widetilde A(y-h_0)-\widetilde A(u)
          -J_*(h_0,y-h_0)+J_*(h_0,u)\le w-V_* .
\Ee

For the angular bound let $h_0<t<h_0+w$. For small $e>0$, conditioning on $\Pi_0,Z_0$ shows
\Bes
 H(\theta_{t+e}\mid W_t^{t+u})\ge A(t+e)-A(t).
\Ees
If $t<k$, take $0<e\le\min\{k,1-k\}-t$. Such a choice is possible because $t<h_0+w=y-u\le1-k$. Both $W_t^{t+k}$ and $W_{t+e}^{t+e+k}$ are then defined, and we claim
\Be\label{e:delincangle}
 H(\theta_{t+e}\mid W_t^{t+u})
 \ge A(t+e)-A(t)+J_*(t,k)-J_*(t+e,k).
\Ee
Indeed condition first on $W_t^{t+k}$. The pair $(W_t^{t+k},\theta_{t+e})$ determines $W_{t+e}^{t+e+k}$ up to bounded choices since their widths agree. Since $\theta_k$ specifies $\theta_{t+e}$, we have
\begin{align*}
 H(\theta_{t+e}\mid W_t^{t+k},Z_0)
 &=H(\theta_k\mid W_t^{t+k},Z_0)
   -H(\theta_k\mid W_t^{t+k},\theta_{t+e},Z_0)\\
 &\ge H(\theta_k\mid W_t^{t+k},Z_0)
       -H(\theta_k\mid W_{t+e}^{t+e+k},Z_0)\,.
\end{align*}
Substitute~\eqref{e:delangle} in this difference to obtain the bound with $J$. Removing the conditioning on $Z_0$ adds
\Bes
 I(Z_0;\theta_{t+e}\mid W_t^{t+k})
               \ge I(Z_0;W_{t+e}^{t+e+k})-I(Z_0;W_t^{t+k}),
\Ees
which proves~\eqref{e:delincangle}.

For $0\le d\le w$ let $r_0=\min(h_0+d,k)$, $v_0=\max(h_0+d,k)$. Integrate these lower right derivative estimates on the two sides of $k$. The functions being differentiated are Lipschitz, so that
\begin{align}
 \int_0^d\eta(i)\dd i
 &\ge A(r_0)-A(h_0)+J_*(h_0,k)-J_*(r_0,k)+A(v_0)-A(k)\notag\\
 &\ge \lambda(r_0-h_0)+\widetilde A(v_0)-\widetilde A(k)
 \ge\lambda d .                                   \label{e:delint}
\end{align}
For the second line, $r_0\le1-k$ makes $(r_0,k)$ admissible. Compare its value in~\eqref{e:delmax} with the maximum and use monotonicity of $A-\widetilde A$. For the last inequality use $v_0\le u\le1-h_0$ and compare with $(h_0,v_0)$. Monotonicity of $J_*(h_0,\cdot)$ gives $\widetilde A(v_0)-\widetilde A(k)\ge\lambda(v_0-k)$, and $d=(r_0-h_0)+(v_0-k)$.

We may now use~\eqref{e:delzz}. Since $J_*(h_0,u)\ge J_*(h_0,k)$, the left side of~\eqref{e:delstrict} is at most
\Be\label{e:delmaxend}
 \widetilde A(u)-\widetilde A(k)+
           \max_{0\le d\le w}\left(2\lambda d-\int_0^d\eta(i)\dd i\right).
\Ee
If $u=k$,~\eqref{e:delmaxend} is at most $\lambda w$, contradicting~\eqref{e:delstrict}. If $u>k$, only the first case applies and $2u=y$. By~\eqref{e:delUineq} and~\eqref{e:delUmax}
\Bes
   \widetilde A(u)-\widetilde A(v_0)
                    \le2\lambda(u-v_0).
\Ees
Hence for each $d$ the expression inside the maximum, with $\widetilde A(u)-\widetilde A(k)$ added, is at most $\lambda(r_0-h_0)+2\lambda(u-k)$ by~\eqref{e:delint}. Here $h_0+w=u$ and $r_0\le k$, so this is bounded by $\lambda(w+u-k)=\lambda(y-h_0-k)$. This again contradicts~\eqref{e:delstrict}.
\end{proof}

\subsection{Proof of Proposition \ref{p:compress}}

We now integrate the comparison of maximizing scales to obtain~\eqref{e:compress}. Each maximum in~\eqref{e:delmax} is a convex Lipschitz function of $\lambda$, being the supremum of affine functions with uniformly bounded slopes. At a common point of differentiability their derivatives are $h_0+k$ and $2y$, respectively, by comparison with the affine functions attaining the maxima. Thus $\mathfrak R'\le2\mathfrak D'$ almost everywhere on $(0,1/2)$. Put $I_0=I(Z_0;\Pi_0)$. We have $\mathfrak R(0)=0$ and $\mathfrak D(0)\ge-I_0$ by the choice $h_0=k=0$. Integration gives
\Be\label{e:delend}
          \mathfrak D(1/2)\ge\tfrac12 U(1)-I_0 .
\Ee
Take a limit of the maximizing pairs of Lemma~\ref{l:delcomp} as $\lambda$ increases to $1/2$. By that lemma $H(\mathsf S_{h_0+k}\mid\Pi_k,Z_0)=0$. Also $U(h_0+k)=U(1)$ since a limiting maximizing $y$ satisfies $y\le h_0+k$ and $U$ is nondecreasing. Hence $Q(2k)\ge Q(1)$ by monotonicity of $U-Q$ up to $1$ and the continuation above $1$.

Finally, put $n_*=H(\Pi_0\mid Z_0)$. By~\eqref{e:delent} and the equivalence of $(\Pi_k,\mathsf S_{h_0+k})$ and $(W,\theta_k)$ given $Z_0$, we have
\begin{align*}
 H(W\mid Z_0)
  &=n_*+A(k)-D(k)+H(\mathsf S_{h_0+k}\mid\Pi_k,Z_0)
                        -H(\theta_k\mid W,Z_0)\\
  &=n_*+A(h_0)-D(k)+H(\mathsf S_{h_0+k}\mid\Pi_k,Z_0)-J(h_0,k).
\end{align*}
Consequently at the limiting pair
\begin{align*}
 \mathfrak D(1/2)
   &=n_*+(h_0-k)/2-H(W)-Q(2k)+H(\mathsf S_{h_0+k}\mid\Pi_k,Z_0)\\
   &\le n_*+(h_0-k)/2-H(W)-Q(1).
\end{align*}
Together with~\eqref{e:delend}, $U(1)\ge Q(1)$ and $n_*+I_0=H(\Pi_0)$ this yields
\Bes
              H(W)\le H(\Pi_0)+(h_0-k)/2-\tfrac32 Q(1) .
\Ees
Restore the conditioning on $c$ and add $H(c)$ to both sides. Since $c$ is a function of $X$, this proves~\eqref{e:compress} by $Q(1)=1-\nu$. Indeed $2-h_0+(h_0-k)/2-3/2=(1-h_0-k)/2$. \qed

\subsection{Two consequences}\label{s:compressionconsequences}
All entropies now have their original meaning. Write $B_0^*=H(W,c)+2-h_0-f_0$. We have
\Be\label{e:rectlower}
                  B_0^*\ge 2t_*+A_X(h_0)+H(c\mid W).
\Ee
Indeed $X,\theta_{h_0}$ specify $W$, and $W$ includes $\theta_{h_0}$. There are $O(R^{h_0+2k})$ unit squares in the rectangle. Thus $H(W)= f_0+A_X(h_0)-H(X\mid W)\ge f_0+A_X(h_0)-h_0-2k$. In particular $t_*\le\nu$.

If $k\ge l$, put $a=1-k$ and
\begin{align}
 G&=H(T_a,c)+2-a-f_0,\quad m_c=H(c\mid T_a),\notag\\
 \kappa&=H(\theta_a\mid W,c),\qquad 0\le\kappa\le t_*=a-h_0 .
                                                        \label{e:Gform}
\end{align}
The pair $(W,\theta_a)$ specifies $T_a$ by~\eqref{e:slotequiv}, since the width of the rectangle is $R^k$ up to constants. Conversely $T_a,\mathsf S_{1-t_*}$ specify $W$. For the first comparison extend the line of the prescribed finer slope from the short rectangle over $[0,R)$, with transverse error $O(R^k)$ up to subpower factors. In the second, the use of the coarser slope over the short interval costs $O(R^{1-t_*-h_0})=O(R^k)$. In particular,
\begin{align*}
 H(T_a,c)&\le H(W,c)+H(\theta_a\mid W,c)=H(W,c)+\kappa,\\
 H(c\mid T_a)&\le H(\mathsf S_{1-t_*})+H(c\mid T_a,\mathsf S_{1-t_*})
                      \le t_*+H(c\mid W)\,.
\end{align*}
Using $a-h_0=t_*$ and~\eqref{e:rectlower} gives
\begin{align}
     G&\le B_0^*+\kappa-t_*,\notag\\
     m_c&\le H(c\mid W)+t_*\le B_0^*-t_*-A_X(h_0).
                                                     \label{e:twosides}
\end{align}
Adding the inequalities in~\eqref{e:twosides} and using $2B_0^*-t_*\le3\nu$ from~\eqref{e:compress}, we obtain
\Be\label{e:twosum}
      G+m_c+t_*-\kappa+A_X(h_0)\le 3\nu,\qquad
                                      m_c\le\tfrac32\nu.
\Ee

For $k<l$ the pair $W,\theta_l$ still specifies $T_l$, as the width $R^k$ is smaller than $r$. Hence $H(T_l,c)\le H(W,c)+l-h_0$. Conversely $(T_l,c)$ records $\theta_l$, and $X,\theta_l$ determine both $T_l$ and $c$. The chain rule therefore gives $H(T_l,c)=f_0+A_X(l)-H(X\mid T_l,c)$. Combining these facts with $t_*\le\nu$ yields
\Bes
       A_X(l)+g_0=H(T_l,c)+\tfrac32-f_0
                         \le B_0^*\le 2\nu .
\Ees
Put $J_{\rm end}=H(P\mid T_l,c)$. By~\eqref{e:gamma17} we have $g_0-A(l)\le\nu$ since $\widetilde A(l)\le A(l)$. Also $\ell_P-J_{\rm end}\le A_X(l)-A(l)$ by~\eqref{e:aux17}. Thus
\Be\label{e:simplecase}
       2g_0+\ell_P-J_{\rm end}
           \le (g_0+A_X(l))+(g_0-A(l))\le3\nu .
\Ee
We use~\eqref{e:twosum} in Section~\ref{s:twowidth} when $R^k\ge r$ and~\eqref{e:simplecase} in Section~\ref{s:radon17} when $R^k<r$.

\section{Selecting cells on strips meeting the support of \texorpdfstring{$f$}{f}}\label{s:cells}
To estimate $\sum_P\|\mathcal H_P\|_4^4$ we must count how many strips can meet one cell and how many cells can lie on one strip. Both counts can be large when many nearly parallel strips pass through a short rectangle. We mark such rectangles as in Lemma~\ref{l:stage}. For the remaining cells we use the planar two-ends theorem of Wang and Wu~\cite{WW} to control the two counts simultaneously.

\subsection{The two-ends theorem}\label{s:inc}
We use the following consequence of~\cite[Theorem 1.5]{WW}. Work in a fixed bounded disc and use slope and intercept as coordinates for lines, in finitely many charts. Suppose the parameters of the lines are $\omega$-separated, $0<\omega<1$, and each parameter ball of radius $v\ge\omega$ contains at most $Cv/\omega$ lines. This is the Katz--Tao $(\omega,1)$ condition. To each line $l$ assign a union $Y_l$ of $\omega$-balls in its $\omega$-neighborhood with $|Y_l|\ge\lambda_0\omega$ for a common $\lambda_0>0$. Suppose that every interval on the line of length $\omega^{\eps_1}$ has in its $\omega$-neighborhood at most $C\omega^{\eps_2}|Y_l|$ of this area, where $0<\eps_2<\eps_1<1$. Then for every $\eps'>0$,
\Be\label{e:ww}
 \left|\bigcup_l Y_l\right|\gc_{\eps',\eps_1,\eps_2,C}
 \omega^{\eps'+\eps_1/2}\lambda_0^{1/2}\sum_l|Y_l|.
\Ee
For $t=1$ the extra density parameter in~\cite[Theorem 1.5]{WW} satisfies
\Bes
 \sup_{l,\ p\in l,\ \omega\le v\le1}
   \frac{\omega}{v}\,\frac{|B(p,v)\cap Y_l|}{\omega^2}\lc1\,,
\Ees
because a ball of radius $v$ intersects the $\omega$-neighborhood of a line in area $O(v\omega)$. This gives~\eqref{e:ww}. Fixed changes of the disc and slope chart are allowed by translation, rotation and dilation.

We will apply~\eqref{e:ww} to a subfamily obtained as follows. Suppose finitely many lines have nonnegative weights of total mass $m>0$ and every parameter ball of radius $v\ge\omega$ has mass at most $H_0v$ for a constant $H_0>0$. Then one can select $\gc m/(H_0\omega)$ lines satisfying both hypotheses with absolute constants. Order the parameters recursively by dyadic squares down to a side at most $\omega$, so that all the members of any one such square occur consecutively. Give each line a half open interval of length its weight, in order, in $[0,m)$. Select the lines containing multiples of $H_0\omega$ in these intervals, starting with zero. In a dyadic square the number of selections is at most one plus its weight divided by $H_0\omega$. A ball of radius $v$ is covered by a bounded number of dyadic squares of comparable size, giving the counting hypothesis. Consequently each selected occurrence has $O(1)$ neighbors within $\omega$, including repetitions. A maximal $\omega$-separated subfamily proves the assertion. This argument also applies to a multiset with unit weights.

\subsection{A selection on strips}
For the rest of this section measure lengths in units of $R$. Recall $\delta=1/r$ and $B=R^{\varepsilon_0}/\sqrt s$ from Lemma~\ref{l:stage}. Fix an interval of directions of length $O(v)$ and let $\delta\le H_0\le v\le1$, $a_0=H_0/v$. Use a grid of cells $Q$ of dimensions $a_0$ along the central direction and $H_0$ across it. Take a collection of strips $b$ of length $O(1)$ and width $O(H_0)$ in these directions, allowing repeated strips. Their packets have directions within $O(H_0)$ of the respective strip axes and are supported there in the bounded region under consideration. The sizes and angles may be enlarged by subpower factors as specified below. Give each strip mass $D_1H_0$, where $D_1>0$ is common to all the strips. We allow several direction intervals and count each occurrence of a strip separately. Assume that the total number of occurrences is bounded by a fixed power of $R$.

For a strip $b$, a list is a subset of the cells $Q$ in its direction interval for which $b\cap2Q\ne\varnothing$. We use $L_0$ for an upper bound on the number of cells in a list, and $M_0$ for an upper bound on the number of lists containing one cell in the same direction interval. The relevant combination is $M_0^2L_0$, because one multiplicity enters the local product estimate and the other enters the count of intersecting strips.

\begin{lemma}\label{l:cell}
If $D_1 H_0\#\{b\}\ls\mu L$, there are marks with
\Be\label{e:markcell}
             w'\#\mathcal R_{s',w'}\ls\frac{\mu L}{B\sqrt{s'}}
\Ee
and a partition of the pairs $(b,Q)$ with $b\cap2Q\ne\varnothing$ into a set of removed pairs and at most $R^{o(1)}$ families of lists. For each removed pair and each packet $U$ of $b$ with direction $\theta$, the complementary factor $n_\theta$ vanishes on $2Q$. In each remaining family every strip occurrence has at most one list, and one can choose $L_0,M_0$ as above so that
\Be\label{e:cellbound}
                       D_1^2 M_0^2 L_0 H_0/v\ls B^2.
\Ee
All the estimates hold for strips of widths $\ls H_0$, packets within angle $\ls H_0$ of the axes and directions in a common interval of length $\ls v$.
\end{lemma}

\begin{proof}
We first prove the lemma for fixed constants in the widths and angular bounds. Use coordinates along and perpendicular to the central direction of each interval, and divide the transverse coordinate by $v$. In these coordinates slopes are bounded, cells are squares of side $a_0=H_0/v$ and a strip meets only $O(1)$ doubled cells per longitudinal interval of length $a_0$. We first partition the cells on each strip so that they satisfy a two-ends condition on a suitable segment. We then mark rectangles where too many such segments are concentrated. All marks are made in the original coordinates.

\medskip\noindent\textit{Partition of a single list.}
Write $\beta=1/m$, $\sigma=\beta^4$, $\varrho=\beta^{16}$. For any list on one strip order its cells by the abscissae of their centers. Subdivide a bounded dyadic interval down to length comparable to $a_0$ in steps of ratio $J=2^{\lceil\sigma\log_2 R\rceil}$, shortening the last step if necessary. At the bottom group occupied intervals by the dyadic range of the number of cells. Working upwards, for each type already obtained group parents by the dyadic range of the number of children of that type. The resulting type at the root specifies all branching ranges for the cells of its part. There are at most $(C\log(2R))^{O(1/\sigma)}$ types. In two occupied intervals of the same generation for this part, the numbers of cells differ by at most $2^{O(1/\sigma)}$ by multiplication of the branching bounds.

For each type take the first subdivision, starting from the top, where the lower endpoint of the branching range is at least $R^\varrho$. Take a separate list for each occupied parent at that level, and denote the length of the parent interval by $b_0$. If there is no such subdivision, take singletons with $b_0=a_0$. Adjust the interval lengths by fixed constants so $a_0\le b_0\lc1$. The number of lists per strip is at most
\Be\label{e:P0}
           (C\log(2R))^{O(1/\sigma)}R^{O(\varrho/\sigma)}.
\Ee
Indeed, before the first such subdivision each parent has fewer than $2R^\varrho$ occupied children, and there are $O(1/\sigma)$ generations. Except for the singletons each interval of length $c R^{-\sigma} b_0$ contains at most $C_\beta R^{-\varrho}$ times the number of cells of the list. Indeed such an interval meets a bounded number of children of the first large subdivision. Constants depending on $\beta$ in this count are fixed before $R$ becomes large.

\medskip\noindent\textit{Sorting and marking.}
Apply this partition, sorting by the length $b_0$ and dyadic list size. Number the lists of a strip separately and include this number in the family index. Each family thus has at most one list per strip. For a family $\mathcal F$ and a cell $Q$ let
\Bes
 d_{\mathcal F}(Q)=\#\{\mathcal L\in\mathcal F:Q\in\mathcal L\}\,,
\Ees
counting only lists in the direction interval of $Q$. Split each list by the dyadic ranges of $d_{\mathcal F}(Q)$, repeat the single-strip partition and sort and number as before. Keep the range of $d_{\mathcal F}(Q)$ as part of the family index. Write $L_0$ for an upper endpoint for the new list sizes and $b_0$ for the new common length. For the following rule use the midpoint on the strip axis of the segment carrying a list. In the original coordinates all its doubled cells are in a fixed enlargement of a rectangle of length $b_0$ and width $H_0$ there.

Round $b_0$ up to $s'\in\mathcal S_m$ (use one if $b_0>1$). For each $w'\in\mathcal S_m$ with $w'\ge H_0/b_0$, include the list in the group specified by the direction bin $w'$ and the rectangle of dimensions $s',s'w'$ containing its midpoint in that direction. Use the largest width also at a boundary where constants are involved. If the number in a group exceeds
\Be\label{e:markthreshold}
                         B\sqrt{s'}\,\frac{w'}{D_1 H_0},
\Ee
remove the lists of the group and mark this rectangle and enough neighbors to cover their doubled cells with the sum of cutoffs equal to one. Include the neighboring angular bins needed for the packet directions. The angle change $O(w')$ costs only $O(s'w')$ on this length. Also $s'w'\gc H_0$, and the rounding can always be made with $s'w'\ge\delta$. Each list occurs once per width before removal. If the family contains $N_*$ lists, the number of groups exceeding~\eqref{e:markthreshold} at width $w'$ is at most $N_*D_1H_0/(B\sqrt{s'}w')$. Each group requires $O(1)$ marks including the neighbors, and $N_*D_1H_0\ls\mu L$. This proves~\eqref{e:markcell} for this family. Repeated marks are counted only once.

Compare a remaining family with $\mathcal F$, the family used to define $d_{\mathcal F}(Q)$. If either the number of lists or the upper endpoint of the dyadic range of list sizes has decreased by a factor greater than $R^\beta$, repeat the procedure on that family. Otherwise stop. In a repetition the product of the number of lists and the upper endpoint for their sizes decreases by a factor at least $cR^\beta$. Here we use the one-list convention and the inclusion of each new list in the list from which it was formed. The initial product is polynomially bounded. There are $O(1/\beta)$ repetitions on any branch. At each repetition take the remaining lists as the family $\mathcal F$ for the next multiplicity count. They have already been sorted and numbered, so only the split by the new counts and one further partition are needed. By~\eqref{e:P0} the total number of families is $\ls1$, since the power loss from the partitions is $O(\varrho/(\sigma\beta))$, and the logarithmic losses depend only on $m$. This also bounds the cost of combining the marks.

\medskip\noindent\textit{Estimate at stopping.}
For the unmarked lists in a terminal family, for $H_0/b_0\le w_0\le1$, the number with directions in an interval of length $O(w_0)$ and midpoints in a rectangle of length $O(b_0)$ and width $O(b_0 w_0)$ in that direction is at most
\Be\label{e:localcap}
                       R^{o(1)} B\sqrt{b_0}\,\frac{w_0}{D_1 H_0}.
\Ee
This follows by rounding $w_0$ up in the marking rule and using a bounded number of neighboring groups. Taking $w_0=H_0/b_0$ shows $D_1\sqrt{b_0}\ls B$ for a nonempty terminal family. If $a_0/b_0\ge R^{-\beta}$, take $M_0$ to be the actual maximum multiplicity in the final family. For all lists containing a fixed cell, the midpoints lie in a rectangle of length $O(b_0)$ and width $O(b_0v)$ in the common direction. Apply~\eqref{e:localcap} with $w_0=v$ and use $L_0\lc b_0/a_0$ to get
\Bes
 M_0\ls\frac{B\sqrt{b_0}}{D_1a_0},\qquad
 D_1^2M_0^2L_0a_0\ls B^2(b_0/a_0)^2\le B^2R^{2\beta}\,.
\Ees
This proves~\eqref{e:cellbound} since $\beta=1/m\to0$.

Suppose $a_0/b_0<R^{-\beta}$. Let $M_0$ be the upper endpoint of the dyadic range of $d_{\mathcal F}(Q)$ retained in this family. It bounds the final multiplicity because each retained list lies in a distinct list of $\mathcal F$. Place balls of radius $c a_0$ on the expanded lines at the abscissae of the cell centers. For each direction interval $I$ denote the union of these balls in the expanded coordinates by $Y_I$. If $N_*$ is the number of lists, then
\Be\label{e:cellarea}
  \sum_I|Y_I|\ls a_0^2 L_0 N_*/M_0\,.
\Ee
Indeed, let $\mathcal Q_*$ be the cells used by the final family, with their direction intervals specified. The stopping criterion gives
\Bes
 \tfrac12 M_0\#\mathcal Q_*\le \sum_{Q\in\mathcal Q_*}d_{\mathcal F}(Q)
  \le\sum_{\mathcal L\in\mathcal F}\#\mathcal L
  \lc R^{2\beta}N_*L_0\,.
\Ees
All balls associated with a given cell lie within $O(a_0)$ of its center, which proves~\eqref{e:cellarea}.

In each direction interval group the lines by the $b_0$-square of their expanded midpoint, and normalize this square to unit size. Put $\omega\sim a_0/b_0$ so that the balls have radius $\omega$ after normalization and a fixed dilation. For a parameter ball of radius $u\ge\omega$, $u\le1$, the original directions differ by $O(vu)$, and at the central abscissa of the square the transverse positions in original coordinates differ by $O(b_0 v u)$. Hence the midpoints lie in a rectangle of dimensions $O(b_0)$ and $O(b_0 v u)$. By~\eqref{e:localcap} the number is $\ls B u/(D_1\sqrt{b_0}\,\omega)$, using $w_0\sim vu$ with a fixed enlargement at the lower endpoint to ensure $w_0\ge H_0/b_0$. The bound at one suffices for larger $u$. The selection before the lemma retains a fraction $\gs D_1\sqrt{b_0}/B$ with the separated line counting bound required for~\eqref{e:ww}. On each line the balls have bounded overlap and normalized density comparable to $L_0\omega$. For the two-ends condition take $\eps_1=2\beta^3,\ \eps_2=\varrho/2$. Indeed $\omega^{\eps_1}\lc R^{-2\sigma}$, so the short interval count in the first part of the proof applies. Its constant $C_\beta$ can be absorbed by the slack in $\eps_2$ since $\omega\gc R^{-1}$. The singleton case does not arise here.

Apply~\eqref{e:ww} with $\eps'=\beta$. The enlarged midpoint squares have bounded overlap for a fixed direction interval. Undoing the normalization and summing over $I$ gives
\Bes
 \sum_I|Y_I|\gs (D_1\sqrt{b_0}/B)(L_0 a_0/b_0)^{1/2}L_0 a_0^2 N_* \,.
\Ees
Comparing with~\eqref{e:cellarea} and cancelling $L_0a_0^2 N_*$ gives
\Bes
 \frac{D_1}{B}\sqrt{L_0a_0}\ls \frac1{M_0}\,.
\Ees
Squaring and substituting $a_0=H_0/v$ yields~\eqref{e:cellbound}.

Finally suppose the widths and angular errors are enlarged by a common factor $K_0=R^{o(1)}$, $K_0\ge1$. In the fixed bounded region we may apply the preceding proof with
\Bes
 \widehat H=\min(1,K_0H_0),\qquad
 \widehat v=\min(1,K_0v),\qquad
 a_0\le\widehat H/\widehat v\le K_0a_0\,.
\Ees
The total mass increases by at most $K_0$. Use the same grid axes and cover $5\widehat Q$ in the marking rule for the larger cells $\widehat Q$. For each pair $(b,Q)$ choose a point of $b\cap2Q$ and assign the pair to the larger cell $\widehat Q$ containing that point. Then $2Q\subset5\widehat Q$. Pull the lists back by this assignment. For a fixed $Q$ only $O(1)$ larger cells are possible, and each larger cell accounts for $O(K_0^2)$ original cells per strip. Thus the multiplicity, list sizes and number of marks increase by at most $R^{o(1)}$, as required.
\end{proof}

\section{Products of packets and two angular widths}\label{s:twowidth}
We now estimate $\sum_P\|\mathcal H_P\|_4^4$ in~\eqref{e:sub}. Expanding $\mathcal H_P^2$ leads to products of packets. For each angular separation we count, first, how many products can contribute at one frequency and, second, how many pairs of strips meet in a cell. When $k\ge1/2$ in Proposition~\ref{p:compress}, these counts will use different angular widths.

All packets are indexed by $\mathcal D'$. For upper bounds on their energies we use the common weight
\Be\label{e:majorenergy}
              \frac{\mathcal E}{\#\mathcal D'},\qquad
                     \mathcal E=R^{f_0+\ell_P-\nu}.
\Ee
This majorizes the energies up to $R^{o(1)}$ by~\eqref{e:active} and their dyadic range. By~\eqref{e:realterm} the new weights divided by $\mathcal E$ are still comparable with the terminal probabilities up to these factors. In particular~\eqref{e:strip17} holds for them by the same proof. For a group $b\subset\mathcal D'$ and a square $P$ put
\Bes
 e_b=\frac{\mathcal E\,\#b}{\#\mathcal D'},\qquad
 e_b^P=\frac{\mathcal E\,\#\{U\in b:P(U)=P\}}{\#\mathcal D'},\qquad
 G_b=\sum_{\substack{U\in b\\P(U)=P}} p_\theta H_U\,.
\Ees
We suppress $P$ in $G_b$. Here $p_\theta$ denotes $m_\theta^P n_\theta$ or the product obtained by omitting the same specified factors for every $\theta$ in the group. Whenever we use frequency localization below, the inequalities allow the additive errors specified in Section~\ref{s:conv}.

\subsection{Products at fixed radii}
Suppose all packets in $b$ have radius $\rho$ and all those in $b'$ have radius $\rho'$, where $\rho,\rho'\in[1,2]$ need not coincide. For every $P$, and also after restricting either group to a subcollection, we have
\Be\label{e:angcord}
     \int|G_b G_{b'}|^2\ls
        \sum_{U\in b,\,U'\in b'}\int |H_U H_{U'}|^2 ,
\Ee
where the sum on the right is at the given $P$. If all angles of intersection are comparable to $v\ge\delta$, we obtain
\Be\label{e:ange}
 \|G_bG_{b'}\|_2^2\ls\frac{e_b^P e_{b'}^P}{R^2 v}\,.
\Ee

We give the orthogonality argument including the cutoffs. Begin with the largest occurring angular width $w$. Split both sides by the intervals of that width. Each such sum has frequencies in an arc of length $\ls w$ with radial error $\ls w^2$ at its prescribed radius. Indeed, for a factor at width $w'\le w$ on rectangles of relative length $s'$, the frequency increments $\Delta\xi_\parallel,\Delta\xi_\perp$ along and across the axis satisfy
\Bes
 |\Delta\xi_\parallel|\ls 1/(s'R)\le w'/r,\qquad
 |\Delta\xi_\perp|\ls 1/(s'w'R)\le1/r\,.
\Ees
Pass to the packet axis using the angular difference $O(w')$. This and~\eqref{e:freqnew} give the assertion, including the quadratic contribution of the transverse increment. The tail justification is the same as for~\eqref{e:sampenergy}. Let $\xi'_1,\xi'_2$ be frequencies of the two sums, $\zeta=\xi'_1+\xi'_2$ and $\gamma$ the angle between $-\xi'_1$ and $-\xi'_2$. Since their lengths equal $\rho,\rho'$ up to errors $\ls w^2$, the cosine rule gives
\Bes
 \big||\zeta|^2-\rho^2-(\rho')^2-2\rho\rho'\cos\gamma\big|\ls w^2\,.
\Ees
In our small cone, $|\cos\gamma-\cos\gamma'|\gc|\gamma-\gamma'|^2$ for nonnegative angles. Hence $|\gamma|$ is determined to within $\ls w$. For either sign of the relative angle, the direction of $-\zeta$ then gives the directions of both negative frequency vectors to the same accuracy. Indeed, identifying the plane with $\C$, the angle of the first direction is $\arg(-\zeta)-\arg(\rho+\rho'\exp(\pm i\gamma))$ up to this error. The modulus of $\rho+\rho'\exp(\pm i\gamma)$ is bounded below since the cone is small. By~\eqref{e:freqnew} and the bounds on frequency increments, each negative frequency direction differs from its packet direction by $\ls\delta\le w$. Thus only $R^{o(1)}$ pairs of width-$w$ intervals can contribute at a given frequency. For the sums $G_{b,I}$ restricted to $\theta\subset I$, Plancherel's theorem gives
\Bes
 \|G_bG_{b'}\|_2^2\ls
        \sum_{|I|=|I'|=w}\|G_{b,I}G_{b',I'}\|_2^2\,.
\Ees
In each product the factors of width $w$ are common on each side. Bound them by one and continue to the next width. At width $\delta$ use the same argument without cutoffs, followed by bounded overlap up to subpower factors of the parallel translates for fixed $P,c,\theta$. At this last step a sum at a fixed direction has squared modulus bounded by $R^{o(1)}$ times the sum of squared packet moduli, point by point. Summing both directions proves~\eqref{e:angcord}. In this iteration only $O(m)$ different widths occur. The exponents of the Fourier and spatial enlargements can be taken $o(1/m)$, using the convention in Section~\ref{s:conv}, so the product of the losses is $\ls1$. Finally the intersection of two natural strips has area at most $R^{o(1)}r^2/v$. This and~\eqref{e:envelnew} prove~\eqref{e:ange}.

For any disjoint groups at fixed individual radii we also have
\Be\label{e:angsquare}
           \sum_P\int\left(\sum_b|G_b|^2\right)^2
                                      \ls R^{-\nu}\mathcal E .
\Ee
In fact expand the square and use~\eqref{e:angcord}. Fix a first terminal packet. All second strips meeting it at angle $\lc v$ lie in a strip of width $\ls vR$. By~\eqref{e:strip17} their total weight at this $P$ is $\ls R^{-\nu}vR^2$. Use the area estimate at angles comparable to $v$, using $v=\delta$ also for smaller angles. The contribution is $\ls R^{-\nu}$ times the first weight. Summing over the first packet and the dyadic angles gives~\eqref{e:angsquare}. The argument permits $R^{o(1)}$ repetitions and passage to subcollections.

\subsection{The angular pairs and the cells}
Write $\mathcal H_{P,J}$ for the part of~\eqref{e:ysum} with $\theta\subset J$. To expand $\mathcal H_P^2$, partition the ordered pairs of slope intervals as follows. On the slope interval use maximal pairs $J,J'$ of equal dyadic length $v$ at distance at least four times that length, stopping at $\delta$ and taking the remaining pairs there. Each interval has boundedly many partners. The directions are within $O(v)$ of a common direction and are separated by $\sim v$ except possibly at the last scale. Denote the pairs at length $v$ by $\mathcal W_v$. Their total contribution at this separation is
\Bes
 \mathcal B_v=\sum_{(J,J')\in\mathcal W_v}\sum_P
              \|\mathcal H_{P,J}\mathcal H_{P,J'}\|_2^2\,.
\Ees
We have
\begin{align*}
 \mathcal H_P^2&=\sum_v\sum_{(J,J')\in\mathcal W_v}
                          \mathcal H_{P,J}\mathcal H_{P,J'},\\
 \sum_P\|\mathcal H_P\|_4^4
 &\ls\sum_v\mathcal B_v\,.
\end{align*}
For the inequality first apply Cauchy--Schwarz in the $O(\log R)$ lengths. At each length, by~\eqref{e:freqnew} and the frequency increments just proved, the direction opposite to the frequency sum lies within $R^{o(1)}v$ of both intervals. Thus the products have overlap $\ls1$ in frequency and we can use Plancherel.

For one pair split each side by the finest angular grid of width greater than $v$ occurring in the cutoffs, if there is one. This gives a bounded number of parts. All factors of widths greater than $v$ can then be taken outside the absolute value and bounded by one. On a cell where the marks make certain summands vanish, we omit those summands before taking out the common factors. Thus we may use the same subproduct in $G_b$ throughout the grid, even though the groups present on each cell may differ.

At any relative width $\delta\le A_1\le v$ use cells of length $(A_1/v)R$ and width $A_1R$ as in Section~\ref{s:cells}. A smooth cutoff on such a cell gives frequency increments $\ls v/(A_1 R)$ along its axis and $\ls1/(A_1 R)$ across it. Thus after multiplying by the cutoff the frequencies of a packet at radius $\rho_c$ and direction $\theta$ satisfy
\Be\label{e:frequencycell}
         \angle(-\xi',\theta)\ls A_1,\qquad
                       \big||\xi'|-\rho_c\big|\ls v A_1 .
\Ee
Indeed this holds also with all remaining factors of widths at most $v$ by the preceding calculation and $A_1\ge\delta$. Hence, for two sums of packets at this pair, if the first direction and radius are specified to $O(A_1)$ and $O(v A_1)$ respectively, their frequency sum determines the second direction and radius with the same respective accuracies up to subpower factors. Subtract the first central vector from the given sum. The uncertainty is $\ls A_1$ across the common axis and $\ls v A_1$ along it. Since the transverse components are $O(v)$ up to the same losses, this gives the asserted bounds. We also use the following converse form. If both radii are specified to $O(v A_1)$, then the sum restricts the two directions to at most two ordered pairs of intervals of length $\ls A_1$. Indeed, if the error is smaller than a sufficiently small multiple of $v^2$ in the cosine rule, divide the error $\ls vA_1$ by a sine comparable to $v$. For each sign of the relative angle use the argument formula above. The two choices are reflections across the line through the frequency sum. When $v\ls A_1$, the original intervals suffice. This includes the remaining pairs at $v=\delta$.

\subsection{Choice of a width for each pair}
We shall make the marks separately for the dyadic values of $v$ and combine them by union. All estimates hold uniformly under enlarging the selections of rectangles. To justify using limiting scales, it suffices to treat an arbitrary sequence of such $v$ and to pass to a subsequence with $u=\lim\log_R(1/v)$. Indeed, if for some fixed loss in the inequalities there were a failing dyadic length for arbitrarily large members of the sequence, take such a length at each of them. The subpower estimates below contradict this failure. In Section~\ref{s:radon17} we choose an additional exponent $\alpha_0>0$ smaller than the prescribed loss. The total number of lengths is $O(\log R)$. We round the real angular exponents to the grid, in the order required by the inequalities. Two comparable scales up to a factor $R^{o(1)}$ can be used interchangeably in the counts, by subdivision. At equality of limiting exponents we use the case allowing the larger cells, with these losses.

\subsection{The case \texorpdfstring{$k\ge1/2$}{of a large transverse width}}
Take the pair $(h_0,k)$ from Proposition~\ref{p:compress} and recall from~\eqref{e:Gform} that $a=1-k$, $m_c=H(c\mid T_a)$ and $\kappa=H(\theta_a\mid W,c)$. By~\eqref{e:majorenergy} and the decomposition into angular pairs, it suffices for~\eqref{e:sub} to prove
\Bes
 \frac{\mathcal E}{F^2}\mathcal B_v\ls B^2
\Ees
for each dyadic $v$. First suppose $u\ge a$. At any point on each side of the angular pair the possible lines have $\ls1$ choices of $T_a$, since their directions lie in an interval of length $\ls R^{-a}$ and their strips contain the point. By~\eqref{e:delregular} the number of possible $c$ for each is $\ls R^{m_c}$. Group the packets by $(J,T_a,c)$. Cauchy--Schwarz on each side of the product, followed by~\eqref{e:angsquare}, gives
\begin{align*}
 \sum_{(J,J')\in\mathcal W_v}\sum_P
     \|\mathcal H_{P,J}\mathcal H_{P,J'}\|_2^2
 &\ls R^{2m_c}\sum_P\int\left(\sum_b|G_b|^2\right)^2\\
 &\ls R^{2m_c-\nu}\mathcal E\,.
\end{align*}
Here the groups are disjoint at fixed $v$, and each $J$ has boundedly many partners. Multiplying by $\mathcal E/F^2$ yields
\Be\label{e:near17}
 \frac{\mathcal E}{F^2}\mathcal B_v\ls R^{2m_c-3\nu}
                         (R^{f_0+\ell_P}/F)^2\ls L^2\le B^2 ,
\Ee
by~\eqref{e:twosum} and~\eqref{e:active}. This includes the bottom pairs.

Now let $u<a$ and put
\Bes
 d=\max(h_0,u),\qquad H_0=R^{-d},\qquad A_1=R^{-a},\qquad
                      W'=W_d^{d+k} .
\Ees
We use dyadic widths as in~\eqref{e:mesh}, with the displayed values indicating their limiting exponents. When $d=u$ one may take $H_0$ comparable to $v$ up to a subpower factor. If $h_0=a$, the two widths coincide. The argument below also covers this case, with $\kappa_d=0$ and the fine groups distinguished within one coarse group only by the radius. Define
\begin{align}
 G_0&=H(T_d)+2-d-f_0,\qquad
                 \kappa_d=H(\theta_a\mid W',c),\notag\\
 n_*'&=H(T_a,c\mid T_d)=G-G_0+a-d .
                                                    \label{e:coarsepar}
\end{align}
We have $G_0\ge A_X(d)$ by the area of a full strip. Also
\Be\label{e:shiftkappa}
             (a-d)-\kappa_d\le t_*-\kappa .
\Ee
Indeed $W,\theta_d$ specify $W'$ since the widths are equal. Consequently $\kappa\le d-h_0+\kappa_d$.

The count at width $A_1$ will use the angular uncertainty $\kappa_d$ remaining after $W',c$ have been specified. The count at width $H_0$ will use the cell multiplicities from Section~\ref{s:cells}. A coarse group $g$ is specified by $T_d$, without $P$ or $c$. A fine group $b$ is specified by $T_a,c$, still without $P$. Include $T_d$ in the fine specification if necessary to have literal containment. The equality in~\eqref{e:coarsepar} is unchanged. By the regularity of the terminal distribution the coarse groups satisfy
\begin{align}
 \#\{g\}&=R^{o(1)}R^{f_0-2+G_0}/H_0,\qquad
         D_1=R^{\ell_P-G_0},\notag\\
 e_g&=R^{o(1)}D_1 R^{-\nu} H_0 R^2,\qquad
              e_g^P\ls R^{-J_d}e_g .                 \label{e:coarseweight}
\end{align}
These counts and weights refer to the full groups in $\mathcal D'$. Indeed, $\#\{g\}=R^{H(T_d)+o(1)}$, the weight per group is $\mathcal E R^{-H(T_d)+o(1)}$, and the fraction at $P$ is at most $R^{-H(P\mid T_d)+o(1)}$ by~\eqref{e:delregular}. Upon restricting the groups to either member of an angular pair we use the full weights as upper bounds. Since $H_0\ls v$, each group occurs in at most $R^{o(1)}$ pairs. In particular
\Bes
 D_1H_0\#\{g\}\ls R^{f_0+\ell_P-2}\ls\mu L
\Ees
by~\eqref{e:active}. If $d=h_0$ apply Lemma~\ref{l:cell} to these groups. If $d=u>h_0$, use no marks and the bounds $M_0,L_0\ls1$. Indeed $H_0/v=R^{o(1)}$, so a strip meets at most $R^{o(1)}$ cells. Within one interval of directions a cell determines the slope bin and the intercept bin of $T_d$ up to $R^{o(1)}$ choices. In the latter case we use~\eqref{e:cellbound} with $B$ replaced by $D_1$.

\begin{lemma}\label{l:finecell}
For any fixed coarse group, at most $R^{n_*'-\kappa_d+o(1)}$ of its fine groups can meet a given doubled cell of dimensions $(A_1/v)R$ by $A_1 R$ on one side of the interval pair, in the fixed enlargement of $Q_y$.
\end{lemma}
\begin{proof}
There are $R^{n_*'+o(1)}$ fine groups with probabilities $R^{-n_*'+o(1)}$ conditional on the coarse group. We bound the conditional probability of the ones in question. Fix in addition $W',c$. For a packet meeting the doubled cell, the direction at level $a$ is specified up to $R^{o(1)}$ choices by $W'$ and the cell. This is true for every path belonging to a fine group in question, even if only one packet of the group meets the cell. Indeed the lines of the group differ by $\ls A_1 R$ transversely over the whole region and have directions within $O(A_1)$. To see the role of~\eqref{e:away}, take two such paths, indexed by $p=1,2$, with the same $W'$. Write $X_p=(z_{0,p},t_{0,p})$ for their starting points and $\sigma_{l,p}$ for their terminal slopes. If $(z_Q,t_Q)$ is the cell center, then
\Bes
 |z_Q-z_{0,p}-(t_Q-t_{0,p})\sigma_{l,p}|\ls A_1R\,.
\Ees
Indeed,~\eqref{e:delpath} allows an error $\ls r\le A_1R$, and the length of the cell contributes at most $O(v(A_1/v)R)$ in the transverse direction. Since the two starting points lie in $W'$, their time difference is $O(R^{d+k})$ and their transverse displacement relative to its slope is $O(R^k)$. Each terminal slope differs from that slope by $O(R^{-d})$. Subtraction gives
\Bes
 |t_Q-t_{0,1}|\,|\sigma_{l,1}-\sigma_{l,2}|
          \ls A_1R+R^k+R^{d+k}R^{-d}\ls A_1R\,.
\Ees
Here $A_1/v\to0$ since $u<a$, so~\eqref{e:away} yields $|t_Q-t_{0,1}|\sim R$. The possible slopes therefore lie in an interval of length $\ls A_1$, as claimed.

The conditional probability of these choices is $\ls R^{-\kappa_d}$ by~\eqref{e:delregular}. The additional conditioning on $T_d$ costs only a subpower factor since $W'$ determines $T_d$. Average over $W',c$ and use the lower bound for each fine group probability. This proves the lemma.
\end{proof}

\subsection{Counting once at each width}
Fix one family of lists on each side, with parameters $M_0,L_0$ and $M'_0,L'_0$. Interchange sides so $L_0\ge L'_0$. Work first on a coarse cell. Omit the removed pairs there, and make the bounded subdivision to drop the common cutoffs described above. Use the finer cells with the same central axis. If the two grids have different orientations, use the axis of the common angular pair for both. Changing by $O(v)$ moves the end of a cell by only a constant times its width. At any one of the finer cells the first side has at most $R^{o(1)}M_0 R^{n_*'-\kappa_d}$ fine groups, by Lemma~\ref{l:finecell}. Apply Cauchy--Schwarz with this number. For fixed first fine group $b$, Plancherel separates the second fine groups in the products at cost $\ls R^{m_c}$. In fact~\eqref{e:frequencycell} determines the direction to $\ls A_1$. The cell then determines the intercept at that width, up to $\ls1$ possibilities. The number of radii per $T_a$ is bounded by $R^{m_c+o(1)}$. In particular, if $\chi_q$ is a smooth function supported on the double of the fine cell $q$, equal to one on $q$ and adapted to its side lengths, we obtain
\begin{align*}
 &\int \chi_q^4
  \left|\left(\sum_b G_b\right)\left(\sum_{b'}G_{b'}\right)\right|^2\\
 &\hspace{12mm}\ls M_0R^{n_*'-\kappa_d+m_c}
             \sum_{b,b'}\int\chi_q^4 |G_bG_{b'}|^2\,.
\end{align*}
The sums use only groups from the chosen lists on the coarse cell whose strips meet $2q$. The factor $M_0R^{n_*'-\kappa_d}$ comes from Cauchy--Schwarz in $b$, and $R^{m_c}$ from the frequency overlap in $b'$ for fixed $b$.

We bound the integral over a coarse cell by summing the displayed inequality over the fine cells meeting it. The index sets for the coarse lists are fixed on that coarse cell. One may subdivide each fine sum by the bounded angular subdivision before using Plancherel. A fixed pair of fine groups now has its product integral bounded by~\eqref{e:ange} after summing the localizations. Indeed the bumps have bounded overlap, and the two groups, with their angular subdivisions, are fixed independently of the cells where they occur.

The second count is made at the coarser width. For each second coarse group at most $L'_0M_0$ first coarse groups have a common cell on the lists. For any such pair, add over \emph{all} pairs of their fine groups and then over $P$. The energy sum is bounded by
\Be\label{e:joint17}
           \sum_P e_g^P e_{g'}^P\ls R^{-J_d} e_g e_{g'} .
\Ee
Indeed $\sum_{b\subset g}e_b^P\le e_g^P$, and~\eqref{e:coarseweight} bounds $e_g^P$ by $R^{-J_d+o(1)}e_g$. Because we summed the localized integrals before using~\eqref{e:ange}, there is only one contribution for each pair of fine groups. Multiplying the local factor $M_0R^{n_*'-\kappa_d+m_c}$ by the partner count $L'_0M_0$, and using $L'_0\le L_0$, gives, after choosing a pair of families with the largest bound,
\Be\label{e:finecoarse}
 \mathcal B_v\ls R^{n_*'-\kappa_d+m_c-J_d}
       M_0^2 L_0\,\#\{g\}\,
                 \frac{(D_1 R^{-\nu} H_0 R^2)^2}{R^2 v}.
\Ee
Cauchy--Schwarz over the families contributes a factor $R^{o(1)}$. Let $B_1=B$ for $d=h_0$ and $B_1=D_1$ otherwise. Since $D_1^2M_0^2L_0H_0/v\ls B_1^2$, the factors after $R^{n_*'-\kappa_d+m_c-J_d}$ in~\eqref{e:finecoarse} satisfy
\Bes
  M_0^2 L_0\#\{g\}\frac{(D_1 R^{-\nu} H_0 R^2)^2}{R^2v}
  \ls B_1^2\#\{g\}H_0R^{2-2\nu}
  \ls B_1^2R^{f_0+G_0-2\nu}\,.
\Ees
Substitute $n_*'=G-G_0+a-d$ from~\eqref{e:coarsepar} and multiply by $\mathcal E/F^2$. We get
\Be\label{e:realexpo}
 \frac{\mathcal E}{F^2}\mathcal B_v\ls B_1^2 R^{2(f_0-f_1^*)}
           R^{\ell_P-J_d+G+m_c+(a-d)-\kappa_d-3\nu}.
\Ee
By~\eqref{e:aux17},~\eqref{e:shiftkappa} and~\eqref{e:twosum} the last exponent is bounded by
\Bes
     A_X(d)-A(d)+G+m_c+t_*-\kappa-3\nu
                         \le A_X(d)-A_X(h_0).
\Ees
If $d=h_0$ this upper bound is zero and $B_1=B$. If $d=u>h_0$ then $B_1=D_1$ and
\Bes
       D_1^2 R^{2(f_0-f_1^*)}\ls L^2 R^{-2G_0}
                                       \le B^2 R^{-2A_X(d)} .
\Ees
As $A_X(h_0),A_X(d)\ge0$, in both cases~\eqref{e:realexpo} is bounded by $R^{o(1)}B^2$. Together with~\eqref{e:near17}, the sum over $v$ proves~\eqref{e:sub} for $k\ge l$.

\section{Successive grouping of the radii}\label{s:radon17}

It remains to prove Lemma~\ref{l:subset} for $k<1/2$. In this case the rectangle in Proposition~\ref{p:compress} is narrower than a packet strip. We use~\eqref{e:simplecase} at the packet width $r$, and group the radii over successively wider strips. For a given strip, different radius labels correspond to disjoint sets of starting squares. Thus when several labels are combined, the area occupied by their union increases. We show that the resulting density bound controls the multiplicity in the product estimate, with a total factor at most $R^{2g_0+o(1)}$ before the final cell estimate.

\subsection{A covering of lines}\label{s:richcover}

After rescaling the spatial coordinates by $R$, we need to cover the lines whose neighborhoods contain a prescribed area of the starting squares. In the following lemma we use local Cartesian coordinates $(x,y)$ in a bounded square and write a line as $y=mx+b$ with $m,b$ in a fixed bounded region. For a dyadic square $B$ of side $a_B$ in the $(m,b)$ plane let $l_B$ be the line given by its center. We write $l^{(u)}$ for the $u$-neighborhood of a line.

\begin{lemma}\label{l:richcover}
Let $A$ be a measurable subset of the square, $R^{-2}\le\omega\le1$ and $R^{-C_0}\le\lambda\le C_0$ for a fixed $C_0>0$. Suppose each line $l$ in a family satisfies
\Bes
                  |A\cap l^{(C_0\omega)}|\ge\lambda\omega .
\Ees
For any $\zeta>0$ and sufficiently large $R$ the parameters $(m,b)$ of the lines can be covered by disjoint dyadic squares $B$ of sides $\omega/2\le a_B\le1$ with
\begin{align}
 \sum_B a_B&\lc (\log(2R))^3 |A|/\lambda^2,\label{e:richcover}\\
 |A\cap l_B^{(C R^\zeta a_B)}|
            &\gc a_B\lambda/\log(2R) .\label{e:richlower}
\end{align}
The constants may depend on the fixed bounds and $\zeta$.
\end{lemma}

\begin{proof}
We decompose a smoothed line integral by dyadic widths. At each width an $L_2$ estimate in the parameter plane will bound the number of squares needed for the cover. Choose a nonnegative Schwartz function $\phi$ on the line with compactly supported Fourier transform, at least one on a sufficiently large fixed interval about zero. For example, take the squared modulus of a dilate of the inverse transform of a smooth bump of positive integral, multiplied by a constant. Put $f=\ind_A$ and
\Bes
 X_a f(m,b)=\frac1a\int_{\R^2}
                 f(x,y)\phi\big((y-mx-b)/a\big)\dd x\dd y .
\Ees
Let $a_0$ be the largest dyadic number at most $\omega$. Then $X_{a_0} f(m,b)\gc\lambda$ on the prescribed parameter set. Put $D_a=X_a f-X_{2a} f$ for dyadic $a_0\le a<1$. Since
\Bes
 X_{a_0} f=X_1 f+\sum_{\substack{a_0\le a<1\\a\ {\rm dyadic}}}D_a
\Ees
has at most $O(\log(2R))$ summands, at every parameter under consideration one summand is at least $c\lambda/\log(2R)$. Assign the parameter to one such scale, using scale one for $X_1 f$.

We have
\Be\label{e:radonL2}
           \|D_a\|_{L_2(\R^2_{m,b})}^2\lc a |A|.
\Ee
Indeed Fourier transformation in $b$ gives
\Bes
 \widehat{D_a}(m,\tau)=
    \big(\wh\phi(-a\tau)-\wh\phi(-2a\tau)\big)
                                  \wh f(-m\tau,\tau),
\Ees
where the hat on the left is in the second variable only. After Plancherel and the substitution $\xi_1=-m\tau$, the weight is bounded by $C\min(1,a^2\tau^2)/|\tau|\le C a$. This proves~\eqref{e:radonL2}. Furthermore the full Fourier transform in $m,b$ is supported in a ball of radius $C/a$. In the last display $|\tau|\lc1/a$ and the dependence of $\wh f(-m\tau,\tau)$ on $m$ is through exponentials of frequencies $x\tau$ with $|x|$ bounded. This also proves the support assertion by testing against Schwartz functions.

For every square $B$ of side $a<1$ which has an assigned parameter at this scale, take one such point $z_B$. Reproduction by a smooth multiplier equal to one on the frequency ball and Cauchy--Schwarz give
\Bes
 |D_a(z_B)|^2\lc
    a^{-2}\int(1+|z_B-z|/a)^{-4}|D_a(z)|^2\dd z .
\Ees
The weights sum to a bounded quantity since there is at most one point per grid square. It follows that
\Bes
 \#\{B:a_B=a\}\frac{\lambda^2}{(\log(2R))^2}
                    \lc a^{-2}\|D_a\|_2^2\lc |A|/a.
\Ees
At side one there are boundedly many squares and $X_1 f\lc|A|$, which gives the same counting bound. Summing gives~\eqref{e:richcover}. At an assigned point $X_a f\gc\lambda/\log(2R)$ since $X_{2a} f\ge0$ when $a<1$. The part beyond distance $C R^\zeta a$ from $l_B$ is smaller than any fixed negative power of $R$, by the rapid decrease of $\phi$ and the distance between the two parameters. Since $\phi$ is bounded,~\eqref{e:richlower} follows. Keep only the maximal dyadic squares in the collection. The two estimates persist and the squares are now disjoint.
\end{proof}

\subsection{The density increments}
Fix a sequence of dyadic angular lengths $v$ with $\log_R(1/v)\to u$, and let $v_0$ be the smallest member of $\mathcal S_m$ at least $v$. We group the radius labels at widths $v_0 A_j$ because~\eqref{e:frequencycell} resolves a radius to this accuracy on a cell of relative width $A_j$. Fix $0<\alpha_0<1$. We claim that there are an integer $1\le i\le\lceil 2/\alpha_0\rceil+2$ and angular exponents
\Bes
           l=a_0\ge a_1\ge\cdots\ge a_i\ge0
\Ees
with the following properties. At finite $R$ we use grid points converging to the indicated exponents. Write $A_j=L_{a_j}^{-1}$ for the corresponding widths, $C_0=c$, and for $j\ge1$ let $C_j$ be the dyadic interval of length $v_0 A_j$ containing $\rho_c$. The intervals are nested. With the usual convention of taking the limiting entropies, put
\begin{align}
 m_j&=H(C_{j-1}\mid T_{a_j},C_j),&
        g_j&=g_0-\sum_{\iota=1}^j m_\iota .          \label{e:increment}
\end{align}
Then
\begin{align}
 g_j&\ge0,\quad
 H(T_{a_j},C_{j-1})+2-a_j-f_0\le 2g_{j-1},
                                               &&1\le j\le i, \label{e:rdcount}\\
 a_j&>u\quad(1\le j<i),\qquad
             a_i\le u\quad\text{or}\quad m_i\le\alpha_0 .
                                                            \label{e:rdstop}
\end{align}

The number $R^{m_j+o(1)}$ counts the previous labels $C_{j-1}$ compatible with one strip index $T_{a_j}$ and one new label $C_j$. We verify inductively that $R^{-g_j}$ is a lower bound, up to $R^{o(1)}$, for the density of starting squares in a suitable family of strips. Consider the unit squares of the starting vertices of the regularized paths. For a radius label $C$ let $X_C$ be the union belonging to that label. This is well defined since the radius is a function of $X$. For disjoint radius intervals the sets $X_C$ are disjoint up to boundaries. Throughout the covering argument divide spatial coordinates by $R$. Thus the total area of the rescaled sets, still denoted by $X_C$, is at most $R^{f_0-2+o(1)}$. Each occupied $T_l,c$ has in the corresponding strip of width $R^{o(1)}\delta$ at least $R^{-g_0-o(1)}\delta$ area of $X_c$. Indeed~\eqref{e:delregular} counts $R^{3/2-g_0+o(1)}$ distinct initial squares for this conditioning, and~\eqref{e:delpath} locates them.

Suppose at step $j-1$ we have a subfamily of terminals of probability at least $R^{-o(1)}$, and in each of its strips $T_{a_{j-1}}$ a portion of $X_{C_{j-1}}$ of area at least $R^{-g_{j-1}-o(1)} A_{j-1}$. The allowed enlargement of the width is $R^{o(1)}$. Apply Lemma~\ref{l:richcover} within each fixed $C_{j-1}$. One may first cover an enlarged strip by $R^{o(1)}$ parallel strips of the original width and use one with largest area. The axis changes by $\ls A_{j-1}$. Use $\zeta$ tending to zero sufficiently slowly in the lemma. Sort by the covering width, rounding it up to the grid subject to $A_j\ge A_{j-1}$. Keep a common width on a subfamily of probability $R^{-o(1)}$, and pass to a subsequence on which the exponent has a limit. At that width each parameter square gives $\ls1$ possible values of $T_{a_j}$, by the displacement bound for axes and the rounding, which costs at most $O(R^{1/m})$. Thus the number of pairs $T_{a_j},C_{j-1}$ in the subfamily is at most
\Bes
                    R^{o(1)}R^{f_0-2+2g_{j-1}}/A_j .
\Ees
By~\eqref{e:delregular}, each such pair has probability at most $R^{-H(T_{a_j},C_{j-1})+o(1)}$ in the original distribution. The total probability of the subfamily is at least $R^{-o(1)}$, so
\Bes
 R^{-o(1)}\le R^{f_0-2+2g_{j-1}+a_j-H(T_{a_j},C_{j-1})+o(1)}\,.
\Ees
Taking logarithms gives the entropy bound in~\eqref{e:rdcount}. Also, by~\eqref{e:richlower}, each such pair has an area at least $R^{-g_{j-1}-o(1)} A_j$ of $X_{C_{j-1}}$ in a strip of width $\ls A_j$ at this $T_{a_j}$.

Now group by $T_{a_j},C_j$. For a subfamily still of probability $R^{-o(1)}$ there are at least $R^{m_j-o(1)}$ distinct previous radius labels in each group. To check this, sort the groups by the dyadic range of this number and keep a range of largest probability. By the original conditional probability bound $R^{-m_j+o(1)}$, any range with upper endpoint $D$ carries at most $D R^{-m_j+o(1)}$ of the original probability. Add the disjoint areas for the previous labels in a common enlarged strip for $T_{a_j}$. The area of $X_{C_j}$ in this strip is at least
\Bes
 R^{m_j-o(1)}R^{-g_{j-1}-o(1)}A_j=R^{-g_j-o(1)}A_j\,.
\Ees
The strip itself has area $\ls A_j$, so $g_j\ge0$. Stop at the first $j\ge1$ with $a_j\le u$ or $m_j\le\alpha_0$. Every preceding step reduces $g_{j-1}$ by more than $\alpha_0$, and $g_0\le3/2$. This proves the length bound and~\eqref{e:rdstop}. These auxiliary subfamilies were used only to prove the entropy inequalities. From now on we use all of $\mathcal D'$.

\subsection{Orthogonality between successive levels}
Fix $(J,J')\in\mathcal W_v$. Fix the subdivision on which the factors of width greater than $v$ are common. On each cell we first omit the summands that vanish there by the marking rule, and only then bound the common factors by one. For the products of the remaining factors, group the packets on each side by
\Bes
                        b_j=(T_{a_j},C_{j-1}).
\Ees
They are nested, using the dyadic grids for the full terminal lines. If necessary include the ancestor specifications, which cost zero entropy by~\eqref{e:slotequiv}. For $j<i$ take a pair of groups $b_{j+1},b'_{j+1}$, one from each side, at fixed $P$. We have
\Be\label{e:groupstep}
   \int|G_{b_{j+1}}G_{b'_{j+1}}|^2
     \ls R^{2m_j}
       \sum_{b_j\subset b_{j+1},\, b'_j\subset b'_{j+1}}
                           \int |G_{b_j}G_{b'_j}|^2 .
\Ee
Use cells of width $A_j$ and length $A_j/v$ in units of $R$. Take smooth bumps $\chi_Q$ supported on $2Q$ with $\sum_Q\chi_Q^4=1$. They can be obtained by dividing ordinary nonnegative bumps by the fourth root of the sum of their fourth powers. Both radii lie in prescribed intervals of length $v_0 A_j\ls v A_j$. By~\eqref{e:frequencycell} and the cosine rule, at a fixed frequency sum both directions are determined to $\ls A_j$. On the doubled cell this leaves $\ls1$ choices for the two line intervals at width $A_j$. The numbers of previous radius labels are at most $R^{m_j+o(1)}$ on each side by~\eqref{e:delregular}. Thus at most $R^{2m_j+o(1)}$ products $\chi_Q^2G_{b_j}G_{b'_j}$ have Fourier supports containing a given frequency, up to the tail convention in Section~\ref{s:conv}. Plancherel and $\sum_Q\chi_Q^4=1$ give
\begin{align*}
 \|G_{b_{j+1}}G_{b'_{j+1}}\|_2^2
 &=\sum_Q\left\|\sum_{b_j,b'_j}\chi_Q^2G_{b_j}G_{b'_j}\right\|_2^2\\
 &\ls R^{2m_j}\sum_{b_j,b'_j}\sum_Q
                  \|\chi_Q^2G_{b_j}G_{b'_j}\|_2^2\,.
\end{align*}
Here the sums are over the subgroups in~\eqref{e:groupstep}. Summing first in $Q$ proves that inequality. The condition $a_j>u$ ensures $A_j\le v$ for large $R$. At level one the individual radii are fixed. Thus the total loss before applying~\eqref{e:ange} or~\eqref{e:angsquare} is
\Be\label{e:telescope}
                   R^{2\sum_{j<i}m_j+o(1)}
                       =R^{2(g_0-g_{i-1})+o(1)} .
\Ee

\subsection{The last level}
Let $G_i^*=H(T_{a_i},C_{i-1})+2-a_i-f_0$. If $a_i\le u$, the directions on each side lie in an interval of length $\ls A_i$. At a point there are at most $R^{o(1)}$ possible line indices $T_{a_i}$. For each of them
\Be\label{e:lastnear}
                          H(C_{i-1}\mid T_{a_i})\le g_{i-1}.
\Ee
Indeed in the proof of~\eqref{e:rdcount} we obtained a subfamily of probability $R^{-o(1)}$ with disjoint portions of area $\gs R^{-g_{i-1}}A_i$ for distinct labels on this line interval, in a common strip of area $\ls A_i$. Thus each $T_{a_i}$ occurs with at most $R^{g_{i-1}+o(1)}$ labels in that subfamily. If $\Omega_i$ denotes the selected event,~\eqref{e:delregular} for the original distribution gives
\Bes
 R^{-o(1)}\le\mathbb P(\Omega_i)
 \le\sum_T\mathbb P(T_{a_i}=T)
            R^{g_{i-1}-H(C_{i-1}\mid T_{a_i})+o(1)}\,.
\Ees
This proves~\eqref{e:lastnear}. Use Cauchy--Schwarz on the two sides at a cost at most $R^{2g_{i-1}+o(1)}$. Follow by~\eqref{e:telescope} and~\eqref{e:angsquare}. After multiplication by $\mathcal E/F^2$ we get
\Bes
 \frac{\mathcal E}{F^2}\mathcal B_v\ls R^{2g_0-\nu}\mathcal E^2/F^2
                          \ls R^{2g_0-3\nu}L^2\le B^2
\Ees
by~\eqref{e:gamma17}.

Otherwise $a_i>u$ and $m_i\le\alpha_0$. The groups $b=b_i$ have weights and counts
\begin{align*}
 e_b&=R^{o(1)}D_1 R^{-\nu} A_i R^2,\qquad
                         D_1=R^{\ell_P-G_i^*},\\
 \#\{b\}&=R^{o(1)}R^{f_0-2+G_i^*}/A_i,\qquad
                          e_b^P\ls R^{-J_{\rm end}}e_b .
\end{align*}
As in~\eqref{e:coarseweight}, we use the full group weights to bound those of the subcollections in each angular pair. For the bound at fixed $P$, observe that $T_l,c$ determine $b_i$ and hence
\Bes
 H(P\mid b_i)\ge H(P\mid b_i,T_l,c)=H(P\mid T_l,c)=J_{\rm end}\,.
\Ees
Apply~\eqref{e:delregular} to the conditional counts for $P$. The total mass satisfies $D_1A_i\#\{b\}\ls R^{f_0+\ell_P-2}\ls\mu L$, as required in Lemma~\ref{l:cell} at width $A_i$. Use this lemma and the final cell calculation leading to~\eqref{e:finecoarse} with just this one width. More explicitly, in a cell first take Cauchy--Schwarz over at most $M_0$ first groups. With one of them fixed the first radius is known to $\ls v A_i$, since the label is either a single radius or an interval of length $v_0 A_{i-1}$. The frequency sum specifies the second direction to $\ls A_i$ and its radius to $\ls v A_i$. This leaves $\ls1$ choices for $T_{a_i},C_i$ and $\ls R^{m_i}$ for $C_{i-1}$. Use Plancherel with this multiplicity, and sum the cells for each pair. Apply~\eqref{e:groupstep} successively and then~\eqref{e:ange}. There are at most $L'_0 M_0$ partners for each second group, with $L'_0\le L_0$ after interchange. Sum the weights in $P$ as in~\eqref{e:joint17}. For the pair of families with the largest bound we obtain
\begin{align*}
 \mathcal B_v&\ls R^{m_i+2(g_0-g_{i-1})-J_{\rm end}}
      M_0^2 L_0\#\{b\}\frac{(D_1 R^{-\nu} A_i R^2)^2}{R^2 v}\\
 &\ls B^2 R^{f_0+G_i^*+m_i+2(g_0-g_{i-1})-J_{\rm end}-2\nu}\\
 &\ls B^2 R^{f_0+\alpha_0+2g_0-J_{\rm end}-2\nu},
\end{align*}
using~\eqref{e:cellbound} and~\eqref{e:rdcount}. Multiplication by $\mathcal E/F^2$ gives
\Bes
 \frac{\mathcal E}{F^2}\mathcal B_v\ls B^2 R^{2(f_0-f_1^*)+\alpha_0+
                                   2g_0+\ell_P-J_{\rm end}-3\nu}
                                      \ls B^2 R^{\alpha_0}
\Ees
by~\eqref{e:simplecase}. Choose $\alpha_0<\eta/10$. Take the union of the marked rectangles over the $O(\log R)$ lengths $v$. The proof of Lemma~\ref{l:cell} makes each removed summand vanish on its doubled cell. This remains true when the selection is enlarged, and the estimates for the other summands were uniform in the complementary factors. By~\eqref{e:markcell},~\eqref{e:realterm} and the bounds for the two cases of $k$, we obtain
\begin{align*}
 w'\#\mathcal R_{s',w'}&\ls \frac{\mu L}{B\sqrt{s'}},
 &\#\mathcal D'&\ge R^{-o(1)}\#\mathcal D,\\
 e(\mathcal D')\sum_P\|\mathcal H_P\|_4^4
   &\ls R^{\alpha_0}B^2F^2\,.
\end{align*}
For large $R$ these imply~\eqref{e:marksub} and~\eqref{e:sub}, contradicting the assumed failure of Lemma~\ref{l:subset}. This completes the proof of that lemma and hence of Proposition~\ref{p:vertex} by Lemma~\ref{l:stage}. \qed

\section{Passage to all radii and proof of the main results}\label{s:global}

We return to the notation of~\eqref{e:model}, with $t$ denoting the radius and $I=[1,2]$. We first pass from the level set estimate~\eqref{e:vertex} to a strong estimate on $I$. We then take the supremum over the dyadic dilates of $I$ before summing the spatial annuli in the Bochner--Riesz kernel.

\subsection{Strong estimates for a single interval of radii}
Set $p=3/2$. Suppose first that $|f|\le\ind_E$ and $E$ lies in a square $Q$ of side $R$. The case $|E|=0$ is immediate. Since $K_t$ is supported in a disc of radius $O(R)$ and $\|K_t\|_\infty\lc V^{-1}$ uniformly in $t\in I$, we have
\Bes
 \supp\MR f\subset CQ,\qquad
 \|\MR f\|_\infty\lc |E|/V\lc R^2|E|^{1/p}\,.
\Ees
Put $h_-=R^{-10}|E|^{1/p}$ and $h_+=CR^2|E|^{1/p}$, with $C$ large enough. By Proposition~\ref{p:vertex}, for any $\gamma>0$,
\begin{align*}
 \|\MR f\|_p^p
 &=p\int_0^{h_+}h^{p-1}|\{x:\MR f(x)>h\}|\dd h\\
 &\lc_\gamma R^2h_-^p+R^\gamma|E|\int_{h_-}^{h_+}\frac{\dd h}{h}
 \lc_\gamma R^\gamma\log(2R)|E|\,.
\end{align*}
Choosing $\gamma<p\eps$ gives $\|\MR f\|_p\lc_\eps R^\eps|E|^{1/p}$.

For general $f$ supported in $Q$, normalize $\|f\|_p=1$. The parts where $|f|<R^{-20}$ and $|f|>R^{20}$ have $L_1$ norms at most $R^{-18}$ and $R^{-10}$, respectively. For these use $\|\MR g\|_p\lc R^{2/p}\|g\|_1/V$. For each remaining dyadic layer $E_j=\{y\in Q:2^j\le |f(y)|<2^{j+1}\}$ apply the preceding bound to $2^{-j-1}f\ind_{E_j}$. Since $2^j|E_j|^{1/p}\le1$, we have
\Bes
 \|\MR(f\ind_{E_j})\|_p\lc_\eps R^{\eps/2}2^j|E_j|^{1/p}
                                \le R^{\eps/2}\,.
\Ees
There are $O(\log(2R))$ intermediate layers, giving the bound $O_\eps(R^\eps)$ after summation. Finally partition $\R^2$ into squares $Q$ of side $R$. Bounded overlap of the dilates $CQ$ gives, for $f\in L_p(\R^2)$,
\Bes
 \|\MR f\|_p^p\lc\sum_Q\|\MR(f\ind_Q)\|_p^p
      \lc_\eps R^{p\eps}\sum_Q\|f\ind_Q\|_p^p=R^{p\eps}\|f\|_p^p\,.
\Ees

At $p=1$ use $\|\sup_{t\in I}|K_t|\|_1\lc R^{1/2}$ and at $p=2$ use Lemma~\ref{l:ball}. We get
\Be\label{e:single}
 \|\MR f\|_p\lc_\eps R^{b+\eps}\|f\|_p,\qquad
 (p,b)=(1,1/2),\quad(3/2,0),\quad(2,0),
\Ee
where the loss $R^\eps$ is unnecessary at $1$ and $2$.

\subsection{All dilations of a fixed annulus}
For $k\in\Z$, $u\in I$ let
\Bes
 K_{k,u}(z)=2^{2k}K_u(2^kz),\quad
 V_kf=\sup_{u\in I}|K_{k,u}*f|,\quad V_*f=\sup_{k\in\Z}V_k f .
\Ees
Here $V_k,V_*$ are sublinear operators on functions $f\in L_p(\R^2)$. A change of variables gives $\|V_k\|_{p\to p}=\|\MR\|_{p\to p}$ for every $k$.

\begin{lemma}\label{l:all}
Suppose $1\le p<2$ and $A\ge1$ satisfy $\|V_k\|_{p\to p}\le A$ for every $k\in\Z$. Then
\Be\label{e:cz}
 \|V_*f\|_2\lc\|f\|_2,\qquad
 \|V_*f\|_{p,\infty}\lc_p A(\log(2R))^{1/p}\|f\|_p ,
\Ee
where $\|g\|_{p,\infty}=\sup_{\mu>0}\mu|\{|g|>\mu\}|^{1/p}$.
\end{lemma}
\begin{proof}
We first separate the frequency annuli for different $k$ to prove the $L_2$ estimate. We then use a Calder\'on--Zygmund decomposition at height $\mu/A$ to prove the weak type estimate. All suprema in $k$ may initially be taken over $|k|\le n$ for an arbitrary integer $n\ge1$.

Take a smooth $\chi$ supported in $1/4<|\xi|<4$, equal to one on $1/2\le|\xi|\le3$. Let $P_k:L_2(\R^2)\to L_2(\R^2)$ be defined by $\wh{P_k f}(\xi)=\chi(2^{-k}\xi)\wh f(\xi)$. In the integral for $\wh K_u$ put $z=Rw$. On the support of $1-\chi$ we have $|\nabla_w(u|w|-w\cdot\xi)|\gc1+|\xi|$. Integration by parts shows for every fixed $J$ and multi-index $m$ that
\Bes
 |\partial_\xi^m[(1-\chi(\xi))\wh K_u(\xi)]|
                  \lc_{J,m}R^{-J}(1+|\xi|)^{-J}.
\Ees
Indeed derivatives of the amplitude cost at most a fixed power of $R$, which is absorbed by additional integrations. Fourier inversion and dilation thus bound the convolution kernel of $f\mapsto K_{k,u}*((1-P_k)f)$ by $C_JR^{-J}2^{2k}(1+2^k|z|)^{-3}$. Integrating over concentric annuli gives
\Bes
 \sup_k V_k((1-P_k)f)(x)\lc_J R^{-J}\hl f(x),\qquad
 \hl f(x)=\sup_{d>0}\frac1{|B(x,d)|}\int_{B(x,d)}|f(y)|\dd y\,.
\Ees
This part is bounded on $L_2$ by the Hardy--Littlewood maximal theorem. For the other part, Plancherel's theorem gives
\Bes
 \left\|\sup_k V_k(P_k f)\right\|_2^2
 \le\sum_k\|V_k(P_k f)\|_2^2
 \lc\sum_k\|P_k f\|_2^2\lc\|f\|_2^2.
\Ees

For the weak type bound fix $f\in L_p(\R^2)$ and $\mu>0$, and set $a_0=\mu/A$. Write $\av{f}{Q}=|Q|^{-1}\int_Q f$ and let $\ell(Q)$ denote the side length of a cube $Q$. Use the maximal dyadic cubes $Q$ on which the average of $|f|^p$ exceeds $a_0^p$. Put $b_Q=(f-\av{f}{Q})\ind_Q$ and $g=f-\sum_Q b_Q$. The parent averages are at most $a_0^p$ and $|f|\le a_0$ a.e. off the cubes by differentiation. Hence
\begin{align*}
 &\sum_Q|Q|\le a_0^{-p}\|f\|_p^p,\qquad
 \|g\|_2^2\lc a_0^{2-p}\|f\|_p^p,\qquad \int b_Q=0,\\
 &\sum_Q\|b_Q\|_p^p\lc\|f\|_p^p,\qquad
 \sum_Q\|b_Q\|_1\lc a_0^{1-p}\|f\|_p^p .
\end{align*}
For example $\|g\|_\infty\lc a_0$ and Jensen's inequality gives $\|g\|_p\le\|f\|_p$. The first part of the lemma and Chebyshev's inequality bound the exceptional measure for $g$ by $C a_0^{-p}\|f\|_p^p$. The union of the dilates $C_3 Q$ has the same bound. Outside this union, put
\Bes
 \mathcal Q_k=\{Q:R^{-C_5}\le2^k\ell(Q)<C_4R\}
\Ees
with $C_4$ sufficiently large and $C_5>2$. The corresponding decomposition is
\begin{align*}
 V_*f
 &\le V_*g+\sum_Q\sum_{2^k\ell(Q)<R^{-C_5}}V_kb_Q\\
 &\quad+\sup_k V_k\left(\sum_{Q\in\mathcal Q_k}b_Q\right)
       +\sup_k\sum_{2^k\ell(Q)\ge C_4R}V_kb_Q\,.
\end{align*}

If $2^k\ell(Q)\ge C_4 R$, the contribution vanishes by the kernel support for large fixed $C_3,C_4$. If $2^k\ell(Q)< R^{-C_5}$, subtract the value of the kernel at the center of the cube, using $\int b_Q=0$. By integrating the gradient along the segment to that center we get
\Bes
 \|V_k b_Q\|_1\lc 2^k\ell(Q) R^{1/2}\|b_Q\|_1.
\Ees
Here $\|\sup_{u\in I}|\nabla K_u|\|_1\lc R^{1/2}$ and translations preserve its integral. Consequently
\Bes
 \sum_Q\sum_{2^k\ell(Q)<R^{-C_5}}\|V_k b_Q\|_1
 \lc R^{1/2-C_5}\sum_Q\|b_Q\|_1
 \lc a_0^{1-p}\|f\|_p^p\,.
\Ees
Chebyshev's inequality bounds the exceptional measure for this part by $C\mu^{-1}a_0^{1-p}\|f\|_p^p$.

Finally, each $Q$ belongs to $\Q_k$ for at most $O(\log(2R))$ values of $k$. By disjointness of the cubes,
\Bes
 \left\|\sup_k V_k\left(\sum_{Q\in\Q_k} b_Q\right)\right\|_p^p
 \le A^p\sum_k\sum_{Q\in\Q_k}\|b_Q\|_p^p
 \lc A^p\log(2R)\|f\|_p^p .
\Ees
Using $\mu/3$ for each nonzero contribution and substituting $a_0=\mu/A$, we get
\Bes
 |\{V_*f>\mu\}|\lc_p \mu^{-p} A^p\log(2R)\|f\|_p^p\,.
\Ees
The constants are independent of $n$. Monotone convergence as $n\to\infty$ gives both assertions of~\eqref{e:cz}.
\end{proof}

Combine Lemma~\ref{l:all} at $p=1,3/2$ with the $L_2$ estimate in~\eqref{e:cz}. Marcinkiewicz interpolation between consecutive points $(1/p,b)$ of~\eqref{e:single} gives strong bounds with exponent
\Bes
 b=\begin{cases}
 3/(2p)-1,&1<p<3/2,\\
 0,&3/2<p<2,
 \end{cases}
\Ees
up to an arbitrarily small power of $R$ absorbing the logarithms. At $p=3/2$ take $p_-<3/2<p_+$ with $\Lambda(1/p_-)<\eps/3$. Use the strong bounds at $p_-,p_+$ with losses smaller than $R^{\eps/3}$ and interpolate between them. We have proved, for every $1<p<2$ and $\eps>0$,
\Be\label{e:strongshell}
 \|V_* f\|_p\lc_{p,\eps} R^{b+\eps}\|f\|_p,\qquad b=\Lambda(1/p)\,.
\Ee

\subsection{The Bochner--Riesz kernel}
In the Fourier convention of~\eqref{e:br} the kernel of $B_1^\lam$ is
\Be\label{e:besselform}
 \mathcal K^\lam(z)=\Gamma(1+\lam)\pi^{-\lam}
      |z|^{-1-\lam}J_{1+\lam}(2\pi|z|),\qquad
 B_t^\lam f=t^2\mathcal K^\lam(t\,\cdot)*f .
\Ee
Here $J_\nu$ is the Bessel function of the first kind, and the value at $z=0$ is defined by continuity. To verify the normalization, rotate $z$ to the first axis and expand the exponential in its convergent power series on the unit ball. By symmetry only even terms occur. Integration first in the second variable, then in the first by the beta integrals, gives
\Bes
 \int_{|\xi|<1}\xi_1^{2j}(1-|\xi|^2)^\lam\dd\xi
 =\frac{\sqrt\pi\Gamma(j+1/2)\Gamma(1+\lam)}
         {\Gamma(j+2+\lam)}.
\Ees
Use $\Gamma(j+1/2)=\sqrt\pi(2j)!/(4^j j!)$ and the defining series of $J_\nu$ to get~\eqref{e:besselform}. The kernel is smooth at zero. For every fixed integer $m\ge1$, the Bessel expansion~\cite[formula 10.17.3]{DLMF} gives, for $|z|\ge1$,
\Be\label{e:besselexp}
 \mathcal K^\lam(z)=
 \sum_{\pm}\sum_{j=0}^{m-1}c_{\pm,j}\ee{\pm |z|}
      |z|^{-3/2-\lam-j}
       +O_{\lam,m}(|z|^{-3/2-\lam-m}) .
\Ee
Both leading coefficients are nonzero. Take $m>2$. The part near the origin and the last remainder admit an integrable radial decreasing majorant. The supremum of their dilated convolutions is bounded by $C\hl f$, by decomposing the majorant into balls.

Put $t=2^k u$, $u\in I$. Use a smooth dyadic partition on $|z|\ge1$ in~\eqref{e:besselexp}. After dilation the term of index $j$ at $|z|\sim R$ is of the form
\Bes
 c_{\pm,j}R^{-\lam-j}2^{2k}V^{-1}
       \ee{\pm u|2^kw|}\,a_j(u,2^kw/R)
\Ees
in the convolution variable $w$. For instance a cutoff $\vphi(|z|/R)$ gives $a_j(u,v)=u^2(u|v|)^{-3/2-\lam-j}\vphi(u|v|)$. These amplitudes are smooth in $u,v$ and supported in a fixed annulus in $v$ for $u\in I^+$. Multiply by a smooth function of $u$ supported in the interior of $I^+$ and equal to one on $I$. Periodize this product with period $3$ in $u$. On $I$ we have
\Bes
 a_j(u,v)=\sum_{n\in\Z}\ee{nu/3}a_{j,n}(v)\,.
\Ees
By integration by parts in $u$, each required seminorm of $a_{j,n}$ decreases rapidly in $|n|$. We may apply~\eqref{e:strongshell} to each term and sum their norms. Complex conjugation gives the same bound for the negative phase.

For $1<p<2$ put $b=\Lambda(1/p)$ and choose $0<\eps<\lam-b$. For $f\in\S(\R^2)$ the preceding decomposition and~\eqref{e:strongshell} give
\Bes
 \|B_*^\lam f\|_p\lc_{p,\lam,\eps} \|\hl f\|_p+
 \sum_{j=0}^{m-1}\sum_{\substack{R\ge2\\R\ {\rm dyadic}}}
             R^{-\lam-j+b+\eps}\|f\|_p\lc_{p,\lam}\|f\|_p\,.
\Ees
The sum converges because $-\lam+b+\eps<0$. We extend~\eqref{e:main} to all $f\in L_p(\R^2)$ below, in the proof of almost everywhere convergence.

\subsection{Proof of Corollary \ref{c:annulus}}
We pass from physical annuli to frequency annuli explicitly, since the radius parameter occurs in both forms of the problem. Write $\dd\sigma$ for arc length on the unit circle and set
\Bes
 \mathcal J(s)=\int_{\mathbb S^1}\ee{s\omega_1}\dd\sigma(\omega)
          =2\pi J_0(2\pi s).
\Ees
For the identity one may differentiate the integral over the ball of radius $b$ at $b=1$ using~\eqref{e:besselform} at order zero and the power series for $J_1$. By polar coordinates and the change $v=R(t-|\xi|)$, the kernel of $A_{t,R}$ equals
\Bes
 R^{-1}\int\beta(v)(t-v/R)\,\mathcal J((t-v/R)|x|)\dd v .
\Ees
Here $t-v/R$ lies in $[1/2,5/2]$ on the support. The part at $|x|\le2$ has an absolute majorant of integral $O(R^{-1})$, uniform in $t$. In the complementary region expand $\mathcal J$ through $m$ terms as in~\eqref{e:besselexp}, using now the leading power $-1/2$. For $m>2$ the last remainder is bounded by $C R^{-1}|x|^{-1/2-m}$ and so has the same integrable majorant property.

Let $d_{\pm,j}$ be the coefficients in the expansion of $\mathcal J(s)=2\pi J_0(2\pi s)$. On a smooth shell $|x|\sim D$, $D\ge2$ dyadic, the terms of index $j$ have the form
\Bes
 d_{\pm,j}\frac D R D^{-j} D^{-3/2}
       \ee{\pm t|x|}\,a_{\pm,j,D,R}(t,x/D).
\Ees
The amplitude at $(t,w)$ is
\Bes
 \vphi(|w|)|w|^{-1/2-j}
 \int\beta(v)(t-v/R)^{1/2-j}\ee{\mp (D/R)v|w|}\dd v ,
\Ees
where $\vphi$ is a fixed annular cutoff. For each integer $n\ge0$ and multi-index $\alpha$,
\Bes
 \left|\partial_t^n\partial_w^\alpha a_{\pm,j,D,R}(t,w)\right|
                    \lc_{n,\alpha,j,M,\beta}(1+D/R)^{-M}
 \qquad(M>0)\,.
\Ees
For $D\le R$ this follows by differentiation. For $D>R$ integrate by parts in $v$ sufficiently many times after differentiating, using $|w|\sim1$. The same bounds hold in a fixed slightly larger interval of $t$ containing $I$, so we can expand in a Fourier series there as in the preceding subsection. Apply~\eqref{e:single} and interpolation at scale $D$ to each coefficient. With $b=\Lambda(1/p)\ge0$, the total operator norm is bounded by
\Bes
 C_\eps\left(R^{-1}+
 \sum_{D\ge2\ {\rm dyadic}}\frac D R (1+D/R)^{-M}D^{b+\eps}\right)
       \lc_\eps R^{b+\eps}.
\Ees
For the last step sum the two geometric series on either side of $R$, taking $M>2+b+\eps$. This proves~\eqref{e:annulus}.

\subsection{Almost everywhere convergence}
Let $1<p<2$, $\lambda>\Lambda(1/p)$ and $p'=p/(p-1)$. We first justify the convolution formula and the full supremum for every $f\in L_p(\R^2)$. Since $p>1$,
\Bes
 \lambda>3/(2p)-1>2/p-3/2,\qquad (3/2+\lambda)p'>2\,.
\Ees
By~\eqref{e:besselexp} and smoothness at zero, $\mathcal K^\lam\in L_{p'}(\R^2)$. Thus H\"older's inequality defines the convolution in~\eqref{e:besselform} at every $x$. Dilation is continuous in this space, first for continuous compactly supported functions and then by approximation. Thus for $f\in L_p$ the convolution is continuous in $t>0$ at each $x$. Take $g_j\in\S(\R^2)$ with $\|g_j-f\|_p\to0$. For each $t>0$,
\Bes
 \|B_t^\lam(g_j-f)\|_\infty
       \le t^{2/p}\|\mathcal K^\lam\|_{p'}\|g_j-f\|_p\longrightarrow0\,.
\Ees
For a finite set $D\subset(0,\infty)$ apply Fatou's lemma to $\max_{t\in D}|B_t^\lam g_j|^p$. The bound just proved for Schwartz functions yields $\|\max_{t\in D}|B_t^\lam f|\|_p\lc_{p,\lam}\|f\|_p$, uniformly in $D$. Exhaust the positive rationals by finite sets. Monotone convergence and continuity in $t$ give~\eqref{e:main} and complete the proof of Theorem~\ref{t:plane}.

For $g\in\S(\R^2)$ Fourier inversion and dominated convergence give $B_t^\lam g\to g$. For general $f$,
\Bes
 \limsup_{t\to\infty}|B_t^\lam f(x)-f(x)|
 \le B_*^\lam(f-g)(x)+|f(x)-g(x)|.
\Ees
The right side has $L_p$ norm at most $C\|f-g\|_p$. Taking $g\to f$ in $L_p$ proves Corollary~\ref{c:ae}.

\section{The necessary condition and two examples}\label{s:tests}

\subsection{A test on a thin rectangle}
We include Tao's example~\cite{T98,T02} in our normalization. Write $y=(y_1,y_2)$ and choose nonzero nonnegative smooth functions $\phi_1,\phi_2$ supported in the interval $[-1,1]$. For a small constant $\kappa>0$ put
\Bes
 f_R(y)=\ee{y_1}\phi_1(y_1/(\kappa\sqrt R))\phi_2(y_2/\kappa).
\Ees
Take $x=\rho\omega$, $R\le\rho\le2R$, $2/3<\omega_1<3/4$, and $t=1/\omega_1\in I$. Here $\omega=(\omega_1,\omega_2)\in\mathbb S^1$. On $\supp f_R$ the Taylor expansion of the distance gives
\Bes
 t|x-y|+y_1=t\rho-t\omega_2 y_2+O(|y|^2/R)
                        =t\rho+O(\kappa+\kappa^2).
\Ees
Choose $\kappa$ so small that after removal of the constant phase the real part of the exponential is at least $1/2$. The term with phase $+t|x-y|$ and $j=0$ in~\eqref{e:besselexp} has a nonzero constant coefficient. Since $|x-y|\sim R$, its contribution to $B_t^\lam f_R(x)$ has modulus at least
\Bes
 cR^{-3/2-\lam}\int_{\R^2}\phi_1(y_1/(\kappa\sqrt R))\phi_2(y_2/\kappa)\dd y
     \gc_\kappa R^{-1-\lam}\,.
\Ees
In the opposite leading term the derivative of $-t|x-y|+y_1$ in $y_1$ is bounded below by a positive constant. Its second derivative is $O(R^{-1})$. One integration by parts in $y_1$ differentiates either $\phi_1(y_1/(\kappa\sqrt R))$, the radial power or the reciprocal of the phase derivative. These contributions are bounded in total by
\Bes
 C_\kappa R^{-3/2-\lam}\sqrt R
                   \big(R^{-1/2}+R^{-1}\big)=O_\kappa(R^{-3/2-\lam})\,.
\Ees
All other terms are bounded by size with a relative gain $O_\kappa(R^{-1})$. For sufficiently large $R$ this gives
\Bes
 B_*^\lam f_R(x)\gc_\kappa R^{-1-\lam},\qquad
 \|f_R\|_p\sim_\kappa R^{1/(2p)} .
\Ees
The sector of observation points has area comparable to $R^2$. A weak type $(p,p)$ bound would imply
\Bes
 R^{-1-\lam+2/p}\lc_\kappa\|B_*^\lam f_R\|_{p,\infty}
           \lc\|f_R\|_p\lc_\kappa R^{1/(2p)}\,.
\Ees
Letting $R\to\infty$ gives
\Be\label{e:tao}
 \lam\ge\frac3{2p}-1.
\Ee
This test leaves equality undecided. At $\lam=0$ a strong estimate would imply the boundedness of $B_1^0$, contrary to~\cite{Fe} for $1<p<2$.

The same example gives a lower bound at the scale of~\eqref{e:model}. Take $a$ equal to one on the relevant part of the annulus. The positive phase calculation gives $\MR f_R\gc R^{-1}$ on a set of measure comparable to $R^2$. Thus the exponent $b$ of a strong estimate at scale $R$ must be at least $3/(2p)-1$.

\subsection{The loss from estimating on the full square}
With the same functions and constant, take
\Bes
 g_R(y)=\ee{y_1}\phi_1(y_1/(\kappa R))
                       \phi_2(y_2/(\kappa\sqrt R)).
\Ees
For $R\le x_1\le(1+\kappa)R$, $|x_2|\le\kappa\sqrt R$ and $t=1$,
\Bes
 |x-y|+y_1=x_1+
    \frac{|x_2-y_2|^2}{|x-y|+x_1-y_1}=x_1+O(\kappa^2).
\Ees
Take $a$ equal to one on the relevant part of the annulus. The integral of $|g_R|$ is comparable to $V=R^{3/2}$ up to constants depending on $\kappa$, so $|S_1g_R|\gc_\kappa1$ throughout this rectangle of area comparable to $V$. Thus
\Bes
 \|\MR g_R\|_p\gc_\kappa V^{1/p}\sim_\kappa\|g_R\|_p\,.
\Ees
Together with the preceding example, this forces $b\ge\max\{0,3/(2p)-1\}=\Lambda(1/p)$ in any estimate $\|\MR f\|_p\lc R^b\|f\|_p$ uniform in $R$ for $1<p<2$. Moreover,~\eqref{e:local} would imply
\Bes
 V^{1/2}\lc_{\eps,\kappa}R^{-\sigma+\eps}V^{2/3},
 \qquad R^{\sigma-\eps}\lc_{\eps,\kappa} V^{1/6}=R^{1/4}\,.
\Ees
Hence $\sigma\le1/4$, whereas H\"older's inequality on the whole observation square would require $\sigma\ge1/3$. Proposition~\ref{p:vertex} estimates the measure of the level set directly.

\subsection{The lower end of the range}
For ordinary $L_p$ spaces the full maximal bound fails for every $\lam\ge0$ if $0<p\le1$. Indeed $\mathcal K^\lam(0)>0$, so the kernel is bounded below by a positive constant in a neighborhood of zero. Choose nonnegative $f\in C_c^\infty$ of positive integral. For large $|x|$ take $t=c/|x|$ with $c$ sufficiently small. Then $t(x-y)$ stays in this neighborhood on $\supp f$ and $B_*^\lam f(x)\gc_f |x|^{-2}$. Consequently $\|B_*^\lam f\|_p^p\gc_f\int_{|x|\gg1}|x|^{-2p}\dd x=\infty$ for $0<p\le1$. For $\lam>1/2$,~\eqref{e:besselexp} gives an integrable decreasing radial majorant and hence weak type $(1,1)$.

\section{Proof of the projection estimate}\label{s:proofprojection}

We prove~\eqref{e:delzz} following Zhao and Zhao~\cite[Sections 6 and 7]{ZZ}. Recall that $V_*$ measures the mutual information between two refinements of a rectangle, one in direction and one in time. First we bound the information common to two small refinements by applying the incidence estimate of Ren and Wang. We then integrate over the refinement scales and use an addition theorem to compare the result with $w$.

Throughout this section we condition on the radius label $c$ alone unless further conditioning is displayed. In particular the selection index $Z_1$ and the square $P$ range over their possible values. By~\eqref{e:delregular} we can work on a single fiber of $c$ in each finite configuration.

\subsection{A bound for two refinements}
Fix $0\le 2h_0<y\le1$, $0<w\le(y-2h_0)/2$ and $0<\lambda<1/2$ as in~\eqref{e:delzzhyp}. Write $h=h_0$. For real $i,s\ge0$ with $i+s\le w$, put
\Bes
 U(i,s)=W_{h+i}^{y-s},\quad D=U(0,w),\quad
 V(i,s)=I(U(i,s);D\mid U(0,0)).
\Ees
Here $i$ refines the direction and $s$ shortens the time interval. Thus $V(w,0)=V_*$ and $L(d)=H(\mathsf S_{y-d}\mid U(w,0))$ for $0\le d\le w$. Recall also that $\eta(i)$ is the lower limit of $e^{-1}H(\theta_{h+i+e}\mid U(i,w-i))$ as $e\downarrow0$. The function $L$ is nondecreasing, $L(0)=0$ and $0\le L'\le1$ almost everywhere by nesting of time intervals. The function $\eta$ is measurable with values in $[0,1]$, since one may take the lower limit over rational increments by continuity. Define
\Bes
        \Phi(i,s)=\ind_{\{\eta(i)L'(s)>0\}}
                              \min(1,\eta(i)+L'(s)),
\Ees
putting $L'=0$ where this derivative does not exist and setting $\eta(0)=\eta(w)=0$ for the integrals below.

Fix $\rho>0$ with $i+s+\rho\le w$. Write $Y_v=U(i,s+v)$ for $0\le v\le\rho$, $Z=U(i+\rho,s)$, and
\Bes
       E(v)=H(Y_v\mid Y_0),\quad
       L_*(v)=H(Y_v\mid Z),\quad a(i,s)=I(Y_\rho;Z\mid Y_0).
\Ees
Here $Z$ determines $Y_0$, and $Y_v$ increases in precision with $v$. These assertions, as elsewhere for limiting entropies, allow a bounded ambiguity at boundaries of grid intervals. Since $Z$ records the line to the finer transverse precision, specifying the time in $Y_v$ in addition to $Z$ suffices to determine $Y_v$. Thus $L_*(v)=H(\mathsf S_{y-s-v}\mid Z)$. Given $\mathsf S_{y-s-v_1}$, $U(w,0)$ specifies $Z$ whenever $0\le v_1\le\rho$. Indeed the specified time fixes the interval at scale $y-s$, the angular uncertainty in $Z$ costs $O(R^{y-s-h-i-\rho})$ there, and the intercept uncertainty in $U(w,0)$ is no larger. For $0\le v_1\le v_2\le\rho$ the chain rule and nesting of time intervals therefore give
\begin{align*}
 L_*(v_2)-L_*(v_1)
  &=H(\mathsf S_{y-s-v_2}\mid \mathsf S_{y-s-v_1},Z)\\
  &\ge H(\mathsf S_{y-s-v_2}\mid \mathsf S_{y-s-v_1},U(w,0))\\
  &=L(s+v_2)-L(s+v_1)\,.
\end{align*}
Also $E(v)-L_*(v)=I(Y_v;Z\mid Y_0)$ is nondecreasing. We claim for $i>0$ that
\Be\label{e:localprojection}
          a(i,s)\ge\int_0^\rho \Phi(i,s+v)\dd v .
\Ee

We use the following form of the incidence theorem of Ren and Wang. In the rest of this subsection $\delta$ denotes the resolution in the rescaled rectangle. In a fixed bounded region let points be separated at scale $\delta$ and let each point $p$ have a set of slopes $\mathcal A_p$, also bounded and separated at scale $\delta$. Set $M_{\rm dir}=\min_p\#\mathcal A_p$ and suppose $1\le M_{\rm dir}\le\#\mathcal A_p\le\delta^{-o(1)}M_{\rm dir}$ for all $p$ as $\delta\to0$. Suppose that at every scale $\delta\le b\le1$ the fractions of points in any $b$-ball and of slopes at any $p$ in any $b$-interval are bounded respectively by $\delta^{-o(1)} b^\beta$ and $\delta^{-o(1)} b^\alpha$, with $0<\beta\le2$, $0<\alpha\le1$. The number of $\delta$-squares in slope and intercept occupied by the indicated lines through the points is at least
\Be\label{e:RW}
            M_{\rm dir}\delta^{-\min\{\beta,(\alpha+\beta)/2,1\}+o(1)}.
\Ee
This is~\cite[Theorem 4.1]{RW}. For the dyadic formulation take one point per occupied square, and one slope per occupied interval there. Separation costs a bounded factor. Trim to a common cardinality comparable to $M_{\rm dir}$, losing at most $\delta^{-o(1)}$ in the nonconcentration bounds. Each line meets the square of its defining point. A parameter ball restricts the slope to an interval of comparable width. Thus the two bounds above imply the hypotheses of the theorem with any prescribed sufficiently small power loss. Fixed translations, changes of scale and rounding $\delta$ to a dyadic number change these counts by bounded factors.

To prove~\eqref{e:localprojection}, fix a common differentiability point $v\in(0,\rho)$ for $E,L_*,L(s+\cdot)$. We may take $\alpha=\eta(i)>0$ and $L'(s+v)>0$ since otherwise the claim for the derivatives is immediate. Write
\Bes
    \beta=E'(v),\qquad \ell=L_*'(v),\qquad
                   0<L'(s+v)\le\ell\le\beta\le2 .
\Ees
Take dyadic $\epsilon\downarrow0$ with $v+\epsilon<\rho$. For each such $\epsilon$ take a sufficiently late finite member of the sequence so that $1/m\le\epsilon^2$, $\log R\ge\epsilon^{-2}$ and the conditional counting errors, including those from passing to the limit, are $O(\epsilon^2)$ in base $R$. We need the counts for tuples of bounded length made from $Z,Y_v,Y_{v+d}$ and $\theta_{h+i+d}$, $0\le d\le\epsilon$ on the grid. The Lipschitz bounds of Section~\ref{s:rates} and convergence on fixed nets give this uniformity. Round $i,h,v,s,\rho$ down and $y$ up on the grid, leaving $\epsilon$ unchanged. This preserves admissibility and changes limiting entropies by $O(\epsilon^2)$.

Put $\delta=R^{-\epsilon}$. Fix $(c,Y_v)$ at a value in the joint support. In the counts below $Z$ ranges only over values compatible with this choice. In the corresponding rectangle let $t_c,z_c$ be its center, $\sigma$ its central slope and $b=y-s-v$. Normalize using
\Bes
      (t,z)\longmapsto
       \big((t-t_c)R^{-b},
                (z-z_c-(t-t_c)\sigma)R^{-b+h+i}\big).
\Ees
Use as points the normalized centers of $Y_{v+\epsilon}$ and at each point take all slopes $R^{h+i}(\sigma_{h+i+\epsilon}-\sigma)$ occurring there. The grids give separation at scale $\delta$ in both cases. The points and slopes are in fixed bounded sets. By nesting and the counts just specified there are $\delta^{-\beta+o(1)}$ points. For each admissible value of $Z$ there are $\delta^{-\ell+o(1)}$ points. Indeed, nesting yields
\begin{align*}
 H(Y_{v+\epsilon}\mid Y_v)
   &=E(v+\epsilon)-E(v)=\epsilon\beta+o(\epsilon),\\
 H(Y_{v+\epsilon}\mid Y_v,Z)
   &=L_*(v+\epsilon)-L_*(v)=\epsilon\ell+o(\epsilon)\,.
\end{align*}
Use~\eqref{e:delregular} and $R^{O(\epsilon^2)}=\delta^{-O(\epsilon)}$ to pass from these increments to the counts. The numbers of slopes per point agree within factors $\delta^{-o(1)}$ by the conditional counts.

For a scale between $\delta$ and one use a grid value of $d$ so that $R^{-d}$ is at least that scale and within a factor $R^{O(\epsilon^2)}$ of it. A ball at this scale meets only boundedly many $Y_{v+d}$ in the normalized coordinates. Specifying one of these values decreases the base $R$ logarithm of the point count by $E(v+d)-E(v)+O(\epsilon^2)=d\beta+o(\epsilon)$. For slopes at a point the decrease from specifying $\theta_{h+i+d}$ is at least
\Bes
 H(\theta_{h+i+d}\mid Y_{v+\epsilon})+O(\epsilon^2)
                \ge d\eta(i)-o(\epsilon).
\Ees
Indeed $U(i,w-i)$ determines $Y_{v+\epsilon}$, and the lower limit defining $\eta(i)$ bounds all these increments from below. The same interval count applies to slopes. This verifies the hypotheses of~\eqref{e:RW}.

Conversely, for any occupied parameter square take one path producing it and fix the value of $Z$ on that path. All the points arising from this value have its indicated slope on their lists, and the corresponding intercepts differ by $O(\delta)$. Indeed, denote by $\Delta z,\Delta t$ the coordinate differences between two starting points with the same $Y_v,Z$. Their time coordinates satisfy $|\Delta t|\lc R^b$. The definition of $Z$ and the change of slope from level $h+i+\rho$ to $h+i+\epsilon$ give
\begin{align*}
 R^{-b+h+i}|\Delta z-\sigma_{h+i+\epsilon}\Delta t|
 &\lc R^{-b+h+i}\left(R^{y-s-h-i-\rho}
                      + R^{-h-i-\epsilon}|\Delta t|\right)\\
 &\lc R^{v-\rho}+R^{-\epsilon}\lc\delta\,.
\end{align*}
Here $v+\epsilon<\rho$. Passing to the normalized cell centers changes each intercept by $O(\delta)$ as well. It follows that each occupied square accounts for at least $\delta^{-\ell+o(1)}$ point and slope pairs in a fixed enlargement, and each such pair is counted a bounded number of times. The number of occupied squares is at most $M_{\rm dir}\delta^{-\beta+\ell-o(1)}$. Consequently
\Bes
       \beta-\ell\ge\min\{\beta,(\alpha+\beta)/2,1\}.
\Ees
Since $\ell>0$, either $\beta-\ell\ge1$ or $\beta-\ell\ge\alpha+\ell$. Thus $(E-L_*)'(v)\ge\Phi(i,s+v)$. Integration gives~\eqref{e:localprojection}.

\subsection{A function of the sum of the scale increments}

We will exhibit a measurable $g:(0,w)\to[0,1]$ satisfying
\Be\label{e:sumproj}
   \int_0^w g\le V_*,\qquad
   g(i+s)\ge\Phi(i,s)\quad\hbox{for a.e. }i,s>0,\ i+s<w.
\Ee
For a function $F$ of the two scale increments and a step $\rho>0$ write
\Bes
 \Delta_i F(i,s)=F(i+\rho,s)-F(i,s),\qquad
 \Delta_s F(i,s)=F(i,s+\rho)-F(i,s)
\Ees
whenever $i+s+\rho\le w$. As above $Y_0=U(i,s)$, $Y_\rho=U(i,s+\rho)$ and $Z=U(i+\rho,s)$. The pair $(D,Y_0)$ determines $Y_\rho$. In fact $D$ determines the initial point to the time and transverse resolutions needed when the direction $\theta_{h+i}$ is given, since $i+s+\rho\le w$. Writing $a=a(i,s)$, the chain rule gives
\begin{align*}
 \Delta_i V&=I(Z;D\mid Y_0)=a+B,
     & B&=I(Z;D\mid Y_\rho),\\
 \Delta_s V&=I(Y_\rho;D\mid Y_0)=a+C,
     & C&=H(Y_\rho\mid Z)\,.
\end{align*}
For the first identity insert $Y_\rho$ alongside $D$, then use that $Y_\rho$ determines $Y_0$. For the second, $I(Y_\rho;D\mid Y_0)=H(Y_\rho\mid Y_0)$ and $Z$ determines $Y_0$. Here $C=H(\mathsf S_{y-s-\rho}\mid Z)$ decreases as $i$ increases. Also
\Bes
 B=H(\theta_{h+i+\rho}\mid Y_\rho)
    -H(\theta_{h+i+\rho}\mid D,\theta_{h+i}),
\Ees
because given $Y_\rho$ the finer direction is equivalent to $Z$, and given $D$ the coarser one is equivalent to $Y_\rho$. In particular $B$ decreases as $s$ increases. For $i+s+2\rho\le w$ we have $\Delta_s\Delta_i V=\Delta_i\Delta_s V$, so
\Bes
       a(i,s+\rho)-a(i+\rho,s)
                  =\Delta_i C-\Delta_s B\le-\Delta_s B .
\Ees

For $0\le z\le w-\rho$ set
\Bes
 g_\rho(z)=\min\left(1,\rho^{-1}
                    \max_{k\ge0,\ k\rho\le z}a(z-k\rho,k\rho)\right)
\Ees
with $k$ integral, and put $g_\rho=0$ elsewhere. The preceding inequality gives
\Bes
 \rho g_\rho(z)\le a(z,0)+
      \sum_{j\ge0,\ (j+1)\rho\le z}
              (-\Delta_s B)(z-(j+1)\rho,j\rho).
\Ees
Indeed, apply the preceding inequality at $(i,s)=(z-(j+1)\rho,j\rho)$ for $0\le j<k$. The left sides telescope to $a(z-k\rho,k\rho)-a(z,0)$, and $-\Delta_sB\ge0$ allows us to extend the sum to all $(j+1)\rho\le z$. Integrate in $z$ and translate each summand by $(j+1)\rho$. For fixed first coordinate $i$ the new sum runs over $j\ge0$ with $i+(j+2)\rho\le w$, and telescopes to at most $B(i,0)$. Hence
\Bes
 \rho\int g_\rho\le\int_0^{w-\rho}\Delta_i V(i,0)\dd i
                                          \le \rho V(w,0).
\Ees
For the last inequality, the integral of the forward difference equals $\int_{w-\rho}^w V(i,0)\dd i-\int_0^\rho V(i,0)\dd i$. It is bounded by $\rho V(w,0)$ since $V(i,0)$ is nonnegative and nondecreasing in $i$.

Take a subsequence $\rho\downarrow0$ on which the primitives of $g_\rho$ converge uniformly on $[0,w]$. Their limit is the primitive of a function $0\le g\le1$, and the first assertion of~\eqref{e:sumproj} follows. We check the other assertion by integration over any rectangle compactly contained in $\{(i,s):i,s>0,\ i+s<w\}$. For $k=\lfloor s/\rho\rfloor$,~\eqref{e:localprojection} gives
\Bes
 g_\rho(i+s)\ge \frac1\rho\int_{k\rho}^{(k+1)\rho}
                          \Phi(i+s-k\rho,b)\dd b .
\Ees
The truncation at one preserves this inequality. The right side converges in $L_1$ on the rectangle to $\Phi(i,s)$. This holds by uniform continuity for continuous functions. For the approximation step extend the functions by zero off the triangle. The averaging operator on the right has $L_1$ norm at most one on the plane, by integrating first in $i$, translating and then integrating over each interval in $s$. On the left, integrals over the rectangle converge by uniform convergence of the primitives. Hence the inequality holds in the integral on every such rectangle, which proves~\eqref{e:sumproj} by differentiation.

\subsection{Addition on initial intervals}

To use~\eqref{e:sumproj}, we need to turn lower bounds for the averages of $\eta$ and $L'$ on initial intervals into a lower bound for the average of $g$. We prove the required addition inequality by reducing it to a finite sumset estimate.

Let $T>0$ and suppose $f_1,f_2,G$ are measurable functions on $(0,T)$ with values in $[0,1]$, and
\Bes
 \int_0^b f_j\ge\alpha_j b\quad(0<b\le T),\qquad
                 \alpha_j>0,\qquad \alpha_1+\alpha_2\le1.
\Ees
Assume $G(x+y)\ge\min(1,f_1(x)+f_2(y))$ for almost every $x,y>0$ with $x+y<T$ and $f_1(x)f_2(y)>0$. Then
\Be\label{e:sumaddition}
                       \int_0^T G\ge(\alpha_1+\alpha_2)T .
\Ee

\medskip\noindent\textit{A finite sumset estimate.}
We use the finite form of Mann's addition theorem~\cite[Chapter 4, Theorem 3.5]{Ru}. For two sets $A,B$ of nonnegative integers containing zero write $A(k)=\#(A\cap[1,k])$, and similarly for other sets. If $A(k)+B(k)\ge\gamma k$ for $1\le k\le N$, $0<\gamma\le1$, then $(A+B)(N)\ge\gamma N$. To prove this, fix $\gamma$ and suppose there is a counterexample. Minimize first $N\ge1$, then $B(N)$, and discard all elements above $N$. If $B=\{0\}$ the conclusion holds by the hypothesis on $A$. Thus $B$ contains a positive element, and since $A$ is finite, there is a least $t\in A$ with $t+B\not\subset A$. Replace the sets by $A'=A\cup(t+B)$, $B'=B\cap(A-t)$. Then $B'(N)<B(N)$ and $A'+B'\subset A+B$ because $t+B'\subset A$. Each $b\in B\setminus B'$ with $b\le k-t$ adds the new element $t+b$ to $A\cap[0,k]$. Thus $A'(k)+B'(k)\ge A(k)+B(k-t)$, taking negative counts as zero. If $B(k)>B(k-t)$, let $b$ be the first positive element of $B$ in $(k-t,k]$. For $x=k-b<t$, the sets $A$ and $A+B$ agree up to $x$, and $b+(A\cap[0,x])\subset A$ by minimality of $t$. Thus
\Bes
 A(k)+B(k-t)\ge A(b-1)+B(b-1)+1+A(x)
                  \ge\gamma(b-1)+1+\gamma x\ge\gamma k\,.
\Ees
Here $A(x)=(A+B)(x)\ge\gamma x$ by minimality of $N$ when $x>0$, and the inequality is immediate for $x=0$. Also $B(k-t)=B(b-1)$ by the choice of $b$. Hence $A',B'$ satisfy the same hypothesis, contradicting minimality of $B(N)$.

\medskip\noindent\textit{Reduction to compact sets.}
Fix $0<\epsilon<\min(\alpha_1,\alpha_2)/2$. For $j=1,2$ choose a compact set $K_j\subset[0,T)$ containing zero, whose positive points are Lebesgue points of $f_j$ with positive value, such that $f_j$ is upper semicontinuous on $K_j$ and $\int_{K_j\cap(0,b)} f_j\ge(\alpha_j-\epsilon)b$ for every $b$. Indeed, on each $(2^{-k-1}T,2^{-k}T)$, $k\ge0$, use inner regularity and Lusin's theorem to take a compact subset of the positive Lebesgue points on which $f_j$ is continuous, losing integral at most $\epsilon 2^{-k-2}T$. For $2^{-n-1}T<b\le2^{-n}T$ the total loss on $(0,b)$ is at most $\sum_{k\ge n}\epsilon 2^{-k-2}T\le\epsilon b$. Join these compact sets and zero and define the value at zero to be the upper limit along the chosen positive points. This value is at least $\alpha_j-\epsilon$.

Use the Lebesgue values at the selected positive points. For $0\le z\le2T$ put
\Bes
 G_0(z)=\max_{\substack{x\in K_1,\,y\in K_2\\x+y=z}}
                    \min(1,f_1(x)+f_2(y))\,,
\Ees
with value zero for an empty fiber. This function is upper semicontinuous by compactness. We have $G_0\le G$ almost everywhere on $(0,T)$. For almost every $z$ the assumed inequality holds for almost every decomposition into positive arguments with positive values. It then holds for every such decomposition into Lebesgue points by the density property at both points, since the two sets of nearby arguments with values above their given values minus $\epsilon'$ both have density one after reflection. Let $\epsilon'\downarrow0$. For a decomposition with $x=0$, choose positive $x_j$ in $K_1$ approaching zero with $f_1(x_j)\to f_1(0)$. Along a subsequence $G(x_j+\cdot)\to G$ almost everywhere by continuity of translations in $L_1$. The assertion follows for almost every $y$ from the positive case with these countably many shifts. Use the same argument at $y=0$.

\medskip\noindent\textit{Discretization.}
For integers $J,K\ge1$, divide $[0,T]$ into $J$ closed intervals of length $b=T/J$ with disjoint interiors. In the interval indexed by $j=0,\ldots,J-1$ let $m_{ij}$ be the maximum of $f_i$ on its intersection with $K_i$, using zero for an empty intersection. Let $A_i$ consist of zero and the integers
\Bes
             jK+u,\qquad 1\le u\le\lfloor K m_{ij}\rfloor .
\Ees
On every prefix of a block the fraction occupied is at least $m_{ij}-1/K$. Indeed the first $u$ positions contain $\min(u,\lfloor Km_{ij}\rfloor)$ elements. Summing over the complete blocks and the last partial block, for $1\le k\le JK$ we get
\Bes
 \frac{b}{K} A_i(k)
 \ge\int_{K_i\cap(0,kb/K)} f_i-\frac{kb}{K^2}
 \ge(\alpha_i-\epsilon-1/K)\frac{kb}{K}\,.
\Ees
Apply the finite estimate with $N=JK$ and $\gamma=\alpha_1+\alpha_2-2\epsilon-2/K$, taking $K$ large enough that $\gamma>0$.

For a sum in the block $jK+u$, $1\le u\le K$, its fractional position $u/K$ is at most one and at most the sum of the two maxima in the contributing blocks, allowing zero to come from the first block. Points realizing those maxima have sum within $3b$ of every point $v$ in block $j$ in the continuous partition. This includes a carry to the next block. Thus the fraction of integers occupied by the sumset in that block is bounded by $\sup_{0\le z\le 2T,\,|z-v|\le3b}G_0(z)$. Integrating over the blocks gives
\Bes
    (\alpha_1+\alpha_2-2\epsilon-2/K)T
           \le\int_0^T \sup_{\substack{0\le z\le2T\\|z-v|\le3b}} G_0(z)\dd v .
\Ees
Let $K,J\to\infty$ and then $\epsilon\to0$. Upper semicontinuity and dominated convergence prove~\eqref{e:sumaddition}.

\subsection{Conclusion of the comparison}
For $f\in\{g,\eta\}$ and $t\in[0,1]$ write
\Bes
     M_f(t)=\max_{0\le b\le w}
             \left(tb-\int_0^b f(v)\dd v\right).
\Ees
Fix $\lambda\le t\le2\lambda$ and an optimizer $b$ for $M_\eta(t)$. Comparison with $b+x$ shows that $\int_0^x\eta(b+i)\dd i\ge tx$ for $0<x\le w-b$. In the same interval $\int_0^x L'(s)\dd s\ge(1-2\lambda)x$. Apply~\eqref{e:sumaddition} with $T=x$ to $\eta(b+\cdot),L'$ and $g(b+\cdot)$ using~\eqref{e:sumproj}. This gives $\int_b^{b+x}g\ge(1-2\lambda+t)x$. Consequently $M_g(1-2\lambda+t)$ has an optimizer no larger than $b$, also when $b=w$. At $t=\lambda$ we can take $b=0$ by~\eqref{e:delzzhyp}. Hence
\Bes
 M_g(1-\lambda)=0=M_\eta(\lambda)\,.
\Ees
Both maxima are convex Lipschitz functions whose derivatives at points of differentiability equal the maximizing lengths. The comparison of the lengths therefore gives
\Bes
 M_g'(1-2\lambda+t)\le M_\eta'(t)
                    \quad\text{for a.e. }t\in(\lambda,2\lambda)\,.
\Ees
Integrating from $\lambda$ to $2\lambda$ and using $0\le g\le1$ and~\eqref{e:sumproj} gives
\Bes
 w-V_*\le w-\int_0^w g=M_g(1)\le M_\eta(2\lambda).
\Ees
This is~\eqref{e:delzz}. \qed

\subsection*{Acknowledgement}
During the preparation of the manuscript, the authors used ChatGPT for assistance. 
The authors take responsibility for the mathematical arguments and the final content of the paper.

\end{document}